\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amscd,mathtools}
\usepackage[a4paper,margin=31mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,68,97}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wenxuan Chen},pdflang={en},pdftitle={The cohomological Hasse principle over finite fields and global function fields in characteristic p}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\PP}{\mathbf P}

\newcommand{\cO}{\mathcal O}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}

\newcommand{\La}{\Lambda}

\newcommand{\red}{\mathrm{red}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\perf}{\mathrm{perf}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\KM}{K^{\mathrm M}}
\newcommand{\KC}{\operatorname{KC}}
\newcommand{\KH}{\operatorname{KH}}
\newcommand{\Cone}{\operatorname{Cone}}

\newcommand{\cor}{\operatorname{cor}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\dlog}{\mathrm{dlog}}
\newcommand{\dd}{\mathrm d}
\newcommand{\simeqq}{\xrightarrow{\ \sim\ }}
\newcommand{\kk}{\kappa}
\newcommand{\bk}{\overline k}

\newcommand{\bF}{\overline F}
\newcommand{\bE}{\overline E}
\newcommand{\bL}{\overline L}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pdim}{\operatorname{prk}}

\newcommand{\henc}{\mathrm h}

\newcommand{\hor}{\mathrm{hor}}

\begin{document}
\title[The cohomological Hasse principle in characteristic \(p\)]{The cohomological Hasse principle over finite fields and global function fields in characteristic \(p\)}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{}
\begin{abstract}
Let \(K\) be a global function field of characteristic \(p\).
We prove Kato's cohomological Hasse principle for \(\Z/p^m\) on
regular proper \(K\)-schemes, with either henselian or completed
local fields. Over a finite field we prove exactness of the
augmented Kato complex of a smooth proper connected variety in
every dimension. The proof uses resolution of surfaces and
alterations in higher dimension. The main field calculation is
detection of top classes with arbitrary discrete coefficients
by valuations of rank one. It leads to a norm theorem in which
the alterations can be required to come from a prescribed
subfield. We use it to lift cycles together with their boundary
relations. On a regular projective scheme a single rational
differential bounds the resulting cycle after passage to a
suitable section. The same argument proves acyclicity for
regular models over henselian local rings of curves.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Statements and proof strategy}\label{sec:intro}

The Brauer reciprocity sequence determines a global Brauer class
from its local invariants, with their sum as the only relation.
Kato asked for the corresponding statement on a smooth proper
variety, with the Brauer groups of the closed points linked by
residues from successive dimensions. In the characteristic of
the field, even the comparison of the two common meanings of
a local term, the henselization and the completion, requires care.

Let \(C\) be a smooth projective integral curve over a finite field \(k\)
of characteristic \(p\), and put \(K=k(C)\). At a closed point \(v\) set
\[
 R_v=\cO_{C,v}^{\henc},\qquad H_v=\Frac R_v,\qquad
 L_v=\widehat K_v.
\]
Fix \(m\geq 1\) and write \(\La_m=\Z/p^m\). For a field \(E\) of
characteristic \(p\) we use the convention
\[
 \La_m(j)=W_m\Omega^j_{\log}[-j],\qquad
 T_{j,m}(E)=H^{j+1}_{\et}(E,\La_m(j)).
\]
All schemes of finite type considered below are separated. For a scheme
\(X\) over \(K,H_v\) or \(L_v\), let
\[
 \KC^{(1)}_i(X;m)=
 \bigoplus_{x\in X_{(i)}}T_{i+1,m}(\kk(x)),\qquad
 \KH^{(1)}_i(X;m)=H_i(\KC^{(1)}_\bullet(X;m)).
\]
Here \(X_{(i)}\) denotes the points whose closure has dimension \(i\)
over the indicated field. The arrows are Kato's residue maps,
summed over the branches of the normalization and followed by
corestriction. On a scheme over a finite field we use
\(\KC^{(0)}_i(X;m)=\bigoplus_{x\in X_{(i)}}T_{i,m}(\kk(x))\).
The complexes depend only on the reduction.

\begin{theorem}\label{thm:main}
Let \(X\) be a nonempty connected regular proper \(K\)-scheme.
For each \(v\) take \(F_v=H_v\) or \(L_v\). Restriction induces
isomorphisms
\begin{equation}\label{positive}
 \KH^{(1)}_i(X;m)\ \simeqq\
       \bigoplus_{v\in |C|}\KH^{(1)}_i(X_{F_v};m)\qquad (i>0)
\end{equation}
and an exact sequence
\begin{equation}\label{zero}
 0\longrightarrow\KH^{(1)}_0(X;m)\longrightarrow
 \bigoplus_v\KH^{(1)}_0(X_{F_v};m)
 \xrightarrow{\ \sum\inv\ }\La_m\longrightarrow0 .
\end{equation}
On a closed point \(z\) over \(F_v\) the last map is the invariant
of \(\Br(\kk(z))[p^m]\), with \(a/p^m\) identified with \(a\bmod p^m\).
The restriction of complexes has finite support on every chain and is
injective in each degree.
\end{theorem}

For smooth \(X\) and completed places this is the \(p\)-part of
Kato's Conjecture 0.4 \cite[p.~144]{Kato}. Kato proved the curve
case in \cite[Theorem 0.6]{Kato}. In particular the result here gives the assertion
of Hiranouchi and Sugiyama \cite[Conjecture 4.12]{HS}.
The theorem also treats regular generic fibres that become singular
after a purely inseparable extension. The distinction occurs already for
the generic fibre of a morphism between smooth varieties over \(k\).

\begin{theorem}\label{thm:finite}
For every nonempty connected smooth proper variety \(Y\) over a
finite field of characteristic \(p\), the sequence
\[
 0\to T_{d,m}(k(Y))\to\!\!
   \bigoplus_{x\in Y_{(d-1)}}T_{d-1,m}(\kk(x))\to\cdots\to\!\!
   \bigoplus_{x\in Y_{(0)}}T_{0,m}(\kk(x))
                    \longrightarrow\La_m\to0
\]
is exact, with \(d=\dim Y\). The last map sums the values of
the characters on arithmetic Frobenius. For \(d=0\) there is
just one point term before the augmentation.
\end{theorem}

Three further conclusions are relevant to the comparison.
For any finite type \(K\)-scheme the cokernel with henselian places
is the geometric Milnor complex with \(G_K\)-coinvariants taken
in each degree (Theorem~\ref{thm:comparison}). Passage to the
completion gives a quasi-isomorphism on the local complex, even
though it can add points (Theorem~\ref{thm:complete}). For a regular
proper flat \(R_v\)-model the total Kato complex is acyclic. Thus
its special fibre computes the Kato homology of its generic fibre
by specialization (Theorem~\ref{loc:projective} and
Corollary~\ref{thm:local}). No condition on the multiplicities
or singularities of the special fibre enters this assertion.

For singular proper schemes there is still a uniform description.
Given a proper \(X/K\), we construct a finite free integral
complex \(W\), supported in degrees \(0,\ldots,\dim X\), whose
reduction modulo every \(n\ge1\) computes the corresponding
arithmetic cone (Theorem~\ref{app:models}). Its construction
uses only the components dominating \(C\) in a simplicial diagram
over a proper model of \(X\). The finite choice of that diagram
is made separately in the appendix. Even a rational curve with
one split node can contribute positive homology
(Example~\ref{ex:node}).

\subsection*{Previous results}
For finite fields Jannsen \cite[Theorem 0.10]{J} proves the
cohomological Hasse principle under resolution. Kerz and Saito
\cite[Theorem 8.1]{KS} prove it for invertible coefficients and,
in the projective case, for the characteristic prime in degree
\(a\) under their condition \((G)_{p,a-2}\), in particular for
\(a\le4\). Their henselian local case in \cite[\S8, case (ii)]{KS}
assumes the coefficient prime invertible on the base. Their
Theorems 8.3 and 8.4 give the global and open base statements
for invertible coefficients. In \cite[Proposition 4.10,
Theorem 4.11 and Lemma 4.14]{J} Jannsen treats the arithmetic
comparison, rigidity and the cokernel description for invertible
coefficients. His Theorem 0.11 states the geometric coinvariant
assertion under resolution over the perfect hull. See also
\cite[Theorem 4.19]{J} for the divisible coefficient argument.
The comparison with arithmetic residue complexes at \(p\) needs a
separate calculation. For instance, passing to algebraically
closed constants can change the residue field of a branch even
when there is a unique branch (Example~\ref{ex:pure}).

There is now an alternative source of the geometric input in the
finite field theorem. The strict log resolution statement over
perfect fields of positive characteristic in the formal development
\cite{Res} provides \((G)_{p,q}\) in all degrees. Applied with a
proper closed set as boundary on a smooth projective variety, it
gives a projective birational blowup with strict normal crossings
reduced inverse image. Its generic degree is one. This supplies
the finite field input to a proof via \cite{KS}. Our proof below
uses no resolution theorem for arbitrary varieties in dimension
greater than two. We use the classical resolution of surfaces
\cite{CJS}, local uniformization for a single Abhyankar valuation
\cite{alt:KK}, and subdivisions of toroidal pairs \cite{alt:IT}.
The latter pairs have explicit monomial charts.

\subsection*{How the proofs fit together}
The point groups in the two complexes are one cohomological degree
above the \(p\)-rank of their fields. This permits two different
reductions. First separate a top symbol into the directions of
the base and of a geometric function field. This is the relative
Frobenius calculation of Sections~\ref{sec:frob} and \ref{sec:norms}.
Second, at a valuation without transcendence defect, pass from
the top group to the top group of the residue field, replacing
the coefficient module by its inertia coinvariants. We use the
second reduction with modules that can be ramified and infinite.

\begin{enumerate}
\item Sections~\ref{surf:sec}--\ref{det:section} prove the detection
theorem for such modules. On a surface one has to retain stabilizers
of closed points in a curve. For the passage to the next dimension
one needs an equivariant splitting on analytic annuli.
The positive characteristic difficulty is that the order of a
stabilizer need not be invertible. We find a point fixed by a
Sylow subgroup with controlled separable residue degree and average
only over the remaining cosets. In Sections~\ref{sec:comparison}
and \ref{sec:completion} the field calculation gives the local
comparison, using the generalized Jacobian of a curve with
reduced modulus for the change of local field.
\item Sections~\ref{alt:section} and \ref{alt:norm-section}
prove generation by norms from smooth alterations. A single
alteration of degree divisible by \(p\) need not allow division
by its degree. We choose alterations controlling the residue
degrees at finitely many points. The obstruction to generation
lies in the group tested by Theorem~\ref{det:main}. Successive
residues reduce the last tests to finite fields and global
function fields. Section~\ref{sel:section} gives a related
Galois construction used for proper schemes.
\item To bound an \(a\)-cycle, one must also lift the cancellations
of its residues. Sections~\ref{lift:sec-matrix}--\ref{emb:section}
do this simultaneously on a diagram of smooth projective
varieties of dimension at most \(a\), then realize it by
intersections of divisors. Section~\ref{proj:section} cuts the
ambient variety to dimension \(a+1\). A residue lifting argument
on an affine complement, with a trace correction on the vertical
curves, bounds the cycle. This proves the projective assertions
over both bases.
\item Section~\ref{sec:cones} compares the arithmetic cone of a
generic fibre with its total model. In Section~\ref{hor:section}
we take a proper model which may be singular and compute the cone
by the horizontal connected components of a simplicial diagram.
For a regular generic fibre one can contract the augmented
component complex by filtering by the integral images of the
simplices. This gives the passage to proper schemes without a
regular compactification. Section~\ref{sec:consequences} draws the
arithmetic conclusions.
\end{enumerate}

\section{Top symbols and the relative Frobenius}\label{sec:frob}

Write \(F_s\) for a separable closure of a field \(F\), \(\bF\)
for its algebraic closure and \(G_F=\Gal(F_s/F)\). We put
\[
 \nu_{a,m}(F)=\KM_a(F)/p^m,\qquad
 \pdim F=\log_p[F:F^p].
\]
We omit \(m\) when \(m=1\). A top symbol on \(F\) means a symbol
of degree \(\pdim F\). In what follows the \(p\)-ranks are finite.
A finitely generated extension of transcendence degree \(r\) raises
the \(p\)-rank by \(r\). This follows first for a rational function
field and then for a finite extension by comparing degrees over
the fields of \(p\)-th powers.

\subsection{Conventions on residues and coefficients}

We shall use the differential symbol theorem and the absence of
\(p\)-torsion in Milnor \(K\)-theory in characteristic \(p\)
\cite[Theorem 2.1 and Corollary 2.8]{BK}, \cite[Theorem 8.1]{GL}. In particular
\begin{equation}\label{fieldH}
 T_{a,m}(F)=H^1(G_F,\nu_{a,m}(F_s)),\qquad
 \nu_{a,m}(F_s)^{G_F}=\nu_{a,m}(F).
\end{equation}
For the second assertion at level one use descent of differentials
under separable algebraic extensions and the Cartier criterion
for logarithmic forms. At higher levels lift invariant symbols
modulo \(p\), subtract the lifts and proceed by induction, using
\(p\)-torsion freeness. The same argument, lifting a basis modulo
\(p\), shows that \(\nu_{a,m}(F)\) is free over \(\La_m\), possibly
of infinite rank. Indeed reduction gives generators by repeated
division by \(p\), and division of any relation by the common
power of \(p\) shows linear independence.

For positive \(a',b'\) there is a natural exact sequence
\begin{equation}\label{layers}
 0\longrightarrow T_{a,a'}(F)
 \xrightarrow{\ p^{b'}\ }T_{a,a'+b'}(F)
 \longrightarrow T_{a,b'}(F)\longrightarrow0 .
\end{equation}
The first map is induced by lifting Milnor symbols and multiplying
by \(p^{b'}\). In the long exact sequence the preceding map on
invariants is surjective by \eqref{fieldH}, and \(G_F\) has
\(p\)-cohomological dimension at most one. All the maps commute
with residues and corestrictions. We use the convention
\(\partial\{u_1,\ldots,u_a,\pi\}=\{\bar u_1,\ldots,\bar u_a\}\)
for units \(u_i\) and a uniformizer \(\pi\). Compared with the
uniformizer in the first position in \cite[\S1]{Kato} and
\cite[\S0.7(I.2)]{JSS}, the differential
out of degree \(i\) in \(\KC^{(s)}\) has been multiplied by
\((-1)^{i+s-1}\). The change of basis in degree \(i\) is
\((-1)^{i(i-1)/2+si}\). In particular the map in degree zero is
unchanged. We use the same convention on geometric Milnor complexes.

We recall two functorial properties. At the excellent discrete
valuation rings considered here, with residue field of \(p\)-rank
\(a-1\), the residue on \(T_{a,m}\)
can be computed after henselization by the Milnor residue over the
strict henselization, followed by \(H^1\) of the residue field.
For finite extensions the corestriction is induced by the Milnor
norm on separable closures, summing over the separable factors.
These are the descriptions of \cite[\S0.7(I.2--3), (II)]{JSS}.
We use finite support, \(\partial^2=0\), proper pushforward and
\'etale restriction as in \cite[\S1]{Kato} and \cite[\S3]{JSS}.
For Milnor groups we use the norm, projection and residue rules of
\cite[\S\S1--4]{Rost}. A proper pushforward on a point is zero
if the image has smaller dimension. With these conventions all
localization sequences below are sequences of actual chain complexes.

\begin{lemma}\label{lem:pure}
Let \(B/A\) be finite purely inseparable and \(\pdim A=d\).
Then \(N_{B/A}:\KM_d(B)\to\KM_d(A)\) is an isomorphism.
For \(A=B^{p^u}\) it is induced by the field isomorphism
\(z\mapsto z^{p^u}\). The assertions hold modulo \(p^m\) and for
corestriction on \(T_{d,m}\).
\end{lemma}
\begin{proof}
For a finite purely inseparable extension of degree \(b\),
restriction after norm is multiplication by \(b\), by the base change
formula with the unique factor of length \(b\). Norm after restriction
is also multiplication by \(b\), by projection. Thus restriction and
norm are injective on integral Milnor groups. For the full power
subfield the two proposed maps agree after restriction, since a
\(d\)-fold symbol is multiplied by \(p^{ud}=[B:B^{p^u}]\).
This proves the assertion for the full power subfield. In general
insert \(A\) between \(B^{p^u}\) and \(B\) for large \(u\).
Both norm factors are injective and their composite is bijective.
The proof applies after separable extension of scalars, so taking
\(H^1\) gives the last assertion.
\end{proof}

\subsection{The field isomorphism}

For a finitely generated extension \(E/F\) of transcendence degree \(r\)
put
\[
 W_m(E/F)=\bigoplus_{\eta}\nu_{r,m}(E_{\bar F,\eta}).
\]
Here the fields \(E_{\bar F,\eta}\) are the reduced factors of
\(E\otimes_F\bF\). There are finitely many, indexed by embeddings
of the separable constant field of \(E/F\). Indeed an algebraic
base change is integral of dimension zero, and after the finite
separable constants have split, adjoining the remaining purely
inseparable constants adds no primes. We always use one summand
per factor.

\begin{proposition}\label{prop:relative}
Suppose \(\pdim F=e\) and set \(d=e+r\). There are natural
isomorphisms
\begin{align}
 \nu_{e,m}(F_s)\otimes_{\La_m} W_m(E/F)
   &\simeqq \bigoplus_{\xi}\nu_{d,m}(E_{F_s,\xi}),\label{tensor}\\
 T_{d,m}(E)&\simeq
 H^1\bigl(G_F,\nu_{e,m}(F_s)\otimes_{\La_m} W_m(E/F)\bigr),
 \label{relativeH}
\end{align}
where \(E_{F_s,\xi}\) are the field factors over \(F_s\).
The first isomorphism is \(G_F\)-equivariant. The second commutes
with restriction to separable algebraic extensions of \(F\), with
the sum over factors understood. In particular
\begin{equation}\label{constantkill}
                 T_{d,m}(E_{F_s,\xi})=0 .
\end{equation}
\end{proposition}

We give the proof in detail. Its essential point is that after passage
down a sufficiently long relative Frobenius tower a \emph{given}
top form involves only finitely many geometric logarithmic forms.
The length of the tower may depend on the form.

\subsubsection*{The top Cartier calculation}
For a field \(B\) of \(p\)-rank \(d\), write \(C_B\) for the absolute
Cartier operator on top forms. We have
\begin{equation}\label{cartier}
 \nu_d(B)=\ker(1-C_B:\Omega_B^d\to\Omega_B^d),\qquad
 T_d(B)=\Omega_B^d/(1-C_B)\Omega_B^d .
\end{equation}
Here and below differentials are absolute. The kernel formula follows
from the logarithmic differential symbol and the Cartier isomorphism,
since top forms are closed. Over \(B_s\) the operator \(1-C\) is
surjective. In a logarithmic volume basis this follows by taking a
\(p\)-th power as coefficient and solving an Artin--Schreier equation.
The additive group of \(\Omega^d_{B_s}\) has vanishing positive
Galois cohomology by separable base change and additive Hilbert 90.
This proves the cokernel formula.

For example, the vanishing on a strict henselization needed in
the residue description can be seen directly. Let \(B\) be its
fraction field. With lifts \(z\) of a residue \(p\)-basis and a
uniformizer \(\pi\), the list \(z,\pi\) is a \(p\)-basis, by
independence and the rank count. In the corresponding logarithmic
volume basis write \(f=\sum_{I,j}c_{I,j}^p z^I\pi^j\), with
exponents from zero to \(p-1\). For the normalized valuation,
\[
  v(f)=\min_{I,j}\{p v(c_{I,j})+j\},\qquad
  v(c_{0,0})\geq\lceil v(f)/p\rceil .
\]
Only one \(j\) contributes to the minimum, and independence of
the residue monomials prevents cancellation. Cartier takes the
coefficient to \(c_{0,0}\). Iterating gives an integral coefficient
in the same class. An Artin--Schreier equation for that coefficient
has a solution by strict henselianity. Thus \(T_d(B)=0\) and
\eqref{layers} proves the assertion at all levels.

For a \(p\)-basis \(z_1,\ldots,z_{d-1},x\), set
\[
 B'=B^p(z_1,\ldots,z_{d-1}),\quad X=x^p,\quad
 \Gamma=\bigwedge_{i=1}^{d-1}\dd\log z_i .
\]
Let \(P_x\) take the constant term in the basis \(1,x,\ldots,x^{p-1}\)
over \(B'\). The operation
\begin{equation}\label{projection}
 f\Gamma\wedge\dd\log x\ \longmapsto\
 P_x(f)\Gamma\wedge\dd\log X
\end{equation}
commutes with Cartier and induces the norm and corestriction in
\eqref{cartier}. To check commutation, expand \(f\) in the \(p\)-basis.
Only its term of the form \(g^p z^0 x^0\) contributes to either
composite. Expanding \(g\) in powers of \(x\) shows that both
composites have coefficient \(P_x(g)\).

For the norm it suffices to check symbols. After a finite separable
extension of \(B'\), the polynomials of degree less than \(p\) in \(x\)
occurring in the entries split into linear factors. Such an extension
preserves the \(p\)-bases, and restriction on logarithmic forms is
injective. A Steinberg relation applied to \((x-b)/(c-b)\), for
\(b\ne c\), reduces two nonconstant factors to terms with at most one.
For a repeated factor use \(\{u,u\}=\{u,-1\}\).
A symbol drawn entirely from \(B'\) vanishes in \(\nu_d(B)\).
For the remaining symbols use \(N(x-c)=X-c^p\) and
\[
                 P_x\!\left(\frac{x}{x-c}\right)=\frac{X}{X-c^p}.
\]
In the differentials of the other entries, the \(\dd X\) terms
disappear on wedging with \(\dd\log(X-c^p)\). This proves
\eqref{projection} on the kernel. The same calculation over separable
closures, followed by the connecting map used in \eqref{cartier},
proves it on the cokernel.

\subsubsection*{A stable space of relative forms}
Work first over the separably closed field \(b=F_s\) with a regular
function field \(P/b\) of transcendence degree \(r\). Put
\(P_j=bP^{p^j}\), \(P_g=P\bF\). Choose a \(p\)-basis of \(b\)
and complete it by \(x_1,\ldots,x_r\) to one of \(P\).
Write \(\Gamma\) for the logarithmic volume of the base and
\(\Delta_j=\bigwedge_\alpha\dd\log x_\alpha^{p^j}\) in \(P_j\).
These are bases in the indicated directions by regularity.
Starting with \(f\Gamma\wedge\Delta_0\), apply \eqref{projection}
to each relative variable in succession, obtaining
\(f_j\Gamma\wedge\Delta_j\). On \(P_g\) the same calculation reads
\begin{equation}\label{geomCartier}
            C_{P_g}^{\,j}(f\Delta_0)= f_j^{1/p^j}\Delta_0 .
\end{equation}
Indeed \(P_j\bF=P_g^{p^j}\). At the first step Cartier in the
geometric field takes the \(p\)-th root of the relative constant
term. Transporting successive steps by the power isomorphisms
gives the formula.

The iterates on the left belong to a finite dimensional
\(\bF\)-space stable under \(C_{P_g}\). To see this, take any normal
projective model of \(P_g\) and an effective Cartier divisor bounding
the poles of the initial form. Such a bound is obtained using
hypersurfaces through the finitely many polar divisors. At a point
of codimension one a pole of order at most \(h\geq0\) is reduced to
one of order at most \(\lceil h/p\rceil\). Multiply by a uniformizer
to the power \(p\lceil h/p\rceil\) and use preservation of regular
forms by Cartier. The sections of the reflexive sheaf of top forms
with the chosen pole bound therefore give the required space.

On the eventual image of this space Cartier is bijective and has
a basis \(v_\lambda=h_\lambda\Delta_0\) of fixed forms. We give
the linear algebra argument. The images are vector subspaces by
perfection and stabilize by finite dimension. Write \(A\) for the
inverse of Cartier on the stable image, so \(A(cv)=c^p A(v)\).
In a nonzero space take \(v\ne0\) and the first dependence
\(A^n v=\sum_{j=0}^{n-1}a_j A^jv\). Bijectivity implies \(a_0\ne0\).
To obtain a fixed vector \(\sum_{j=0}^{n-1}x_j A^jv\), solve
\[
 x_{-1}=0,\qquad x_j=x_{j-1}^p+a_j t^p\quad(0\le j<n),
                          \qquad x_{n-1}=t .
\]
The last equation has degree \(p^n\), leading coefficient
\(a_0^{p^{n-1}}\) and derivative \(-1\) after moving \(t\) to
the left. It has a nonzero solution over \(\bF\). Pass to the
quotient by this fixed line and argue by induction. A lift of a
fixed vector modulo the line can be corrected on the line by
solving one Artin--Schreier equation.
Any \(\F_p\)-independent family of fixed vectors is independent
over \(\bF\), as one sees by applying the operator to a shortest
relation normalized to have first coefficient one and subtracting.
The \(v_\lambda\) are geometric logarithmic forms by \eqref{cartier}.

Represent each \(v_\lambda\) by a sum of Milnor symbols. For large
\(j\), raising every entry to \(p^j\) gives a symbol sum
\(v_{\lambda,j}\) over \(P_j\). Indeed \(P_g\) is the union of
\(P b^{1/p^n}\). Any prescribed finite set of symbol relations also
descends in this way. For the relative differential calculation
use the base change isomorphism
\[
 \Omega^r_{P_j/b}\otimes_{P_j}P_g^{p^j}
                \simeq\Omega^r_{P_g^{p^j}/\bar F}.
\]
Transport along \(P_g\simeqq P_g^{p^j}\), \(z\mapsto z^{p^j}\),
acting also on the constants, takes \(h_\lambda\Delta_0\)
to \(h_\lambda^{p^j}\Delta_j\) in the space on the right.
This is the relative part of \(\dlog v_{\lambda,j}\), computed
before any further extension to \(P_g\) that would kill the
differentials of the powered variables.
Terms involving a base differential vanish after wedging with
\(\Gamma\). Formula \eqref{geomCartier} now gives, for sufficiently
large \(j\),
\begin{equation}\label{separation}
 f_j\Gamma\wedge\Delta_j
       =\sum_\lambda c_\lambda\Gamma\wedge\dlog v_{\lambda,j},
                       \qquad c_\lambda\in b .
\end{equation}
Initially the coefficients lie in \(\bF\). The elements
\(h_\lambda^{p^j}\) lie in \(P_j\) by the relative differential
calculation, and are linearly independent over \(\bF\).
As \(P_j\) and \(\bF\) are linearly disjoint over \(b\), comparison
in \(P_j\otimes_b\bF\) puts the coefficients in \(b\).

\subsubsection*{Construction and proof at all levels}
For \(u\in\nu_{e,m}(b)\), \(v\in\nu_{r,m}(P_g)\) define
\begin{equation}\label{definitionPhi}
        \Phi_P(u\otimes v)=N_{P/P_j}^{-1}(u\cdot v_j)
                     \quad (j\ \text{sufficiently large}).
\end{equation}
Here the norm is on top symbols and \(v_j\) is obtained by powering
the entries of a representative of \(v\), as above. To verify
independence of the level it suffices to use symbols nonzero modulo
\(p\). They generate at every finite level by successive reduction
modulo \(p\). The entries of such a symbol form a \(p\)-basis of
\(P_g\). Their \(p^j\)-th powers give a basis of relative parameters
for \(P_j/P_{j+1}\), as can be checked after extension by \(\bF\)
using regularity. Taking norms one parameter at a time, the
projection formula raises each of these entries to its \(p\)-th
power and leaves the base symbol outside the norm. This gives
\(u\cdot v_{j+1}\). Two presentations agree at all sufficiently
large levels because the relation between them uses only finitely
many elements of \(P_g\). This proves well-definedness and bilinearity.

At level one, take the initial form in \eqref{separation} to be
logarithmic. Its image is Cartier fixed by \eqref{projection}.
Cartier is multiplicative on closed forms. Since the
\(\dlog v_{\lambda,j}\) are fixed and their relative coefficients
are independent over \(b\), each \(c_\lambda\Gamma\) is fixed.
Thus \eqref{separation} proves surjectivity of \(\Phi_P\).
For injectivity, express a putative kernel element using a finite
\(\F_p\)-independent family of geometric logarithmic forms. The
independence argument for fixed vectors above applies to this family.
Taking the norm to a common deep level and comparing the relative
coefficients shows that each base form vanishes. This proves
injectivity. The source and target in \eqref{definitionPhi} are free
\(\La_m\)-modules, and the map reduces to the level one map.
Comparison on the successive quotients of the \(p\)-power filtration
proves the isomorphism for every \(m\).

If the initial form is arbitrary, each \(c_\lambda\Gamma\) in
\eqref{separation} is in the image of \(1-C_b\), since \(b\) is
separably closed. Wedging with a fixed logarithmic form preserves
this property. Equations \eqref{cartier} and \eqref{projection} and
Lemma~\ref{lem:pure} give \(T_d(P)=0\). Sequence \eqref{layers}
gives \(T_{d,m}(P)=0\) for every \(m\).

For a general factor \(P=E_{F_s,\xi}\), the fields \(P_j/b\) are
regular for large \(j\). Indeed choose a separating transcendence
basis for \(P_g/\bF\) and a finite separable presentation over it.
Descend this presentation, the original generators of \(P\), and
the rational expressions relating the two systems of generators to
\(b^{1/p^j}\) for large \(j\). The resulting field is \(P b^{1/p^j}\)
and is separably generated, with no further algebraic constants
since \(b^{1/p^j}\) is separably closed. Taking \(p^j\)-th powers
gives the assertion. The geometric field at this stage is
\(P_g^{p^j}\). Lemma~\ref{lem:pure} on both sides, with the power
isomorphism on the geometric side, transports the construction to
\(P\). Formula \eqref{definitionPhi} still describes it. In particular
it is equivariant under simultaneous transport of the fields and
their constants.

This proves \eqref{tensor} and \eqref{constantkill}.
For \eqref{relativeH}, take the kernel of \(G_E\to G_F\) for a
chosen embedding of the constants. It is the absolute Galois group
of the corresponding \(P\). Its invariants on \(\nu_{d,m}(E_s)\)
are \(\nu_{d,m}(P)\) and its first cohomology vanishes. Inflation
therefore gives an isomorphism for \(H^1\) of the image subgroup
in \(G_F\). This subgroup is the stabilizer of the factor, so
Shapiro's lemma gives \eqref{relativeH}. Passing to a separable
algebraic extension of \(F\) simply restricts the group and
regroups the factors into orbits. This finishes the proof of
Proposition~\ref{prop:relative}. \hfill\(\square\)

\begin{corollary}\label{cor:kill}
For \(E\) finitely generated of transcendence degree \(d\) over a
finite field \(k_0\), each element of \(T_{d,m}(E)\) vanishes in
every factor after a constant extension of \(k_0\) of degree \(p^t\),
for some \(t\geq0\). A single \(t\) suffices for finitely many
elements in finitely many fields over \(k_0\).
\end{corollary}
\begin{proof}
Apply \eqref{constantkill} with \(F=k_0\) and use continuity under
algebraic extensions to obtain some finite constant extension.
Factor its degree as \(p^t b\) with \(p\nmid b\). On each factor at
the intermediate level of degree \(p^t\), restriction followed by
the sum of corestrictions for the remaining finite \'etale algebra
is multiplication by \(b\), which is a unit in \(\La_m\).
Take the maximum of the finitely many exponents.
\end{proof}

\section{Norms and horizontal residues}\label{sec:norms}

For a finite type \(F\)-scheme \(X\) define
\[
 M_i(X;m)=\bigoplus_{x\in X_{(i)}}\nu_{i,m}(\kk(x)),\qquad
 D^F_\bullet(X;m)=M_\bullet(X_{\bar F};m)_{G_F}.
\]
We use the Milnor residue differential on \(M_\bullet\).
Coinvariants in this definition are taken on chains. In particular,
an element representing a cycle in \(D^F\) can have a nonzero
boundary on \(X_{\bar F}\).

\begin{lemma}\label{lem:functor}
In \eqref{relativeH}, corestriction for a finite extension of point
fields of the same relative transcendence degree is induced by the
sum of Milnor norms on the geometric fields. For a divisorial
valuation trivial on \(F\), the residue is induced by the geometric
residues with their branch norms. The base factor
\(\nu_{e,m}(F_s)\) is unchanged.
\end{lemma}

\begin{proof}
We first check the assertions on the groups in \eqref{tensor},
over \(b=F_s\). Suppress \(m\) in this proof.
For a finite extension \(P/Q\) of regular function fields over \(b\),
the finite extension \(P_g/Q_g\) is obtained by extending constants
and has the same degree. The norm of a geometric symbol and the
relation giving this norm can be computed over \(b^{1/p^j}\) for
large \(j\). Indeed at every finite stage the field extension is a
base change with tensor product a field, and the norm commutes with
this restriction. Apply the \(p^j\)-power field isomorphism to the
finite stage. The result is the norm for \(P_j/Q_j\) on the powered
symbols. Using the projection formula for the base factor and norm
transitivity gives precisely the assertion for \(\Phi\).
For arbitrary \(P/Q\) first pass to a common deep level where both
are regular. Transitivity gives
\[
        N_{P/Q_j}=N_{Q/Q_j}N_{P/Q}=N_{P_j/Q_j}N_{P/P_j}.
\]
The outer vertical norms in this comparison are isomorphisms.
On the geometric fields they are the full power maps by
Lemma~\ref{lem:pure}. This argument explains why no length from a
nonreduced constant extension multiplies the geometric norm.

For the residue, let \(w\) be a horizontal divisorial valuation of
\(P\), \(Q=\kk(w)\), and write \(P_g=P\bF,\ Q_g=Q\bF\).
There is a unique extension \(\widetilde w\) to \(P_g\) since the
extension is purely inseparable. Put \(q_*=\kk(\widetilde w)\).
It is a finite purely inseparable extension of \(Q_g\).
Indeed the extension is algebraic and purely inseparable, and
the extended valuation has rational rank one and residue
transcendence degree \(r-1\). Using an element of positive value
and lifts of a residue transcendence basis gives a rational function
subfield over which \(P_g\) is finite. This proves discreteness and
finite generation of the residue field. In a normalization after
geometric base change \(\widetilde w\) is the corresponding branch.
One can see uniqueness already on the affine normal model before
base change. An integral element of its geometric normalization
has some \(p\)-power in the original fraction field, integral over
the original normal ring, hence in that ring.

In the direction of \eqref{definitionPhi}, the desired equality is
\begin{equation}\label{branch}
       \partial_w\Phi_P
       =\Phi_Q(1\otimes N_{q_*/Q_g}\partial_{\widetilde w}).
\end{equation}
There is a small issue in this formula. For \(w_j=w|_{P_j}\), the
field \(Q'_j=\kk(w_j)\) can be larger than \(b Q^{p^j}\).
We keep the actual field \(Q'_j\) throughout.

Realize \(\widetilde w\) as a divisor on a normal model over
\(\bF\), for instance by normalizing a model of the rational
subfield just used. Near its generic point the model and divisor
are smooth, and the divisor has a single equation. Descend this
neighbourhood, its equation and its function field presentation
to \(b^{1/p^{j_0}}\). Include rational expressions in both directions
relating the coordinates to generators of \(P\). Increasing \(j_0\)
gives the function field \(P b^{1/p^{j_0}}\), regular over that
constant field, and a geometrically integral divisor with a
parameter that remains a parameter over \(\bF\). After taking
\(p^{j_0}\)-th powers we obtain a regular function field \(P_{j_0}/b\)
with a geometrically regular divisor near its generic point.
Its residue field is \(Q'_{j_0}\), regular over \(b\).
More explicitly, let \(A_0\) be the discrete valuation ring of
the descended divisor over \(b_{j_0}=b^{1/p^{j_0}}\), with
parameter \(\pi\). For \(b_j=b^{1/p^j}\), \(j\ge j_0\),
the localization of \(A_0\otimes_{b_{j_0}}b_j\) at \((\pi)\)
is a discrete valuation ring with residue field
\(\kk(A_0)\otimes_{b_{j_0}}b_j\). This tensor product is a field
by geometric integrality and algebraicity of the constant extension.
The same statement holds at \(\bar F\). Applying the \(p^j\)-power
field isomorphisms therefore gives
\begin{equation}\label{goodlevel}
 Q'_j=b(Q'_{j_0})^{p^{j-j_0}},\qquad
 Q'_j\bF=q_*^{p^j}\qquad(j\geq j_0).
\end{equation}

At the good level, decompose the entries of a finite collection of
geometric symbols into units and powers of the parameter. At a
sufficiently deep level their powered entries are defined on the
field there, the powered parameter is a uniformizer and the powered
units have the corresponding powered residues. Taking the residue
of a product with a base symbol on the left therefore commutes
with \eqref{definitionPhi}, by the last-slot convention.
More explicitly, for an elementary tensor \(u\otimes v\) and
large \(j\) the calculation reads
\[
       N_{Q/Q'_j}\partial_w\Phi_P(u\otimes v)
            = u\cdot(\partial_{\widetilde w}v)^{[p^j]} .
\]
The brackets mean transport of the individual entries by the
power field isomorphism. Their residues at this stage lie in
\(Q'_j\). The norm-residue formula brings the identity back to
the good level. To return to \(P\), use
\[
  \partial_{w_{j_0}}N_{P/P_{j_0}}=N_{Q/Q'_{j_0}}\partial_w.
\]
On the geometric side the norm from \(q_*\) to \(q_*^{p^{j_0}}\)
is the power isomorphism. By \eqref{goodlevel} it factors through
\(Q_g\) as \(N_{Q_g/Q'_{j_0}\bar F}N_{q_*/Q_g}\).
The norm compatibility proved above and cancellation of the
top pure norms give \eqref{branch}.

Finally, separable algebraic constants are unramified at \(w\).
A cocycle obtained by inflation from the constants has its values
in the Milnor group over the compositum with these constants.
After restriction to a henselian branch the description in
\cite[\S0.7(I.3)]{JSS} applies the Milnor residue to those values.
For clarity, in a finite separable extension write \(H\) for
the lower absolute group, \(N\) for the upper group, \(R\)
for the kernel of restriction to the constants in \(H\), and
\(S=N\cap R\). Factor the transfer through \(RN\). Use representatives
in \(R\) for \(RN/N=R/S\) as sets of left cosets. If \(h r=r'n\)
with \(h\in RN\) and \(n\in N\), the image of \(n\) in
\(N/S=RN/R\) equals \(hR\). For a cocycle \(a\) inflated from
\(N/S\) the transfer formula accordingly reads
\[
 \big(\cor_N^{RN}\operatorname{inf}_{N/S}^{N}a\big)(h)
                  =\sum_{r'\in R/S} r'a(hR).
\]
The sum is the norm on the values within a factor. Transfer from
\(RN\) to \(H\) gives transfer on the constant stabilizers in
Shapiro's lemma. For the pure part the absolute groups are the
same and the map is the norm on cocycle values
\cite[\S0.7(II), (0.7.3)--(0.7.5)]{JSS}. This proves both
assertions in \(H^1\), including the sum over normalization branches.
\end{proof}

\begin{example}\label{ex:pure}
Take \(b\) separably closed of \(p\)-rank one, \(a\in b-b^p\),
and \(P=b(x,y)\). A model near a horizontal prime is given by
\[
                    x^p=a+y^p z,\qquad w=(y).
\]
The ideal \((y)\) is prime with residue field
\(Q=b(a^{1/p})(z)\). The local ring at this prime is a discrete
valuation ring. Over \(\bar b\) the normalization has parameter
\(u=(x-a^{1/p})/y\) along the curve, with \(z=u^p\).
Thus \(q_*=\bar b(u)\) and \(Q_g=\bar b(z)\).
On the geometric symbol \(\{u,y\}\), the operation on the right
of \eqref{branch} first gives \(\{u\}\) and then \(\{z\}\).
For example take \(\{a\}\) as base factor. In
\(P_1=b(z,y^p)\) the product is \(\{a,z,y^p\}\) and its residue
is \(\{a,z\}\) in \(Q'_1=b(z)\).
The unique preimage under \(N_{Q/Q'_1}\) is
\(\{a^{1/p},z\}\), exactly the result of \(\Phi_Q\).
This example exhibits the residue extension contributed by
normalization even on a rational function field.
\end{example}

\section{Detection on a surface with ramified coefficients}\label{surf:sec}

For a field \(A\) of characteristic \(p\) and a discrete
\(\F_p[G_A]\)-module \(M\) put
\[
 T_j(A,M)=H^1\bigl(G_A,\nu_j(A_s)\otimes M\bigr),\qquad
 \nu_j(A_s)=\KM_j(A_s)/p .
\]
Tensor products in this section are over \(\F_p\). We allow arbitrary
ramification of \(M\). For a valuation \(v\), write \(A_v^{\henc}\)
for the fraction field of the henselization of its valuation ring.
Choosing a prolongation to \(A_s\) identifies \(A_v^{\henc}\) with
the fixed field of its decomposition group \(D_v\subset G_A\).
Changing the prolongation conjugates the groups and gives the same
vanishing test.

\begin{theorem}\label{surf:thm}
Let \(F\) be a function field of transcendence degree two over a
finite field \(k\) of characteristic \(p\). Then
\begin{equation}\label{surf:inj}
 T_2(F,M)\longrightarrow
 \prod_{v}T_2(F_v^{\henc},M)
 \quad\text{is injective}
\end{equation}
for every discrete \(\F_p[G_F]\)-module \(M\), where \(v\) runs over
the nontrivial valuations of real rank one. If the action on \(M\)
factors through a finite group, the divisorial valuations suffice.
Here a divisorial valuation is the valuation of a prime divisor on
some normal projective model of \(F\) over \(k\).
\end{theorem}

For coefficients with finite image the proof uses the ordinary Kato
sequence on a smooth projective surface with a group action.
To preserve injectivity after passing to coinvariants we construct,
for any finite set of closed point orbits, a single integral curve
with a branch above each marked point having the full point
stabilizer. For a general discrete module the finite quotient
needed to test a class can vary with the valuation. We deal with
this issue at the end of the section.

\subsection{Descent from a splitting field}

\begin{lemma}\label{surf:descent}
Let \(B/A\) be a finite Galois extension of fields of characteristic
\(p\), with group \(G\), and let \(M\) be any \(\F_p[G]\)-module.
For every \(j\geq 0\), corestriction induces an isomorphism
\begin{equation}\label{surf:coinv}
              \bigl(T_j(B)\otimes M\bigr)_G
                   \simeqq T_j(A,M).
\end{equation}
For an extension \(A'/A\) write \(B\otimes_A A'=\prod_i B_i\).
Then \(T_j(A',M)\) identifies with
\[
           \left(\left(\bigoplus_i T_j(B_i)\right)\otimes M\right)_G .
\]
Under these identifications restriction is induced by the sum of
the restrictions from \(B\) to the \(B_i\). When \(A'/A\) is finite
separable, corestriction is induced by summing the corestrictions
from \(B_i\) to \(B\).
\end{lemma}

\begin{proof}
Over \(B\), each \(m\in M\) gives the coefficient homomorphism
\(1\mapsto m\). Follow it by \(\cor_{B/A}\). The resulting bilinear
map is invariant under the diagonal \(G\)-action. For the regular
module \(\F_p[G]\), the inverse of Shapiro's isomorphism is precisely
this map on tensors with the basis element of the identity coset.
This proves \eqref{surf:coinv} on free modules of arbitrary rank,
since continuous cohomology of discrete modules commutes with
filtered colimits. The left side is right exact in \(M\), and so
is the right side by \(\operatorname{cd}_p A\leq 1\). A free
presentation gives the assertion.

The group \(G\) is transitive on the factors \(B_i\), and the
stabilizer of any one of them is its Galois group over \(A'\).
Taking coinvariants on the sum thus gives \eqref{surf:coinv}
for that factor and its stabilizer. The assertion about restriction
is the base change formula for transfer along a finite \'etale
algebra, applied to the above tensors. Equivalently, in the coset
formula for transfer, the orbits of \(G_{A'}\) on the embeddings of
\(B\) give the factors \(B_i\), with the coefficient transported
along the same embedding. Transitivity of transfer in the towers
over \(A\) gives the assertion about corestriction.
\end{proof}

\subsection{Specializing finitely many Artin--Schreier classes}

Write \(\wp(z)=z^p-z\). We first give a calculation at a flag of
a smooth surface. It will allow us to choose the curve even where
the cover is wildly ramified.

\begin{lemma}\label{surf:arc}
Let \(l\) be a finite field of characteristic \(p\), let
\(R=l[[s,t]]\), and let \(0\ne g\in R\).
Suppose \(c_1,\ldots,c_a\in R[1/g]\) have nonzero classes in
\(l((s))((t))/\wp l((s))((t))\). There are positive integers
\(r,N,b\), with \(p\nmid r\), \(p\mid N\) and \(b\geq2\), such that
every equation
\[
             f\equiv t-s^N(1+s^r)\pmod{(s,t)^b}
\]
defines a regular branch \(R/(f)\simeq l[[s]]\) on which \(g\)
is nonzero and the images of all \(c_i\) in \(l((s))/\wp l((s))\)
are nonzero.
\end{lemma}

\begin{proof}
Expand each \(c_i\) in \(t\). If the lowest power is \(-m<0\),
\(p\mid m\), and its coefficient \(a(s)\) is a \(p\)-th power
in \(l((s))\), subtract
\(\wp(a(s)^{1/p}t^{-m/p})\). This raises the lowest exponent.
After finitely many steps each expression is either integral
in \(t\) or has leading term \(a(s)t^{-m}\) with
\[
              p\nmid m\quad\text{or}\quad a(s)\notin l((s))^p .
\]
The corrections belong to \(\Frac R\) and have denominators that
are products of powers of \(s,t\). In the integral case the constant
term in \(t\) has nonzero class modulo \(\wp\) in \(l((s))\), since
\(\wp\) maps the maximal ideal of \(l((s))[[t]]\) onto itself.

Take \(u=1+s^r\) with \(r\) sufficiently large and prime to \(p\).
Then all the coefficients \(a(s)u^{-m}\) in the second case are
outside \(l((s))^p\). Indeed, a nonzero term of \(a(s)\) of exponent
prime to \(p\) persists for large \(r\). If \(a(s)\) is a \(p\)-th
power, the term \(-m s^r\) of \(u^{-m}\) proves the assertion.
For each such expression fix an exponent \(j\) prime to \(p\)
with nonzero coefficient in \(a(s)u^{-m}\).

We substitute \(t=s^Nu\) for sufficiently large multiples \(N\)
of \(p\). To justify the substitution, any series
\(\sum_{i\geq -m}a_i(s)t^i\) occurring here, with \(m=0\) in
the integral case, satisfies
\[
                \ord_s a_i\geq -C(i+m+1)
\]
for a suitable \(C\). In fact, after factoring out the lowest
powers of \(t\) from numerator and denominator, invert the latter
by a geometric series about its nonzero constant coefficient in
\(l[[s]]\). The coefficient of order \(n\) needs at most \(n+1\)
inverse powers of that coefficient. This proves the bound and
shows that the series evaluation agrees with substitution in the
fraction. The first nonzero coefficient of \(g\) in \(t\) also
shows that \(g(s,s^Nu)\ne0\) for large \(N\).

In the integral case the positive powers of \(t\) now contribute
an element of \(s l[[s]]\), where \(\wp\) is surjective. In the
other case the lowest \(s\)-order is
\(h=-mN+\ord_s a\). All terms above the leading \(t\)-power have
order at least \((-m+1)N-2C\) for \(N>C\). Thus the chosen term of
exponent \(j-mN\) survives and \(j-mN<h/p<0\) for large \(N\).
An element \(\wp(z)\) of order \(h<0\) has \(\ord_s z=h/p\).
Its terms of exponent strictly below \(h/p\) all come from \(z^p\).
The surviving exponent is prime to \(p\), proving nonvanishing.

Finally, for \(b\geq2\) the indicated equation has linear term
\(t\), so the formal implicit function theorem gives a graph
\(t=\gamma(s)\) with \(\gamma(s)\equiv s^Nu\bmod s^b\).
For \(b\) large the denominator \(g\) remains nonzero and each
original fraction changes by an element of \(s l[[s]]\). Indeed
the numerator and denominator of each fraction change by elements
of \(s^b l[[s]]\), while their initial orders are fixed.
This preserves all the classes.
\end{proof}

\subsection{A curve with prescribed branch stabilizers}

\begin{proposition}\label{surf:curve}
Let a finite \(p\)-group \(G\) act faithfully over \(k\) on a smooth
projective integral surface \(X\) over the finite field \(k\) of
characteristic \(p\). For every finite \(G\)-stable set \(S\) of
closed points of \(X\) there is a \(G\)-stable integral curve
\(C\subset X\) such that the map from its normalization
\(\widetilde C\) to \(X\) admits a \(G\)-equivariant section on \(S\)
as a map of sets of closed points.
\end{proposition}

\begin{proof}
We may add one closed point orbit if \(S\) is empty.
Write \(E=k(X)\), \(F=E^G\), and \(Z=X/G\). We use the action
on functions by pullback under the inverse automorphism. Blow up
all points of \(S\) to obtain \(X'\), and form \(Z'=X'/G\). These finite group
quotients are normal projective surfaces. One construction uses the
invariant section ring of a \(G\)-linearized ample line bundle
obtained by tensoring the translates of an ample line bundle.
The section ring is finite over the invariant ring by the orbit
polynomials of a finite set of generators. For a high power of
the line bundle, a section nonvanishing on a given closed orbit
exists by surjectivity of restriction to that finite subscheme.
The product of its translates is invariant and still nonvanishing
there. On the resulting invariant affine opens, two distinct
closed orbits are separated by the product of the translates of
a function taking the values zero and one on the respective orbits.
In particular the closed points over any closed point of the quotient
form one orbit.

Resolve \(Z'\) and then take an embedded resolution of the reduced
union of the images of the exceptional lines, using strict transforms.
By \cite[Theorems 0.1 and 0.2]{CJS} this gives a smooth projective
surface \(Y\) with a projective birational map to \(Z\) on which
each of these strict transforms is a regular curve. Choose a dense
open set \(U\subset Z\) over which \(Y\to Z\) is an isomorphism
and \(X\to Z\) is a \(G\)-torsor. We may omit the images of \(S\).

\smallskip
\noindent\emph{The flag over an orbit.}
Choose one \(x\) in each marked orbit and put \(H=G_x\), \(y=x/G\).
The exceptional line \(D=\PP^1_{\kk(x)}\) has an \(H\)-fixed
\(\kk(x)\)-rational point \(z\), since its set of rational points
has cardinality \(1\bmod p\). This applies also when \(H\) acts
on \(\kk(x)\). Let \(D_0\subset Y\) be the strict transform of the
image of \(D\). The curve \(D_0\) is the normalization of that
image, and \(D\to D_0\) is finite. Write \(v\) for the image of
\(z\). It lies over \(y\). Any other point of \(D\) over \(v\)
would be \(G\)-conjugate to \(z\) on \(X'\). Since distinct exceptional
lines are disjoint, such a conjugation would preserve \(D\), hence
belong to \(H\) and fix \(z\). Thus there is only one point above
\(v\). The points \(v\) for distinct marked orbits are distinct.

Write \(l=\kk(v)\) and choose regular parameters \(s,t\) at \(v\)
with \(D_0\) given by \(t=0\). Put
\[
       R=\widehat{\cO}_{Y,v}=l[[s,t]],\qquad
       K_*=l((s))((t)).
\]
The \(t\)-adic valuation on \(K_*\) induces that of \(D_0\) on
\(F\), with the same uniformizer. On residue fields the extension
is the completion of \(k(D_0)\) at \(v\). We claim that over \(K_*\)
the chosen point \(x\) gives a connected \(H\)-torsor.

Indeed put \(A=\widehat{\cO}_{Z,y}\) and \(B=\widehat{\cO}_{X,x}\).
The map \(Y\to Z\) at \(v\) induces a local homomorphism \(A\to R\).
The pullback of \(X\) to \(\Spec A\) is the spectrum of the product
of the completed local rings at the points above \(y\), indexed by
\(G/H\). Let \(g\) be a nonzero element of \(\cO_{Z,y}\) whose
principal open lies in \(U\) locally at \(y\). It has nonzero image
in \(R\) by dominance and injectivity of completion of the local
ring on \(Y\). After inverting \(g\) the factor \(B\) defines an
\(H\)-torsor over \(A[1/g]\). On each geometric fibre, the
\(G\)-torsor is partitioned into the conjugate factors, and \(H\)
acts simply transitively on the chosen one. Pulling back to \(R[1/g]\)
and then \(K_*\) gives a factor of rank \(|H|\) in
\(E\otimes_F K_*\).

Let \(e\) be the ramification index at \(D\) over the image
divisor, and \(f=[k(D):k(D_0)]\). The decomposition group of \(D\)
is \(H\), so \(ef=|H|\). In fact the integral closure of the
discrete valuation ring is finite, and the degree formula sums
the same \(ef\) over \([G:H]\) divisors. Also
\[
              k(D)\otimes_{k(D_0)} l((s))
\]
is a field of degree \(f\) over \(l((s))\). This follows by
completing the finite normalization at \(v\), since \(z\) is
the only point above \(v\). These degree statements include
inseparable residue extensions. In each field factor of
\(E\otimes_F K_*\) the valuation above \(t\) restricts on \(E\)
to \(D\) or a conjugate. Its ramification index is at least \(e\),
and its residue field contains the displayed field or its conjugate.
The fundamental inequality gives degree at least \(ef\).
It follows that the rank \(|H|\) factor just constructed is a
field, as claimed.

\smallskip
\noindent\emph{Choosing the curve.}
For every nonzero homomorphism \(H\to\F_p\), push the \(H\)-torsor
over \(R[1/g]\) out to an Artin--Schreier torsor. Its parameter
belongs to \(R[1/g]\) by the Artin--Schreier sequence on this
affine scheme. Its class over \(K_*\) is nonzero by connectedness.
Apply Lemma~\ref{surf:arc} to these finitely many parameters.
The prescribed jet at \(v\) ensures that over the completed field
of the branch the selected \(H\)-torsor remains connected. Indeed
every proper subgroup of a finite \(p\)-group lies in the kernel
of a nonzero homomorphism to \(\F_p\). When \(H\) is trivial only
the condition on \(g\) is needed.

We impose finitely many further conditions inside \(U\) to ensure
connectedness of the entire cover of the section. Work over the
actual constant field \(k_0\) of \(Y\), so \(U\) is geometrically
integral. For each nonzero homomorphism \(G\to\F_p\), the corresponding
connected cover \(V\to U\) of degree \(p\) has a closed point of
\(U\) where the fibre does not split. Otherwise
\(\#V(k_n)=p\#U(k_n)\) over every extension \(k_n/k_0\) of degree
\(n\). If \(V\) is geometrically integral this contradicts the
Lang--Weil estimate \cite{surf:LW}. Otherwise the constant field
of \(V\) has degree \(p\) over \(k_0\), since its degree divides
\([k(V):k(U)]=p\). For large \(n\) prime to \(p\), \(U(k_n)\)
is nonempty by the same estimate and \(V(k_n)\) is empty.
This argument works after omitting any finite set of closed points.

By Bertini with Taylor conditions \cite[Theorem 1.2]{surf:Poonen}
choose a smooth hypersurface section \(C_0\) of \(Y\) of sufficiently
high degree with all the prescribed jets at the points \(v\), passing
also through the additional points in \(U\) with nonzero linear term.
We may include one point of \(U\) even if \(G\) is trivial.
The jets are conditions on finite local thickenings, since completion
preserves the quotients by powers of the maximal ideal. For large
degree, Serre duality and Serre vanishing on the surface give
\(H^1(Y,\cO_Y(-C_0))=0\), so \(H^0(C_0,\cO_{C_0})=k_0\).
The section is therefore connected. Being smooth, it is
integral. The monodromy on \(C_0\cap U\) maps onto \(G\), since
its image survives in every quotient of order \(p\).

Take \(C\) to be the closure in \(X\) of the connected pullback
of \(C_0\cap U\). It is integral and \(G\)-stable, and its
normalization is the normalization of \(C_0\) in the function
field of that pullback. At each \(v\), completing this finite
normalization gives the product of the completed branch rings.
The generic point of this completed branch lies in \(U\), since
the chosen \(g\) remains nonzero. Tensoring the finite algebra
of \(X\) over \(Z\) with this branch field therefore gives
the generic pullback of the normalization. Its decomposition into
the factors from the conjugates of \(B\) agrees with the one
obtained from \(\Spec A\). In particular the factor from \(B\)
is exactly the connected \(H\)-torsor selected above. Its point
has centre \(x\). Indeed the elements of \(B\) are integral over
the completed base branch ring after mapping to the branch field,
so they belong to the completed branch ring of the normalization.
Its closed point lies over the unique closed point of \(\Spec B\)
since \(B/A\) is finite and \(A\to R\) is local. The branch is fixed by \(H\), and every
element stabilizing it must fix its centre \(x\). Thus its
stabilizer is \(H\). Translating this choice over each orbit
gives the required section.
\end{proof}

\subsection{Detection by divisors for coefficients with finite image}

\begin{proof}[Proof of Theorem~\ref{surf:thm} for an action through a finite group]
Choose a finite Galois extension \(E/F\) trivializing \(M\), with
group \(G\). We may replace \(F\) by the fixed field of a Sylow
\(p\)-subgroup of \(G\). Indeed this base change has degree prime
to \(p\), so restriction is injective by corestriction. A divisorial
valuation upstairs restricts to a divisorial valuation downstairs,
as the value group index and residue degree are finite. Here we use
the usual characterization by discreteness and residue transcendence
degree one. To see the converse in this characterization, take
a parameter and a unit lifting a transcendental residue. On the
rational field they generate the valuation is that of the parameter,
and passing to the finite extension is realized by normalization.
Henselization is compatible with the local restrictions in question.
Hence we may take \(G\) to be a \(p\)-group.

Normalize a projective model of \(F\) in \(E\), then apply the
canonical surface resolution \cite[Theorem 0.1]{CJS}. This gives a
smooth projective integral surface \(X\) with function field \(E\)
and an action of \(G\). For any set \(S\) write \(\F_p[S]^0\) for
the kernel of the sum of the coefficients in the free vector space
on \(S\). Put
\[
        R_X=\bigoplus_{D\subset X}T_1(k(D)),\qquad
        P_X=\F_p[X_{(0)}]^0 ,
\]
where \(D\) runs over the integral curves. The ordinary Kato theorem
for surfaces over finite fields \cite[Theorem 8.1]{KS} gives an
exact sequence of \(G\)-modules
\begin{equation}\label{surf:seq}
      0\longrightarrow T_2(E)\xrightarrow{\partial}R_X
            \xrightarrow{\delta}P_X\longrightarrow0 .
\end{equation}
Here the positive degrees are only one and two, within the range
proved there using classical resolution. For the last term,
evaluate the character of a finite field at arithmetic Frobenius.
Corestriction preserves that value. Brauer reciprocity on the
normalization \(\widetilde D\) identifies the \(D\)-summand of
\(R_X\) with \(\F_p[\widetilde D_{(0)}]^0\). On this summand
\(\delta\) is induced by the map of closed points to \(X\).

For every finite \(G\)-stable subset \(S\subset X_{(0)}\), apply
Proposition~\ref{surf:curve}. Its section on points preserves the
sum of coefficients. Composing with the above identification for
that one curve gives a \(G\)-equivariant map
\[
         s_S:\F_p[S]^0\longrightarrow R_X,\qquad
         \delta s_S=\text{inclusion}.
\]
We deduce that
\begin{equation}\label{surf:left}
   (T_2(E)\otimes M)_G \longrightarrow (R_X\otimes M)_G
                   \quad\text{is injective}.
\end{equation}
In fact, identify \(T_2(E)\otimes M\) with the kernel of
\(\delta\otimes 1\). Suppose an element \(a\) of this kernel is
\(\sum_i(g_i-1)b_i\) in \(R_X\otimes M\). Take \(S\) containing
the supports of all \((\delta\otimes 1)b_i\), together with their
\(G\)-translates. Replacing each \(b_i\) by
\[
              b_i-(s_S\otimes 1)(\delta\otimes 1)b_i
\]
leaves the sum equal to \(a\), by equivariance and
\((\delta\otimes 1)a=0\). Each new \(b_i\) lies in the kernel,
which proves \eqref{surf:left}.

Now take a class in \(T_2(F,M)\) vanishing over all divisorial
henselizations. For each divisor \(D\) of \(X\), its valuation
restricts to a divisorial valuation \(v\) of \(F\). The factors of
\(E\otimes_F F_v^{\henc}\) are the \(E_w^{\henc}\) for \(w\mid v\).
They correspond to all the translates of \(D\), by transitivity of
\(G\) on prolongations. By Lemma~\ref{surf:descent} the local value
lies in
\[
       \left(\left(\bigoplus_{w\mid v}T_2(E_w^{\henc})\right)
                   \otimes M\right)_G .
\]
On each ordinary summand apply the residue to \(T_1(\kk(w))\).
These residues are equivariant over the orbit and give precisely
the orbit component of \eqref{surf:left} applied to the original
class via \eqref{surf:coinv}. Thus every component vanishes.
Coinvariants commute with the direct sum over orbits, so
\eqref{surf:left} proves the assertion.
\end{proof}

\subsection{A common finite module for the vanishing tests}

Give the set of valuation rings of a field \(A\) the topology
inherited from \(\{0,1\}^A\) by their characteristic functions.
Include the trivial valuation. The ring axioms and the condition
that \(a\) or \(a^{-1}\) belongs to the ring for each \(a\ne0\)
are closed conditions. Thus this space is compact Hausdorff.

\begin{lemma}\label{surf:open}
For any discrete \(\F_p[G_A]\)-module \(N\), \(j\geq0\), and
\(z\in T_j(A,N)\), the valuations \(v\) such that
\(z|_{A_v^{\henc}}=0\) form an open subset of this space.
\end{lemma}

\begin{proof}
Choose a continuous cocycle \(c\) representing \(z\). If it becomes
a coboundary on a decomposition group \(D_v\) in \(G_A\), choose
\(b\in \nu_j(A_s)\otimes N\) giving that coboundary. The subgroup
\[
             J=\{\sigma\in G_A:c(\sigma)=\sigma b-b\}
\]
is open and contains \(D_v\). Choose a finite Galois extension
\(L/A\) with \(G_L\subset J\), and let \(w\) be the chosen
prolongation to \(L\). Its stabilizer in \(\Gal(L/A)\) is the
image of \(D_v\), by transitivity on further prolongations.
There is an open neighbourhood of \(w\) on which every stabilizer
is contained in this one. Indeed the fixed locus of each element
outside the stabilizer is closed, and there are only finitely many
such elements.

Restriction of valuation rings from \(L\) to \(A\) is continuous
and surjective, with fibres the finite group orbits. It is a
quotient map by compactness and the Hausdorff property, hence open
since the saturation of an open set is open. For any valuation in
the image of the above neighbourhood we can therefore choose a
prolongation whose decomposition group lies in \(J\). The same
\(b\) proves vanishing there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{surf:thm} for a discrete module]
Assume that \(\alpha\in T_2(F,M)\) vanishes at all nontrivial
valuations of real rank one. It vanishes at every nontrivial
valuation. Indeed the rational rank is at most two, as elements of
rationally independent values are algebraically independent over
the finite field. The value group therefore has a largest proper
convex subgroup. The corresponding nontrivial coarsening has
archimedean value group and hence real rank one. For compatible
prolongations the decomposition group of the finer valuation is
contained in that of its coarsening.

Write \(\alpha\) as the image of \(z\in T_2(F,N)\) for some finite
\(G_F\)-submodule \(N\subset M\). Such modules exhaust \(M\)
by discreteness, and continuous cohomology commutes with their
filtered union. We first find a dense open in a projective model
of \(F\) such that \(z\) already vanishes at every divisorial
valuation centred there.

Take a finite Galois extension \(E/F\) trivializing \(N\).
By Lemma~\ref{surf:descent}, \(z\) is represented by a finite sum
of tensors involving classes in \(T_2(E)\). Each of the latter
is a finite sum of
\[
                  [a]\cup\{b,c\},\qquad a\in E,\quad b,c\in E^\times ,
\]
where \([a]\) is the Artin--Schreier character. Indeed, for a
logarithmic volume basis \(\omega=\dlog b\wedge\dlog c\) and
\(\theta^p-\theta=a\), we have \((1-C)(\theta^p\omega)=a\omega\).
The corresponding cocycle in \eqref{cartier} takes
\(\sigma\) to \((\sigma\theta-\theta)\omega\).
Take a normal projective model
\(Z\) of \(F\), and shrink to a dense open \(U\subset Z\) so
that all the \(a\)'s are regular and the \(b,c\)'s units on
the inverse image of \(U\) in its finite normalization in \(E\).

Let \(w\) be any prolongation of a divisorial valuation centred
in \(U\), and put \(L=E_w^{\henc}\). The character \([a]\)
is unramified. The residue field of \(L\) has \(p\)-rank one,
so its second Milnor group modulo \(p\) vanishes. It follows that
\(\{b,c\}\) in \(\nu_2(L)\) is a sum of symbols with a principal
unit as one entry. Indeed after killing such symbols, symbols of
units depend only on their residues, and the Steinberg relations
lift by using \(u,1-u\) together. Every principal unit is a norm
from the unramified extension splitting \([a]\). For a nontrivial
character this follows by lifting the identity on the special
fibre of the norm equation. Its differential is the surjective
residue trace for a finite separable extension, so Hensel's lemma
applies. The projection formula now makes the cup product zero.
The restriction formula of Lemma~\ref{surf:descent} proves the
claimed vanishing of \(z\).

The valuations centred in \(Z-U\) form a compact set containing
no trivial valuation. In fact every valuation has a centre by
properness, and having centre in an affine open of \(Z\) amounts
to containment of finitely many algebra generators in the
valuation ring. These are clopen conditions. For each valuation
in this compact set, the vanishing of \(\alpha\) gives a finite
\(G_F\)-submodule \(N'\) containing \(N\) in which the local image
of \(z\) vanishes. By Lemma~\ref{surf:open} the same \(N'\) works
on a neighbourhood. Take the sum of \(N\) and the finitely many
\(N'\) from a finite subcover. In this finite module the image of
\(z\) vanishes at every divisorial valuation. The finite image case
proved above makes it zero globally. Its image \(\alpha\) is
therefore zero as well.
\end{proof}

\section{Equivariant patching on a curve over a valued field}
\label{eqp:section}

We use additive valuations, with \(v=-\log|\cdot|\) for a chosen
absolute value. Write \(\widetilde B\) and \(\Gamma_B\) for the
residue field and the value group of a valued field \(B\).
For \(\Gamma\subset\mathbb R\) write \(\Q\Gamma\) for its rational span.
Throughout this section coefficients are taken modulo \(p\), and
\[
 T_j(B,M)=H^1(G_B,\nu_j(B_s)\otimes_{\F_p}M),\qquad
 T_j(B)=T_j(B,\F_p).
\]
Let \(k\) be finitely generated over \(\F_p\), put
\(e=\trdeg_{\F_p} k\), and let \(\Gamma\subset\mathbb R\) be
free of finite rank \(h\geq1\). Here \(K\) denotes the field
\begin{equation}\label{eqp:K}
 K=\left\{\sum_{\gamma\in\Gamma}a_\gamma X^\gamma:
 a_\gamma\in k,\quad
 \#\{\gamma\leq t:a_\gamma\ne0\}<\infty\ \text{for all }t\in\mathbb R
 \right\}.
\end{equation}
The valuation is the least exponent of a nonzero term. A geometric
series in an element of positive value converges, so one can invert
every nonzero series by factoring out its leading term. Thus \(K\)
is the completion of the rational function field on any basis of
monomials of \(\Gamma\), with their indicated values. Set
\(r=e+h=\pdim K\) and \(d=r+1\).

\begin{theorem}\label{eqp:theorem}
Let \(L/K\) be a finitely generated regular extension of
transcendence degree one. Let \(\mathcal V\) be the nontrivial
rank one valuations on \(L\) which extend the valuation of \(K\)
up to equivalence or are trivial on \(K\). For any discrete
\(\F_p[G_L]\)-module \(M\), restriction gives an injection
\[
                  T_d(L,M)\ \lhook\joinrel\longrightarrow\
          \prod_{v\in\mathcal V}T_d(L_v^{\henc},M).
\]
\end{theorem}

Suppose first that a finite Galois extension \(E/L\) trivializes
\(M\), and write \(G=\Gal(E/L)\). By Lemma~\ref{surf:descent} the group
on the left is \((T_d(E)\otimes M)_G\). We will patch the groups
\(T_d\) on the analytic curve of \(E\). To preserve injectivity on
passing to coinvariants we construct an equivariant splitting of
the difference map on the intersections. Its construction uses a
closed point on an annulus. The residue field of this point must be
controlled even when the action has wild inertia.

\subsection{Value groups and the top residue}

\begin{lemma}\label{eqp:series}
Let \(F\) be finitely generated over \(\F_p\) and let \(v\) be
a nontrivial rank one valuation without transcendence defect, so
that
\[
 \dim_{\Q}(\Gamma_F\otimes\Q)+\trdeg_{\F_p}\widetilde F
                         =\trdeg_{\F_p} F .
\]
Then \(\Gamma_F\) is free of finite rank, \(\widetilde F\) is
finitely generated over \(\F_p\), and the completion of \(F\)
has the form \eqref{eqp:K} with this residue field and value
group. The henselization contains a coefficient field and elements
for a basis of the value group giving that presentation.
Every finite separable extension of a field of the form
\eqref{eqp:K} has such a presentation and satisfies the degree
formula
\begin{equation}\label{eqp:degree}
 [B':B]=[\Gamma_{B'}:\Gamma_B]\,[\widetilde B':\widetilde B].
\end{equation}
\end{lemma}
\begin{proof}
Take elements of \(F^\times\) with values giving a rational basis
of the value group and units lifting a transcendence basis of the
residue field. The leading terms of polynomials in these elements
show that they are algebraically independent. The extension over
the rational field they generate is finite by the equality in the
hypothesis. The fundamental inequality for valuations now gives
the assertions on the group and residue field.

Choose a separating transcendence basis of \(\widetilde F/\F_p\)
and lift it to units of \(F\). Lift the finite separable part by
Hensel's lemma, obtaining a field \(k_0\subset F_v^{\henc}\)
mapping isomorphically to \(\widetilde F\). Take \(x_1,\ldots,x_h\)
in \(F^\times\) with values a \(\Z\)-basis of \(\Gamma_F\).
Then \(Fk_0\) is finite over \(F\), and it is finite over
\(A=k_0(x_1,\ldots,x_h)\) by equality of transcendence degrees.
The henselization of \(Fk_0\) at the chosen place is \(F_v^{\henc}\).
It is a finite immediate extension of the henselization of \(A\).
By the generalized stability theorem and its henselian form
\cite[Theorems 1.1 and 2.14]{eqp:Kuh}, \(A^{\henc}\) is defectless.
Indeed \(k_0\) has the trivial valuation and \(A/k_0\) has no
transcendence defect. This immediate extension has degree one.
Completing gives the asserted series field, since a field of rank
one is dense in its henselization.

For a finite separable extension \(B'/B\) of degree \(n\) with
\(B\) as in \eqref{eqp:K}, approximate a separable minimal polynomial
of a primitive element by a monic polynomial of degree \(n\) over
the dense rational field \(A\). By Hensel's and Krasner's lemmas
it has a root \(z\in B'\) generating \(B'\) over \(B\). Consequently
\(z\) has degree \(n\) over \(A\) and over \(A^{\henc}\) as well.
The field \(A(z)\) is dense in \(B'\), since its closure contains
\(B\) and \(z\). It has no transcendence defect over \(\F_p\),
so the first assertion applies. The degree formula follows from
defectlessness of \(A^{\henc}\) applied to \(A^{\henc}(z)\),
since completion preserves residue fields and value groups.
\end{proof}

By grouping the exponents modulo \(p\Gamma\) and expanding the
coefficients over \(k^p\), a \(p\)-basis of \(k\) together with
the monomials of a \(\Z\)-basis of \(\Gamma\) gives a \(p\)-basis
of \(K\). In Lemma~\ref{eqp:series} the corresponding basis
lies already in \(F_v^{\henc}\), where it is a \(p\)-basis by
the rank count. Finite separable extensions of \(F_v^{\henc}\)
have the same description. In fact adjoining a primitive element
in \(F_s\) amounts to henselizing a finite separable extension of
\(F\) at the chosen prolongation.

\begin{proposition}\label{eqp:inertia}
Let \(B\) be a field as in \eqref{eqp:K}, or the henselization
in Lemma~\ref{eqp:series}. Write \(k=\widetilde B\),
\(e=\pdim k\), \(h=\operatorname{rank}\Gamma_B\),
\(r=e+h\), and let \(I_B\) be the absolute inertia group.
After choosing an orientation of \(\Gamma_B\), there is a natural
isomorphism for discrete \(\F_p[G_B]\)-modules \(N\)
\begin{equation}\label{eqp:inertiamap}
                    T_r(B,N)\simeq T_e(k,N_{I_B}).
\end{equation}
For trivial coefficients the inverse lifts unramified characters
and unit entries from \(k\) and appends a positively oriented basis
of values to the symbol. The isomorphism commutes with completion
in the henselian case. If \(B'/B\) is finite separable and
\(\widetilde B'/k\) is purely inseparable, then
\begin{equation}\label{eqp:purecores}
                      \cor_{B'/B}:T_r(B')\simeqq T_r(B).
\end{equation}
\end{proposition}

\begin{proof}
First take \(B\) complete and the coefficients trivial. In
\eqref{cartier} use the logarithmic volume of the \(p\)-basis
just described. The coefficient of a top form is a series.
The part of positive value is an Artin--Schreier difference, which
vanishes in the cokernel of \(1-C_B\) since Cartier sends a
\(p\)-th power coefficient to its root. Each application of
Cartier retains only exponents in \(p\Gamma_B\), divides them
by \(p\) and applies the top Cartier operator on the coefficient
forms over \(k\). Each nonzero exponent survives only finitely
many iterations, and there are only finitely many negative
exponents. Taking the coefficient of exponent zero thus gives
the isomorphism on cokernels with inverse given by inclusion of
the constant term.

The inverse on a class
\(\chi\cup\{\bar a_1,\ldots,\bar a_e\}\) is
\begin{equation}\label{eqp:lift}
              \widehat\chi\cup
                 \{a_1,\ldots,a_e,x_1,\ldots,x_h\},
\end{equation}
where \(\widehat\chi\) is the unramified character,
the \(a_i\) lift the \(\bar a_i\) and the \(v(x_j)\) form the
chosen oriented basis. Such classes generate by \eqref{cartier}.
A principal unit is a norm from any finite unramified extension.
Indeed the differential of the norm at \(1\) is the trace, which
is onto on residue fields. Use an integral element of trace one
and Hensel's lemma on that line. Hence a principal unit in any
slot of \eqref{eqp:lift} contributes zero by the projection formula.
Any extra unit in place of a value parameter gives zero as well,
since \(e+1\) unit entries can be replaced by their coefficient
field lifts and \(\nu_{e+1}(k)=0\). This proves independence of
the lifts. An integral change of the value basis acts by its
determinant, since \(\{z,z\}=\{z,-1\}=0\) modulo \(p\).
In particular automorphisms preserving the values act through
the residue field. A finite group preserving the valuation ring
always fixes its ordered value group pointwise.

For the henselian \(B\), the same symbols give surjectivity to
the completion. To check injectivity use the common \(p\)-basis
\(b\) of \(B\) and \(\widehat B\). In the logarithmic volume
basis the image of \(C_B-1\) consists of the values
\begin{equation}\label{eqp:psi}
             \Psi(y)=y_0-\sum_{J} b^J y_J^p,\qquad
                   J\in\{0,\ldots,p-1\}^{r}.
\end{equation}
If a coefficient in \(B\) is such a value over \(\widehat B\),
approximate the coordinates by elements of \(B\) and correct
the error of positive value by adding to \(y_0\) a solution of
\(z-z^p=\text{error}\) in \(B\). This proves the assertion for
trivial coefficients. In a finite unramified extension with the
same orientation, \eqref{eqp:lift} visibly takes restriction to
residue restriction. The isomorphism also takes corestriction to
residue corestriction. To see this, extend the chosen coefficient
field by the finite separable residue extension, use the same
value parameters, and apply separable base change and the
projection formula to \eqref{eqp:lift}.

For a finite Galois extension \(V/B\), put \(D=\Gal(V/B)\) and
\(J=\ker(D\to\operatorname{Aut}\widetilde V)\).
The field \(V_0=V^J\) is unramified over \(B\), with residue the
maximal separable subextension of \(\widetilde V/k\). Indeed
Hensel lifting a primitive element of that subextension gives the
unramified field in \(V\). Normality gives all its conjugates and
the remaining residue extension is purely inseparable. Now \(J\)
acts trivially on \(T_r(V)\) by \eqref{eqp:lift}, so
Lemma~\ref{surf:descent} identifies \(\cor_{V/V_0}\) with an
isomorphism \(T_r(V)\simeqq T_r(V_0)\).
More generally, take \(V\) containing \(B'\) in \eqref{eqp:purecores}.
The images of \(\Gal(V/B')\) and \(D\) on \(\widetilde V\)
coincide. Indeed their orders are the respective separable
residue degrees, which agree. Their coinvariants on \(T_r(V)\)
are therefore identical. The map between them induced by
corestriction is \eqref{eqp:purecores}.

For finite \(N\), take \(V\) trivializing it. We obtain
\[
 \begin{aligned}
 T_r(B,N)&\simeq(T_r(V)\otimes N)_D\\
 &\simeq(T_r(V_0)\otimes N_{I_B})_{D/J}\\
 &\simeq(T_e(\widetilde V_0)\otimes N_{I_B})_{D/J}
          \simeq T_e(k,N_{I_B}) .
 \end{aligned}
\]
Here the image of \(I_B\) in \(D\) is \(J\). Upon enlarging \(V\),
the two composites of corestrictions through the old and the new
unramified subfields agree by transitivity. On the unramified
fields the compatibility was just checked. Thus the isomorphisms
are natural, and pass to the filtered union of finite modules.
For a henselian \(B\) the same computation commutes with completion,
by the equivalence of finite separable extensions under completion
for a henselian field of rank one and by \eqref{eqp:lift}.
\end{proof}

\subsection{A difference map on an analytic curve}

For a separably generated function field \(E/K\) of transcendence
degree one write \(X_E\) for the Berkovich analytification of its
normal projective curve. Write \(\mathcal M\) for the sheaf of
meromorphic functions and \(\mathcal H(x)\) for the completed
residue field at an analytic point. We recall the geometric facts
about patching that will be used.

\begin{itemize}
\item The points of \(X_E\) correspond to the valuations in
Theorem~\ref{eqp:theorem} with \(E\) in place of \(L\). A rigid
point gives the discrete valuation at the corresponding closed
point of the algebraic curve. At any other point \(x\) the
valuation is defined by the norm of rational functions and
\(\mathcal H(x)\) is the completion of \(E\). In both cases the
meromorphic germ field \(\mathcal M_x\) is henselian for the
corresponding valuation and contains \(E_{v_x}^{\henc}\)
\cite[Proposition 3.15 and proof of Corollary 3.17]{eqp:Meh}.
\item Since \(\Q\Gamma\ne\mathbb R\), any open cover of \(X_E\)
has a finite refinement by connected affinoid domains with nonempty
interiors, meeting only at finitely many points of type \(3\), each
intersection point belonging to exactly two members. Such a point
has a value in \(\Gamma_{\mathcal H(x)}\) outside \(\Q\Gamma\).
One can take the refinement obtained by cutting the projective
line and pulling the pieces back by a finite morphism, taking
connected components. On the line at most two pieces meet per
cut, and distinct components over a single piece are disjoint.
Further inverse images under finite surjective morphisms of normal
projective curves, separated into connected components, have the
same properties
\cite[Theorem 2.6, Lemmas 2.12 and 2.14, Proposition 2.21 and
Corollary 2.22]{eqp:Meh}.
\end{itemize}

Fix such a cover \(\mathcal U\). Let \(S\) be its set of intersection
points, and order the two incident pieces \(U_+(x),U_-(x)\)
at each \(x\in S\). Set \(E_U=\mathcal M(U)\),
\(B_x=\mathcal H(x)\). The difference map \(\delta\) takes the
restriction from \(U_+(x)\) minus the one from \(U_-(x)\).
Here the singleton \(\{x\}\) is affinoid with function field \(B_x\)
\cite[Lemmas 1.2, 1.3 and proof of Proposition 1.4]{eqp:Meh}.

\begin{proposition}\label{eqp:ordinary}
For \(A=\nu_d\) and \(A=T_d\) there is a short exact sequence
\begin{equation}\label{eqp:patchrow}
 0\longrightarrow A(E)\longrightarrow
 \bigoplus_{U\in\mathcal U} A(E_U)
 \xrightarrow{\ \delta\ }\bigoplus_{x\in S} A(B_x)
 \longrightarrow0 .
\end{equation}
The sequence is equivariant for a finite group of \(K\)-automorphisms
preserving the cover and the orders of the incident pieces.
\end{proposition}

\begin{proof}
We can suppose that there is more than one piece. Each piece
meets another one by connectedness. Fix a \(p\)-basis
\(b=(b_1,\ldots,b_d)\) of \(E\). We first check that it is a
\(p\)-basis at all the vertices and intersections.

At a point \(x\in S\), density gives \(t\in E^\times\) of value
\(\rho\notin\Q\Gamma\). On \(K(t)\) the valuation is the Gauss
valuation of weight \(\rho\), since different monomials have
different values. Its completion is the field of Laurent series
\(\sum_{j\in\Z}a_jt^j\) with \(a_j\in K\) and
\(v(a_j)+j\rho\to+\infty\) as \(|j|\to\infty\).
It is a field of the form \eqref{eqp:K} with value group
\(\Gamma\oplus\Z\rho\). The field \(B_x\) is a finite extension
of this field and so has \(p\)-rank \(d\). Since \(B_x^p E\)
is finite dimensional over the complete field \(B_x^p\), it is
closed in \(B_x\) and contains the dense field \(E\).
Thus the given \(p\)-basis spans, and is a basis by the rank count.

On a piece \(U\), put \(R=\cO(U)\), a normal integral affinoid
algebra of dimension one, with \(E_U=\Frac R\). The map
\(E_U\to B_x\) for an incident point is injective. Indeed a
nonzero meromorphic function on this normal connected curve
has zeros and poles only at rigid points
\cite[proof of Lemma 1.3]{eqp:Meh}. Thus \(b\) remains \(p\)-independent
in \(E_U\). The algebra \(R\) is finite over \(R^p\). In a Tate
algebra of arbitrary polyradius, group monomials by exponents
modulo \(p\), and expand their coefficients in a basis of \(K/K^p\).
The coordinate projections are bounded since \(K^p\) is complete
and \(K/K^p\) is finite. The series obtained by taking the
\(p\)-th roots in each group still converge for the given
polyradius. This proves finiteness, which passes to quotients.
Choose a rigid point in the interior of \(U\). For existence,
on an affine algebraic chart one can impose finitely many closed
bounds on absolute values of regular functions, including upper
bounds on the coordinate functions, to get a nonempty strictly
affinoid domain inside this interior. Indeed the divisible hull
of \(|K^\times|\) is dense in \(\mathbb R_{>0}\), and one can
raise each inequality to a power to use bounds in \(|K^\times|\).
Now apply the affinoid Nullstellensatz. The local ring of \(R\) at
this point is a discrete valuation ring \(R_0\) with residue
field \(k_0\) finite over \(K\). It is finite free over \(R_0^p\).
Reduction modulo the \(p\)-th power of a uniformizer shows that
its rank is \(p[k_0:k_0^p]=p^d\), by the filtration by powers of
the uniformizer. This proves the assertion for \(E_U\).

For the additive group the first two exactness assertions in
\eqref{eqp:patchrow} follow from gluing meromorphic functions and
\(\mathcal M(X_E)=E\) by proper GAGA. We will use a bounded form
of surjectivity. Choose an effective divisor \(D_0\) of sufficiently
large degree on the algebraic curve that \(H^1(\cO(D_0))=0\).
The support consists of rigid points. By coherent acyclicity on
affinoids, the \v Cech complex for our finite cover gives a
surjection
\begin{equation}\label{eqp:bounded}
    \bigoplus_U A_U \xrightarrow{\ \delta\ } \bigoplus_{x\in S} B_x,
    \qquad A_U=\cO(D_0)(U)\subset E_U .
\end{equation}
Indeed a finite affinoid cover of this compact Hausdorff space
is admissible, the pairwise intersections are finite disjoint
unions of affinoids, and there are no triple intersections.
As in \cite[Proposition 1.4 and Lemma 1.8]{eqp:Meh}, give the
finite affinoid modules \(A_U\) Banach norms. All restriction
maps to the incident \(B_x\) are bounded. By the open mapping
theorem take \(c\geq1\) bounding their norms and such that every
tuple on the right of \eqref{eqp:bounded} has a lift of norm at
most \(c\) times its norm, using maximum norms.

Use \eqref{eqp:psi} with \(d\) in place of \(r\) and this common
basis \(b\). The additive groups of the source and target of \(\Psi\)
satisfy the short exact sequence in question. By \eqref{cartier}
its kernel \(P\) is \(\nu_d\) and its cokernel is \(T_d\) on all
these fields. The snake lemma reduces both assertions to the
surjectivity of
\begin{equation}\label{eqp:nonlinear}
 \delta:\bigoplus_U P(E_U)\longrightarrow\bigoplus_{x\in S}P(B_x).
\end{equation}

We construct parameters at the origin. Let \(q\) drop the
coordinate of index \(0\), with target the affine space \(V\)
of the remaining coordinates. Its kernel on \(P\) is \(\F_p\).
For \(I\ne0\) and a variable \(a\), put \(z=a^pb^I\).
In
\[
 \frac{z}{1+z}=\frac{\sum_{m=1}^{p}(-1)^{m-1}z^m}{(1+z)^p}
\]
write \(m I=pQ_m+J_m\) coordinate by coordinate with
\(0\leq (J_m)_i<p\). The indices \(J_1,\ldots,J_p\) are
distinct and \(J_p=0\). Assign
\[
         y_{J_m}=\frac{(-1)^{m-1}a^m b^{Q_m}}{1+z},
           \qquad y_J=0\quad\text{for all other }J .
\]
The displayed identity says that \(\sum b^J y_J^p=y_0\).
This rational map is regular at zero, and its tangent vector
after applying \(q\) is the \(I\)-th coordinate vector.
Summing the maps with independent parameters gives
\(H:V\dashrightarrow P\) over \(E\) with \(H(0)=0\) and
\(\dd(qH)_0=\id\).

For a tuple \(w\in\bigoplus_x P(B_x)\) sufficiently close to zero,
we solve
\[
        \delta\big((qH)(u_U)\big)=q(w),\qquad u_U\in V(A_U),
\]
where \(V(A_U)\) means a tuple of entries in the Banach space
\(A_U\), and the equation is evaluated in the fields \(B_x\).
On sufficiently small balls in the finitely many \(V(B_x)\),
\(qH-\id\) has Lipschitz constant at most \(1/(2c^2)\), by
its convergent power series with terms of order at least two.
Start with \(u=0\). At each step lift the error through
\eqref{eqp:bounded} in every coordinate, adding that lift to
\(u\). If the error has norm \(\epsilon\), the increment has
norm at most \(c\epsilon\) and its restrictions have norm at most
\(c^2\epsilon\). The new error has norm at most \(\epsilon/2\).
For small initial \(w\) the iterates stay in the balls just
specified and converge by completeness. The denominators of
\(H(u_U)\) are nonzero at the incident points and hence in
\(E_U\). Thus \(H(u_U)\in P(E_U)\) even though the \(A_U\)
need only be vector spaces in this argument. The difference
\(w-\delta(H(u_U))\) belongs to the finite kernel of \(q\) at
each point and tends to zero as the initial bound tends to zero.
It vanishes for a sufficiently small bound.

Finally, the image in \eqref{eqp:nonlinear} is dense. At the
incidences of a piece prescribe \(w_x\) on the positive side
and zero on the negative side of each intersection. Represent
these values by finite sums of logarithmic symbols, padding
with zero symbols to the same length. Distinct points of \(S\)
give inequivalent rank one valuations of \(E\). Weak approximation
in \(E\) applied to each entry of the symbols approximates all
prescriptions for that piece simultaneously. The symbol map to
the coordinates \(y_J\) is continuous on \(B_x\), since expansion
in the finite basis over \(B_x^p\) has bounded projections and
taking the root on \(B_x^p\) is continuous. These expansions
also compute the absolute differentials by differentiating
the basis monomials. We have obtained a dense additive subgroup
containing a neighbourhood of zero, proving surjectivity.
All arrows in \eqref{eqp:patchrow} are intrinsic restrictions
and differences with the prescribed signs, giving equivariance.
\end{proof}

\subsection{Reduction to a split annulus}

The following proposition supplies the splitting needed for
coefficients with monodromy.

\begin{proposition}\label{eqp:annulus}
Let \(y\) be a point of type \(3\) on \(X_E\), and let \(H\) be
a finite group of \(K\)-automorphisms of \(E\) fixing \(y\).
In every neighbourhood of \(y\) there is an \(H\)-stable connected
affinoid neighbourhood \(A\) whose boundary consists of two
points \(y_-,y_+\) of type \(3\), each fixed by \(H\).
The two connected components of \(A-\{y\}\) contain one boundary
point each. The restriction map
\begin{equation}\label{eqp:split}
 T_d(\mathcal M(A))\longrightarrow
 T_d(\mathcal H(y_-))\oplus T_d(\mathcal H(y_+))
\end{equation}
has an \(\F_p[H]\)-linear section.
\end{proposition}

We first make the geometry of the covering annulus precise.
Choose \(t\in E^H\) with \(v_y(t)=\rho\notin\Q\Gamma\) and
\(E/K(t)\) finite separable. For this, take the product over
\(H\) of a rational function with value outside \(\Q\Gamma\).
If its relative differential is zero, multiply the product by
\(1+\epsilon f\) for a separating parameter \(f\in E^H\) and
\(\epsilon\in K^\times\) sufficiently small. Such a parameter
exists because \(E^H/K\) is separably generated, and its
differential stays nonzero in the finite separable extension
\(E/E^H\). The image of \(y\) on the \(t\)-line is the Gauss
point of weight \(\rho\).

Take a Galois closure \(W^*/K(t)\) of \(E/K(t)\), and choose a
point above \(y\). It lies on the smooth locus of the curve of
\(W^*\), since that curve is generically smooth and the omitted
points are rigid. By \cite[3.1.1.5, 3.2.12.3, 3.6.35 and 4.3.9(1)]{eqp:Duc}
there is an open annular neighbourhood which splits into open
annuli after a finite separable extension of constants. Here we
use that the ground valuation is nontrivial. In the terminology
of that reference the annulus is \emph{gentiment virtuelle}
over its field of constants. This field is finite separable over
\(K\). Indeed it embeds into the completion at the chosen point,
which is finite over \(\widehat{K(t)}_\rho\), and for every finite
extension \(C/K\) we have
\begin{equation}\label{eqp:gauss}
       C\otimes_K\widehat{K(t)}_\rho=\widehat{C(t)}_\rho .
\end{equation}
This follows by expanding the Laurent coefficients in a basis
of \(C/K\) with bounded coordinate projections. The weight \(\rho\)
is still outside \(\Q\Gamma_C\), so the right hand side is a
field. This bounds the degrees of finite subextensions of the
field of constants.

Take a finite Galois extension \(K'/K\) giving this splitting and
put \(W=W^*K'\), using the component of the scalar extension
corresponding to a chosen lift \(w\) of our point. Then \(W/K(t)\)
is Galois. The curve of \(W\), viewed over \(K'\), is that component
of the curve of \(W^*\) after scalar extension. We can view its
analytic domains also over \(K\) by restriction of the action of
constants. Put
\[
 \mathcal D=\Gal(W/K(t))_w,\quad B=\widehat{K(t)}_\rho,\quad
 B_1=\mathcal H(w),\qquad l=\widetilde B_1 .
\]
The extension \(B_1/B\) is Galois with group \(\mathcal D\).
This follows by decomposing \(W\otimes_{K(t)}B\) over the
prolongations of the valuation. The group \(\mathcal D\)
acts on \(K'\) since \(K'/K\) is normal.

Choose an annulus coordinate \(u\) over \(K'\) at \(w\).
The annular neighbourhood in \cite[4.3.9(1)]{eqp:Duc} is chosen
with the original point on its analytic skeleton. Over its field
of constants a splitting extension preserves this skeleton and
the retraction onto it \cite[3.6.35.5--6]{eqp:Duc}. For an
algebraic extension all lifts of the point on a given component
are conjugate after passing to a common normal extension.
Consequently \(w\) lies on the skeleton of the split annulus.
This detail matters because a point of type \(3\) in an arbitrary
annulus need not lie on the skeleton. Here \(v_w(u)\notin\Q\Gamma\)
by the type of the lifted point.
In particular \(l=\widetilde {K'}\), by the Laurent series
description at this weight. The Laurent series for \(t\) has a
unique dominant monomial at \(w\). After shrinking to a closed
subannulus with \(w\) in its interior we have
\begin{equation}\label{eqp:dominant}
       t=c u^b(1+\epsilon(u)),\qquad
       c\in K'^\times,\quad b\in\Z-\{0\},\qquad
       \|\epsilon\|<1 .
\end{equation}
Indeed \(t\) has no pole close to \(w\), strict dominance persists
on a smaller interval, and \(b=0\) would give \(\rho\in\Q\Gamma\).
Norms of functions on closed annuli will be supremum norms.

Take a sufficiently small closed interval about \(\rho\), with
endpoints outside \(\Q\Gamma\), and let \(\Delta\) be the
corresponding closed annulus on the \(t\)-line. We may exclude
the branch locus of \(W/K(t)\) since it consists of finitely
many rigid points with values in \(\Q\Gamma\) or at \(0,\infty\).
The full inverse image of \(\Delta\) is a disjoint union of closed
annuli conjugate to the one containing \(w\), which we denote by
\(A'\). In fact choose disjoint annular neighbourhoods as above at
the conjugates of \(w\). The entire inverse image of a sufficiently
small \(\Delta\) lies in their interiors by compactness, since the
central radius on the \(t\)-line consists of one point. In each
neighbourhood \eqref{eqp:dominant} cuts out an interval of
\(u\)-radii. This also lets us put the image \(A\) of \(A'\) in
\(X_E\) inside any prescribed neighbourhood of \(y\).

Each of the central and two extreme \(t\)-radii has just one
point in \(A'\), by \eqref{eqp:dominant} and irrationality of the
corresponding \(u\)-weight over \(\Gamma_{K'}\). It follows that
\(\mathcal D\) is precisely the stabilizer of \(A'\).
It preserves \(|u|\) on \(A'\) by \eqref{eqp:dominant}.
Set
\[
 R=\{\sigma\in\mathcal D:\sigma|_E\in H\},\qquad
 Q=\Gal(W/E)_w .
\]
There is an exact sequence \(1\to Q\to R\to H\to1\).
Indeed one can extend any element of \(H\) to \(W\) and then
adjust by an element of \(\Gal(W/E)\) to fix \(w\). Over \(\Delta\)
the map \(X_W\to X_E\) is a finite \'etale \(\Gal(W/E)\)-torsor.
The component \(A'\) maps onto a connected component \(A\)
of the inverse image of \(\Delta\) in \(X_E\), and \(A'\to A\)
is a \(Q\)-torsor. This follows either by taking a geometric fibre
or by grouping the components over \(A\) into a single orbit.
Thus \(A\) is affinoid and \(H\)-stable. Its boundary is given by
the images \(y_-,y_+\) of the ends \(w_-,w_+\) of \(A'\), ordered
by increasing \(|u|\). The boundary assertion also follows from
openness of the finite maps of normal curves. Removing \(w\)
separates the two sides of the split annulus, and \(Q\) preserves
both sides. This gives the stated description of \(A-\{y\}\).

We record how a \(\mathcal D\)-equivariant section on \(A'\)
will prove Proposition~\ref{eqp:annulus}. Both the extension of
meromorphic fields and the extensions
\(\mathcal H(w_\pm)/\mathcal H(y_\pm)\) are Galois of group \(Q\).
Indeed the torsor has connected source, and at either end there
is a single point of \(A'\) over the corresponding point of \(A\).
Base change of the meromorphic field extension to either end is
exactly that one field extension, as one sees by tensoring the
finite \'etale affinoid algebras with \(\mathcal H(y_\pm)\).
Compose the section on \(A'\) with corestriction to \(\mathcal M(A)\).
The composite factors through \(Q\)-coinvariants on the two source
terms. Restriction to the ends now gives the isomorphisms
\[
        T_d(\mathcal H(w_\pm))_Q\simeqq T_d(\mathcal H(y_\pm))
\]
by base change and Lemma~\ref{surf:descent}. Precomposing with their
inverses gives the desired \(R/Q\)-equivariant section.

\subsection{Specializing the inertia group}

Choose a Sylow \(p\)-subgroup \(P\) of \(\mathcal D\). We need a
point of the annulus at which its two ends can be distinguished
by a meromorphic function. The condition on the residue extension
in the next lemma will make it possible to prescribe the value
of a cohomology class at one end.

\begin{lemma}\label{eqp:point}
There are rigid points \(z_*\) of \(X_W\) arbitrarily close to
\(w\), fixed by \(P\), such that
\[
            K''=\kk(z_*)\ \text{is finite separable over }K',
             \qquad \widetilde {K''}/l
                           \ \text{is purely inseparable}.
\]
Here \(\kk(z_*)\) is the field of the closed point on the
algebraic curve, with the unique valuation over that of \(K\).
\end{lemma}

\begin{proof}
Put \(B_0=B_1^P\), \(l_0=\widetilde B_0\). We will first give a
coordinate on \(B_0\), then specialize a finite set of equations
on the curve of \(W^P\).

\subsubsection*{A parameter on the tame subextension}
The degree \([B_0:B]=[\mathcal D:P]\) is prime to \(p\).
By \eqref{eqp:degree}, \(l_0/k\) is separable of degree prime
to \(p\) and the value group index is prime to \(p\).
Write \(\Gamma_0=\Gamma_{B_0}\) and
\(\Gamma_c=\Gamma_0\cap\Q\Gamma\).
There is a finite separable extension \(K_0/K\) in \(B_0\)
with residue field \(l_0\) and value group \(\Gamma_c\).
First lift \(l_0/k\) into \(B_0\) by Hensel's lemma. For a basis
element \(\gamma\) of \(\Gamma_c\) take \(n\) prime to \(p\)
with \(n\gamma\in\Gamma\). Choose \(b_0\in B_0\) of value
\(\gamma\) and \(a_0\in K^\times\) of value \(n\gamma\).
After multiplying \(a_0\) by a lifted residue constant,
\(b_0^n/a_0\) is a principal unit. Divide \(b_0\) by the
\(n\)-th root of this unit near \(1\). The resulting element is
algebraic separable over the lifted constant extension of \(K\).
Adjoining these elements produces \(K_0\), since values of
algebraic constants must lie in \(\Q\Gamma\).

The group \(\Gamma_0/\Gamma_c\) is infinite cyclic. Choose
\(\delta\in\Gamma_0\) lifting a generator so that
\(\rho\equiv a\delta\bmod\Gamma_c\) with \(a>0\).
The index \(a\) divides \([\Gamma_0:\Gamma\oplus\Z\rho]\).
In particular \(p\nmid a\). The same principal unit adjustment
gives \(s\in B_0\) and \(c_0\in K_0^\times\) satisfying
\begin{equation}\label{eqp:tame}
 B_0=\widehat{K_0(s)}_\delta,\qquad
       v(s)=\delta\notin\Q\Gamma,\qquad t=c_0s^a .
\end{equation}
For the field equality, the completed subfield on the right
contains \(B\) and realizes the whole residue field and value
group of \(B_0\), so the fundamental inequality and
\eqref{eqp:degree} give equality.

Let \(I=\ker(P\to\operatorname{Aut}l)\), and let \(l_1\) be the
maximal separable subextension of \(l/l_0\). Then \(P/I\) is
the Galois group of \(l_1/l_0\) and
\[
          B_1^I=\widehat{K_1(s)}_\delta ,
\]
where \(K_1/K_0\) is the unramified extension with residue field
\(l_1\). Indeed the right hand side is obtained by lifting this
residue extension inside \(B_1\), and the degrees agree.
Choose a presentation \eqref{eqp:K} of \(K_0\) with coefficient
field \(l_0\) and value parameters \(X_1,\ldots,X_h\), using
Lemma~\ref{eqp:series}. Extend the coefficient field to \(l_1\)
in \(K_1\). This gives the same series presentation of \(K_1\)
with \(l_1\) in place of \(l_0\), by expanding coefficients in
a basis of \(l_1/l_0\).

\subsubsection*{Equations near the Gauss point}
The point \(w\) is the unique prolongation of its restriction
\(w_0\) to \(W^P\), since its decomposition group in \(W/W^P\)
is all of \(P\). The completions of \(W^P\) and \(W^I\) at the
chosen places are \(B_0\) and \(B_1^I\), respectively.
In \(W^I\) take an integral lift \(\theta\) of a primitive
element of \(l_1/l_0\), using density. Its minimal polynomial
over \(W^P\) is integral at \(w_0\) with separable irreducible
reduction of degree \(|P/I|\), since this is already the degree
of the residue element and \([W^I:W^P]=|P/I|\).

For each nonzero character \(\chi:I\to\F_p\) write the corresponding
cyclic subextension of \(W/W^I\) as
\[
                    Z^p-Z=f_\chi,\qquad f_\chi\in W^I .
\]
It remains a ramified extension of degree \(p\) over \(B_1^I\),
since the full relative Galois group \(I\) acts trivially on \(l\).
Here a ramified extension includes one with nontrivial purely
inseparable residue extension. In particular
\(f_\chi\notin\cO_{B_1^I}+\wp(B_1^I)\), where
\(\wp(z)=z^p-z\). Over a henselian field this sum consists
exactly of the parameters giving an unramified or trivial
Artin--Schreier character, by lifting the residue character.

Shrink to a nonempty affine open of the algebraic curve of \(W^P\)
so that the covering by \(W\) is a \(P\)-torsor, the quotient by
\(I\) is presented by the polynomial of \(\theta\), and the cyclic
quotients over the latter are given by the indicated equations.
This is possible by extending the finitely many generic equations
and isomorphisms after inverting their denominators.

All these data can be evaluated on a small annulus in the
\(s\)-coordinate. To justify this even when \(K_0\) is not a field
of constants in \(W^P\), consider \(C=K_0\) or \(K_1\).
Any element of \(\widehat{C(s)}_\delta\) separably algebraic over
\(C(s)\) is represented by an analytic germ at the Gauss point.
For its separable equation \(f\), choose \(r_0\in C^\times\)
sufficiently small and a rational function \(z\in C(s)\)
sufficiently close to the chosen root that
\[
        \frac{f(z+r_0 Z)}{r_0 f'(z)}
                    =Z+\sum_{j\ne1} c_j Z^j,\qquad |c_j|<1
\]
at the Gauss point and the chosen root is at distance less than
\(|r_0|\) from \(z\). The rational coefficients are analytic with
the same strict bounds on a small closed annulus. The equation
is a contraction on its closed unit ball in the supremum norm,
giving the required branch. Equality of such germs can be tested
at the Gauss point by uniqueness of the Laurent expansion.
The function fields \(W^P,W^I\) are separable over \(K(t)\),
so this applies to their indicated embeddings by \eqref{eqp:tame}.
It gives compatible analytic germs for all affine coordinates,
relations and denominators, including \(\theta\) and the \(f_\chi\).

\subsubsection*{Keeping every inertia character ramified}
Expand in the \(h+1\) parameters \(X_1,\ldots,X_h,s\) of
\(\widehat{K_1(s)}_\delta\). Each \(f_\chi\) has finitely many
terms of negative value. Modulo \(\wp\), a term with exponent
vector in \(p\Z^{h+1}\) and coefficient in \(l_1^p\) can be
replaced by its \(p\)-th root. Combine equal monomials and repeat.
The process terminates because a nonzero integral exponent vector
is divisible by only a finite power of \(p\). Thus, modulo
\(\wp\) and terms of nonnegative value, each \(f_\chi\) takes
the form
\begin{equation}\label{eqp:negative}
     \sum_i \lambda_i X^{\alpha_i}s^{n_i},\qquad
     \lambda_i\in l_1^\times,\quad
     \alpha_i\in\Z^h,\quad n_i\in\Z .
\end{equation}
For each term, either \((\alpha_i,n_i)\notin p\Z^{h+1}\)
or \(\lambda_i\notin l_1^p\).
The sum is nonempty by ramification, and its values are pairwise
distinct. The operations subtracted only finitely many explicit
Artin--Schreier differences. More precisely, for a finite
Laurent sum \(h_\chi\) the analytic germ
\[
   g_\chi=f_\chi-\wp(h_\chi)
         =\sum_i\lambda_iX^{\alpha_i}s^{n_i}+b_\chi
\]
has integral remainder \(b_\chi\). We test the two smallest
values in the specialization of \(g_\chi\). The original
\(f_\chi\) may have lower terms, but gives the same character
after specialization. The remaining integral germ is a
residue constant plus a germ of positive value, because
\(\delta\notin\Q\Gamma\). On shrinking the annulus this last
germ remains of positive value. The same argument preserves the
reductions of all the coefficients of the polynomial of \(\theta\)
and of \(\theta\) itself. In particular all these assertions hold
at substitutions into finite extensions with \(v(s)\) close enough
to \(\delta\).

We make a single substitution
\begin{equation}\label{eqp:substitution}
              s=c(1+z),\qquad
      v(c)\ \text{close to }\delta,\qquad
            0<v(z)\ \text{small},\quad
            v(z)\notin p\Gamma_{K_0'} .
\end{equation}
Here \(c,z\) are monomials in the value parameters of \(K_0'\),
and \(K_1'=K_1K_0'\). The choices are as follows.

\begin{itemize}
\item If \(h\geq2\), put \(K_0'=K_0\). The value group and every
coset of its subgroup of \(p\)-multiples are dense in \(\mathbb R\).
\item If \(h=1\), take \(X_1=\pi_0\) a uniformizer of \(K_0\).
For an arbitrarily large integer \(N\) prime to \(p\), put
\[
      K_0'=K_0(\pi_0^{1/N}),\qquad z=\pi_0^{1/N},
                         \qquad c=z^m
\]
with \(m\in\Z\) chosen to approximate \(\delta\) by \(m v(z)\).
This extension is totally ramified of degree \(N\) and separable.
The new value group has generator \(v(z)\), and the old group
injects modulo \(p\) into the new one since the map on exponent
vectors is multiplication by \(N\). The unramified extension
\(K_1'/K_0'\) still has residue extension \(l_1/l_0\) of the same
degree, by irreducibility of the residue polynomial. The parameters
of \(K_1'\) are now \(z\) and the same coefficient field \(l_1\).
Only the field in which we evaluate the germs has changed.
The \(P\)-torsor over the chosen open and its quotient by \(I\)
were fixed before making this choice.
\end{itemize}

For each character, let \(A_0=\lambda X^\alpha c^n\) denote
the lowest term of \eqref{eqp:negative} at \(s=c\), with
\(\mu=v(A_0)<0\). All the strict inequalities between values
at weight \(\delta\) persist at \(v(c)\) sufficiently close to it.
Choose the parameters so that for every character
\[
 \mu+v(z)<\mu/p,\qquad
 \mu+v(z)<v(\lambda_i X^{\alpha_i}c^{n_i})
                          \quad\text{for every other term }i .
\]
This is possible simultaneously because the lists are finite
and the gaps at \(\delta\) are positive.

In a series of the form \(b+\wp(u)\) with \(b\) integral and
lowest value \(\mu<0\), every term of value strictly below
\(\mu/p\) comes from \(u^p\). Thus its value is a \(p\)-multiple
in \(\Gamma_{K_1'}=\Gamma_{K_0'}\) and its coefficient lies in
\(l_1^p\). At the substitution \eqref{eqp:substitution}, the
term \(A_0\) already violates this condition if either
\(\mu\notin p\Gamma_{K_0'}\) or \(\lambda\notin l_1^p\).
Otherwise \(p\nmid n\). Indeed, if \(p\mid n\), the value of
\(X^\alpha\) would be divisible by \(p\) in the new group,
hence in the old one, contrary to \eqref{eqp:negative}.
The next term is then \(nA_0z\), of value \(\mu+v(z)\) which
is not a \(p\)-multiple. This works also for \(n<0\), by the
convergent expansion of \((1+z)^n\). Therefore every specialized
inertia character remains ramified.

\subsubsection*{The resulting point}
Evaluation first gives a \(K_0'\)-point on the open of the curve
of \(W^P\). The specialized quotient by \(I\) is
\(\Spec K_1'\). Indeed its defining polynomial has the original
separable irreducible reduction and \(\theta\) evaluated by its
germ gives a root in \(K_1'\). Over this field the \(I\)-torsor
is connected. Otherwise its monodromy would lie in a proper
subgroup of \(I\), hence in the kernel of a nonzero character
\(I\to\F_p\), contradicting the calculation above. Consequently
the specialized \(P\)-torsor is the spectrum of a field \(L_1\),
finite separable over \(K_0'\), with \(L_1/K_1'\) Galois of
group \(I\). Its residue extension over \(l_1\) is purely
inseparable. Any nontrivial separable residue part would yield
a nontrivial unramified quotient of \(I\) and thus an unramified
character of order \(p\). This reasoning also covers \(I=1\).

The projection from the specialized torsor \(\Spec L_1\)
to the original one on the curve of \(W\) is \(P\)-equivariant.
Its single image point \(z_*\) is closed and fixed by \(P\).
The induced embedding \(K''=\kk(z_*)\hookrightarrow L_1\) is
\(P\)-equivariant and carries the constants \(K'\) by the
specialized embedding. All these fields are
finite separable over \(K\). The embeddings respect the unique
valuations over \(K\), so
\[
                l=\widetilde{K'}\ \subseteq\
                 \widetilde{K''}\ \subseteq\ \widetilde L_1 .
\]
The separable degrees of the outer fields over \(k\) are equal,
since
\[
       [\widetilde L_1:k]_{\sep}
                =[l_1:k]=[l:k]_{\sep}.
\]
The last equality uses separability of \(l_0/k\). Multiplicativity
of separable degrees proves the required purely inseparable
residue extension, without identifying the two lifts of \(l_1\).

Finally the points on the curve of \(W^P\) so obtained approach
\(w_0\) as \(v(c)\) tends to \(\delta\). Every nonzero germ in
the \(s\)-coordinate has a unique dominant Laurent term at that
weight, which controls its absolute value on a sufficiently small
interval. Apply this to the finitely many functions defining any
given neighbourhood of \(w_0\). Since \(X_W\to X_{W^P}\) is a
closed map and \(w\) is the unique point over \(w_0\), we can make
\(z_*\) lie in any prescribed neighbourhood of \(w\).
\end{proof}

\subsection{Prescribing the two end values}

\begin{proof}[Completion of the proof of Proposition~\ref{eqp:annulus}]
Use Lemma~\ref{eqp:point} to put \(z_*\) in the interior of \(A'\).
Write \(a=u(z_*)\in K''\) and let \(A''\) be the closed annulus
over \(K''\) obtained by extending the constants of \(A'\).
It has a distinguished \(K''\)-point with coordinate \(a\).
Every \(\sigma\in P\) acts on \(K''\) by its action at the fixed
closed point. This action extends the action on \(K'\), and
the simultaneous action on \(A''\) preserves the distinguished
point. In particular \(\sigma(a)\) is the value of \(\sigma(u)\)
at \(a\).

By \eqref{eqp:purecores} the inverse corestriction
\[
                \eta:T_r(K')\simeqq T_r(K'')
\]
is \(P\)-equivariant. At the two ends of \(A'\) the maps
\begin{equation}\label{eqp:ends}
       T_r(K')\simeqq T_d(\mathcal H(w_\pm)),
       \qquad v\longmapsto v\cup\{u\}
\end{equation}
are isomorphisms by Proposition~\ref{eqp:inertia}, since the
value group at either end adds the independent value of \(u\)
to \(\Gamma_{K'}\). Orient both by appending this value last.
For \(v_-,v_+\in T_r(K')\) consider the class
\begin{equation}\label{eqp:twoclasses}
     \eta(v_-)\cup\{u/(u-a)\}+\eta(v_+)\cup\{u-a\}
                               \ \in T_d(\mathcal M(A'')).
\end{equation}

Two kinds of factors can be dropped from the last slot. A nonzero
constant contributes zero since \(\pdim K''=r<d\). A factor
\(1+g\), with \(\|g\|<1\) on \(A''\), also contributes zero.
In fact \eqref{eqp:lift} expresses the class preceding the last
slot as a sum of unramified characters times symbols. For a finite
unramified constant extension splitting such a character, choose
an integral constant \(b\) of trace one. Then
\[
     \big\|N(1+bg)-(1+g)\big\|\leq\|g\|^2.
\]
The norm is taken on the annulus after this constant extension.
The inequality follows by expanding the product of the conjugates
in an unramified Galois splitting extension, which one may choose
cyclic for a single character. Replace \(g\) successively by
\((1+g)/N(1+bg)-1\). The infinite product of correcting factors
converges to an analytic unit whose field norm is \(1+g\).
This proves the vanishing by the projection formula. The same
argument applies to principal units in the completed fields of
the ends.

For \(\sigma\in P\) write \(\sigma(u)=\sum_i a_i u^i\) on \(A'\).
Since it has absolute value \(|u|\) on every Gauss radius, the
term \(a_1u\) has \(|a_1|=1\) and all other terms are strictly
smaller throughout the closed interval. Indeed a different
power cannot equal the bound at an interior radius without
exceeding it on one side. At the endpoints a tie is excluded
by the irrational weights. Uniform convergence gives a common
strict bound for the ratios of the other terms to \(u\).
Consequently
\begin{equation}\label{eqp:difference}
   \frac{\sigma(u)-\sigma(a)}{u-a}=a_1(1+g),\qquad \|g\|<1 .
\end{equation}
For \(i>0\) the divided difference of \(u^i\) and \(a^i\)
has absolute value at most \(\max(|u|,|a|)^{i-1}\). For \(i<0\)
the bound is \(\min(|u|,|a|)^{i-1}\), so the same estimates on
the original Laurent coefficients apply to the divided series.
Together with the analogous expression for \(\sigma(u)/u\)
this proves \(P\)-equivariance of \eqref{eqp:twoclasses} and
\eqref{eqp:ends}.

At the smaller radius, \(u-a\) is a constant times a principal
unit. At the larger radius it is \(u\) times a principal unit.
Thus the two restrictions of \eqref{eqp:twoclasses} are
\(\eta(v_\pm)\cup\{u\}\) in their respective fields.
Corestrict from \(\mathcal M(A'')\) to \(\mathcal M(A')\).
The extension is obtained by tensoring with \(K''\) over \(K'\).
Indeed the scalar extension of the affinoid algebra is again an annulus
algebra, hence a domain, and one can localize at the nonzero
elements of the original algebra. At each end the same tensor
product is a single field by \eqref{eqp:gauss} applied to \(u\).
Base change and the projection formula therefore send the end
values to \(v_\pm\cup\{u\}\).

Using \eqref{eqp:ends} we have constructed a \(P\)-equivariant
section \(s_P\) of restriction on \(A'\). The map
\[
             \frac{1}{[\mathcal D:P]}
                \sum_{\sigma\in\mathcal D/P}\sigma s_P\sigma^{-1}
\]
is a \(\mathcal D\)-equivariant section, since \(P\) is a Sylow
\(p\)-subgroup. The descent through \(Q\) described before
Lemma~\ref{eqp:point} now proves \eqref{eqp:split}.
\end{proof}

\subsection{Descent of the local vanishing}

\begin{proof}[Proof of Theorem~\ref{eqp:theorem}]
First suppose \(M\) finite. Let \(E/L\) be a finite Galois
extension trivializing \(M\), \(G=\Gal(E/L)\) and
\(f:X_E\to X_L\) the quotient. The extension \(E/K\) is separably
generated since \(L/K\) is regular. Represent a class in the kernel
by \(a\in T_d(E)\otimes M\), using Lemma~\ref{surf:descent}.
Fix \(y\in X_L\) and range \(x\) over the entire fibre of \(f\)
at \(y\). By restriction and corestriction for the factors over
the henselization, the hypothesis gives
\begin{equation}\label{eqp:relations}
       (a|_{E_{v_x}^{\henc}})_{x\mid y}\ \in\
       \sum_{g\in G}(g-1)
          \left(\bigoplus_{x\mid y} T_d(E_{v_x}^{\henc})\otimes M\right).
\end{equation}
To see the role of the whole fibre, at a fixed \(x_0\) the left
side, on identifying coinvariants with the \(G_{x_0}\)-coinvariants
of one summand, is represented by
\(\sum_{g\in G/G_{x_0}}(g^{-1}a)|_{E_{v_{x_0}}^{\henc}}\).
The group acts on both factors.

The henselizations embed equivariantly in the meromorphic germ
fields. The resulting relation is already valid on a family of
pairwise disjoint connected affinoid neighbourhoods \(V_x\) with
\(gV_x=V_{gx}\). Indeed the germ field is the filtered union of
the meromorphic fields of such neighbourhoods at a given point.
Milnor symbols and continuous cohomology commute with this union,
as finite separable algebras, cocycles, symbol relations and
coboundaries all use only finite data. One can thus shrink to
realize the finite relation, intersect with the finitely many
translates and take the connected components containing the
specified points. Since \(f\) is closed, there is an open
neighbourhood \(O_y\) of \(y\) with
\[
                   f^{-1}(O_y)\subseteq\bigcup_{x\mid y}
                                                \operatorname{Int}(V_x).
\]

Take a finite affinoid refinement of the cover by the \(O_y\)
as above and pull it back to \(X_E\), taking connected components.
The finite group \(G\) permutes the pieces. At each orbit of
intersection points use Proposition~\ref{eqp:annulus} for the
stabilizer of a representative and translate its neighbourhood
\(A\) over the orbit. Take these neighbourhoods pairwise disjoint,
each in the inverse image of one \(O_y\) and meeting only the
two incident pieces. Insert \(A\) as a new piece, removing its
interior from the old pieces. Each of the two sides of \(A\)
lies in one of the incident pieces, since it is connected and
there are no further intersections there. Both pieces have to
meet \(A\) away from its centre, since each is connected and
has more than one point. Thus they occupy different sides.

The trimmed old pieces, separated into connected components, are
again finitely many affinoid domains with nonempty interiors.
Indeed they are compact analytic domains, since near each cut
the part retained is defined by the corresponding closed radius
inequality on \(|t|\). See also \cite[4.2.12 and Proposition
4.2.14]{eqp:Duc} for the branches and domains cut out by points
of type \(3\). Each nonempty component
meets a boundary point, as a component with no boundary would be
open and closed in \(X_E\). The boundary is finite, and each
component is affinoid by \cite[Theorem 6.1.3(B)]{eqp:Duc}, using
normality and connectedness. The ends can be taken strictly
inside the two original sides, so each retained end has a
neighbourhood on the retained side. This verifies the cover
conditions for Proposition~\ref{eqp:ordinary}. Order each new
intersection with the inserted piece first. Each end of an
inserted piece is fixed by its stabilizer. The sections in
\eqref{eqp:split} transported over the orbits, with zero entries
on the old pieces, form a \(G\)-equivariant section of the full
difference map \(\delta\) for \(T_d\).

For every orbit of pieces of this final cover the tuple of
restrictions of \(a\) vanishes in the coinvariants of the direct
sum over that orbit. In fact take a representative \(U\) lying
in \(f^{-1}(O_y)\). It lies in a single \(V_x\) by connectedness.
Its stabilizer lies in \(G_x\) by disjointness of the translates.
Restriction from the tuple over all \(V_x\) to the tuple over
the translates of \(U\) is therefore well defined and
\(G\)-equivariant. Apply it to \eqref{eqp:relations} on the
neighbourhoods. Hence the class of \(a\) is zero in
\((\bigoplus_U T_d(E_U)\otimes M)_G\).
By the equivariant splitting of \eqref{eqp:patchrow} the map
from \((T_d(E)\otimes M)_G\) to this group is injective.
This proves the assertion for finite \(M\).

For a discrete \(M\) represent the class over a finite submodule
\(M_0\). Such submodules exhaust \(M\) by finiteness of the orbit
of each vector. Fix \(\pi\in K\) of positive value. The valuation
rings of \(L\) containing \(\cO_K\) in which \(\pi\) has positive
value form a compact set in the constructible topology. This
set may contain valuations of higher rank. Each has a nontrivial
rank one coarsening, since its rational rank is at most \(h+1\)
by the Abhyankar inequality. This coarsening either extends the
valuation of \(K\) or is trivial on \(K\). The decomposition group
for a refinement is contained in that for the coarsening with
compatible prolongations, so the class vanishes with coefficients
in \(M\) throughout this compact set. By continuity of cohomology
under filtered unions, at each such valuation it already vanishes
over a finite submodule containing \(M_0\).
Lemma~\ref{surf:open} and compactness give a single finite
submodule with that property by taking a finite sum.

It remains to consider the valuations trivial on \(K\). These
correspond to closed points on the curve of \(L\). At all but
finitely many the class over \(M_0\) already vanishes. Indeed
trivialize \(M_0\) by a finite Galois extension and represent the
class by finitely many ordinary classes upstairs as above. By
\eqref{cartier} each is a sum of Artin--Schreier characters
times \(d\)-fold symbols. Away from finitely many closed points
the characters are unramified and the entries are units. The
residue field is finite over \(K\), of \(p\)-rank \(d-1\), so
the residue symbol in \(\nu_d\) is zero. Lifting its Milnor
relations expresses the unit symbol as a sum of symbols having
a principal unit entry. In detail, lift multiplicative relations
up to principal units, and lift each Steinberg pair as \(z,1-z\).
Principal units are norms from the unramified splitting field
in the henselization. Thus the cup product vanishes there, and
base change of corestriction proves the assertion downstairs.
Enlarge the finite submodule once more for the finitely many
exceptions. The finite case now gives vanishing over this
submodule and hence over \(M\).
\end{proof}

\section{Detection in arbitrary dimension}\label{det:section}

For any field \(F/\F_p\) of finite transcendence degree write
\(d(F)=\trdeg_{\F_p}F\).
Let \(\mathcal V(F)\) be the nontrivial rank one valuations \(v\)
of \(F\) for which
\begin{equation}\label{det:equality}
       \operatorname{rrk}\Gamma_v+d(\kk(v))=d(F).
\end{equation}
Here \(\operatorname{rrk}\Gamma=\dim_{\Q}(\Gamma\otimes\Q)\).
The residue fields in this equality are finitely generated by
Lemma~\ref{eqp:series}. We write \(F_v^{\henc}\) for a henselization
and \(F_v^\wedge\) for a completion at \(v\).

\begin{theorem}\label{det:main}
Let \(F/\F_p\) be finitely generated, \(d=d(F)\geq2\).
For every discrete \(\F_p[G_F]\)-module \(M\), restriction gives
an injection
\begin{equation}\label{det:eq}
 T_d(F,M)\ \lhook\joinrel\longrightarrow\
       \prod_{v\in\mathcal V(F)} T_d(F_v^{\henc},M).
\end{equation}
One can replace the henselizations by the completions.
\end{theorem}

The use of discrete modules of arbitrary dimension is essential to
the following induction. Even when the given \(M\) is finite, the
module on the field with one fewer variable need not be finite.
We first verify descent of the coefficients, passage to a complete
base, and vanishing at the omitted valuations.

\subsection{Changing the base in a regular extension}

\begin{lemma}\label{det:descent}
Let \(L/F\) be a finitely generated regular extension of
transcendence degree \(b\), with \(n=\pdim F<\infty\) and \(d=n+b\).
For a discrete \(\F_p[G_L]\)-module \(M\) there is a discrete
\(\F_p[G_F]\)-module \(N\) and, for each separable algebraic
extension \(P/F\), an isomorphism
\[
             T_d(LP,M)\simeq T_n(P,N)
\]
compatible with restriction in \(P\).
\end{lemma}

\begin{proof}
Take \(F_s\subset L_s\), put \(J=G_{LF_s}\) and set
\[
        W=\nu_b(L_s\bF),\qquad N=(W\otimes_{\F_p}M)^J .
\]
Regularity identifies \(G_L/J\) with \(G_F\). For every finite
separable extension \(B/LF_s\), Proposition~\ref{prop:relative}
over \(F_s\) gives
\[
       T_d(B)=0,\qquad
       \nu_d(B)\simeq\nu_n(F_s)\otimes_{\F_p}\nu_b(B\bF).
\]
Indeed \(B/F_s\) is separably generated and its algebraic constants
are \(F_s\). These isomorphisms are compatible with separable
inclusions \(B\subset B'\). To check this at level \(j\) in
\eqref{definitionPhi}, the extension
\(F_s(B')^{p^j}/F_s B^{p^j}\) is separable of degree \([B':B]\).
This follows by taking powers and adjoining purely inseparable
constants. Its compositum with \(B\) is \(B'\). Thus the pure norm
square is a field base change, and powered entries restrict to the
same entries. Transport by \(G_L\) commutes with the construction.
Taking the union gives
\[
         \nu_d(L_s)\simeq\nu_n(F_s)\otimes_{\F_p} W
\]
as \(G_L\)-modules. Since \(J\) fixes the first factor, the
\(J\)-invariants after tensoring with \(M\) are
\(\nu_n(F_s)\otimes_{\F_p}N\).

Also \(H^1(J,\nu_d(L_s)\otimes M)=0\). For finite permutation
modules this follows from the vanishing for \(B\) and Shapiro's
lemma. Every finite module is a quotient of a finite permutation
module, and \(H^1\) here is right exact. Pass to the filtered union
of finite submodules. Inflation for \(J\subseteq G_{LP}\) now gives
the asserted isomorphism, with the same \(N\) at all levels.
\end{proof}

\begin{lemma}\label{det:dense}
Let \(A\) be a nontrivially valued henselian field of rank one
and characteristic \(p\), with
\(\pdim A=\pdim\widehat A<\infty\). Let \(P/A\) be finitely generated.
Then \(P\otimes_A\widehat A\) is a domain. With
\(P'=\Frac(P\otimes_A\widehat A)\), for every \(j\geq 0\)
and discrete \(\F_p[G_P]\)-module \(M\) the map
\[
                          T_j(P,M)\longrightarrow T_j(P',M)
\]
is injective.
\end{lemma}

\begin{proof}
The \(\widehat A^p\)-linear span of \(A\) in \(\widehat A\) is
finite dimensional, hence closed, and contains a dense subfield.
Equality of ranks shows that a \(p\)-basis of \(A\) stays a
\(p\)-basis. Thus \(\widehat A/A\) is separable. Krasner's lemma
and henselianity give relative separable algebraic closedness.
It follows that \(\widehat A/A\), and then \(P'/P\), are regular.

By filtered limits it suffices to treat a finite \(M\). A given
cocycle factors through a finite Galois extension \(B/P\) trivializing
\(M\), with values in \(\nu_j(B)\otimes M\). Indeed, take a common
open normal subgroup in its zero set fixing the finite data and use
\eqref{fieldH}. The extension \(B'=\Frac(B\otimes_A\widehat A)\)
of \(P'\) has the same Galois group. If the cocycle becomes a
coboundary, any element realizing this is fixed by \(G_{B'}\)
and therefore belongs to \(\nu_j(B')\otimes M\).

The existence of such an element amounts, for this particular
witness, to finitely many polynomial equations and inequations over
\(A\) having a solution over \(\widehat A\). Here are the details of
this reduction. Choose a basis of \(M\), a transcendence basis \(t\)
of \(P/A\), and a vector space basis of \(B/A(t)\). Write the finitely
many entries of Milnor symbols in the witness and in proofs of the
coboundary identities in the latter basis. A proof of equality uses
only a finite sum of multilinearity, Steinberg and \(p\)-multiple
relations in the free group on symbols. For each field entry use
rational functions of \(t\) with the degrees occurring in this proof.
Multiplication and the group action are given by fixed matrices of
structure constants over \(A(t)\). Clearing denominators and equating
coefficients gives the equations. To keep a field entry or denominator
nonzero one can require one of its nonzero coefficients to stay
nonzero. This also covers an inseparable choice of \(P/A(t)\).

Take the finite type integral \(A\)-algebra generated in \(\widehat A\)
by the coordinates of the solution and inverses of the prescribed
nonzero quantities. Its fraction field is separably generated over
\(A\), so its spectrum has a nonempty smooth open. The given
\(\widehat A\)-point maps to its generic point. Density and Hensel's
lemma in \'etale coordinates give an \(A\)-point of that open
\cite[Lemma 3.16]{eqp:Meh}. Substitution gives a coboundary in
\(\nu_j(B)\otimes M\), as required.
\end{proof}

\subsection{Valuations with transcendence defect}

\begin{lemma}\label{det:defect}
Suppose \(F/\F_p\) is finitely generated, \(d=d(F)\), and \(v\)
is a nontrivial rank one valuation with
\[
       h=\operatorname{rrk}\Gamma_v,\qquad
       e=\trdeg_{\F_p}\kk(v),\qquad n=h+e<d .
\]
Then \(T_d(F_v^{\henc},M)=0\) for every discrete
\(\F_p[G_{F_v^{\henc}}]\)-module \(M\).
\end{lemma}

\begin{proof}
First take a class on \(F\) with trivial coefficients. Choose
\(h\) elements whose values are rationally independent and \(e\)
units whose residues form a transcendence basis. They generate
a rational subfield \(C_0\) of transcendence degree \(n\).
For large \(u\), the extension \(C_0 F^{p^u}/C_0\) is separably
generated, by descending a separating presentation over the perfect
closure of \(C_0\) as in the proof of
Proposition~\ref{prop:relative}. We can replace \(F\) by this
subfield using the pure top norm of Lemma~\ref{lem:pure}.
Indeed a finite purely inseparable extension has a unique prolongation
of a valuation and its henselization is the compositum with the
henselization of the smaller field, with unchanged degree. This
follows also by identifying the absolute Galois groups and the
stabilizers of the extended valuation. The pure norms thus commute
with this separable base change, and the numbers \(h,e\) are unchanged.

Let \(C\) be the relative algebraic closure of \(C_0\) in the
resulting field \(F\). It is finite over \(C_0\) and \(F/C\)
is regular of transcendence degree \(r=d-n\).
After a further top norm to \(F_j=CF^{p^j}\), the class is a sum
of terms
\begin{equation}\label{det:generators}
  \cor_{F_j C'/F_j}\!
       \left(\eta|_{F_j C'}\cup\{u_1,\ldots,u_r\}\right),
       \qquad \eta\in T_n(C'),\quad u_i\in(F_j C')^\times ,
\end{equation}
where \(C'/C\) is finite separable.
In fact \eqref{relativeH} writes it in
\(T_n(C,\nu_r(F\overline C))\). For a geometric symbol \(b\)
choose \(j_b\) and \(C'\) so that the \(p^{j_b}\)-th powers of
its entries belong to \(F_{j_b}C'\). Then \(G_{C'}\) fixes \(b\).
The permutation modules on \(G_C/G_{C'}\), mapped by the identity
cosets to their symbols, together surject onto the geometric module.
Apply right exactness and Shapiro's lemma. Only finitely many terms
are needed. At a common sufficiently deep level the construction
\eqref{definitionPhi} gives exactly \eqref{det:generators}, since
inflation and transfer use the same cosets under a regular extension.

At every prolongation to \(F_jC'\), the restriction to \(C'\)
satisfies \eqref{det:equality}, since \(C'\) is finite over \(C_0\).
By \eqref{eqp:lift}, on the henselization there, \(\eta\) is a sum
of unramified characters times \(n\)-fold symbols. The characters
remain unramified on the larger henselian field. Each is now
multiplied by a \(d\)-fold symbol. The subgroup generated by the
\(d\) values is free of rank at most \(h\), even if the entire
value group is not finitely generated. A unimodular change of the
entries makes at least \(d-h>e\) of them units and changes the symbol
only by a sign. Here \(\{a,a\}=\{a,-1\}=0\) modulo \(p\).
The residue field is algebraic over a field generated by the \(e\)
residue parameters, hence has \(p\)-rank at most \(e\). The symbol
of these units therefore reduces to zero. A relation in its reduction
can be lifted modulo symbols with a principal unit entry, by lifting
products and the pairs \(x,1-x\) in Steinberg relations. Principal
units are norms from the unramified extension splitting the character,
as in the proof of Proposition~\ref{eqp:inertia}. The projection
formula kills the entire product. This holds at every prolongation,
so base change of corestriction proves the assertion for the class
on \(F\).

The same proof works on every finite separable extension of \(F\)
at any prolongation. Every class with trivial coefficients over a
finite separable extension of \(F_v^{\henc}\) descends to one of
these finite fields over \(F\). Its henselization at the chosen
prolongation maps into the given henselian field. Finally use
permutation modules, right exactness and filtered unions as in
Lemma~\ref{det:descent}.
\end{proof}

\subsection{Induction on transcendence degree}

\begin{proof}[Proof of Theorem~\ref{det:main}]
For \(d=2\) combine Theorem~\ref{surf:thm} with
Lemma~\ref{det:defect}. Suppose \(d>2\) and let \(F\) be the field
in question. Take the relative algebraic closure \(A\) in \(F\)
of the field generated by the first \(d-1\) entries of a separating
transcendence basis over \(\F_p\). Then \(F/A\) is regular of
transcendence degree one. By Lemma~\ref{det:descent} and the
induction hypothesis it suffices to test the class over
\(F A_v^{\henc}\) for \(v\in\mathcal V(A)\). By
Lemmas~\ref{eqp:series} and \ref{det:dense} it suffices in turn
to test it over \(F'=F A_v^\wedge\), a regular function field of
one variable over \(A_v^\wedge\). This notation denotes the fraction
field after extending the constants.

Take a class whose restrictions in \eqref{det:eq} all vanish.
By Lemma~\ref{det:defect} it vanishes over the henselization at
every nontrivial rank one valuation of \(F\).
Apply Theorem~\ref{eqp:theorem} to \(F'\).
A test valuation \(w\) nontrivial on \(F\) gives zero by functoriality
of henselization. If \(w\) is trivial on \(F\), it is trivial on
\(A_v^\wedge\), since otherwise its restriction there is equivalent
to \(v\). Hence \(w\) is the valuation of a closed point of the
normal projective curve of \(F'/A_v^\wedge\). Its residue field
has \(p\)-rank \(d-1\).

At such a point the image of \(T_d(F,M)\) is automatically zero.
Indeed represent an element by a sum of transfers from finite
separable extensions of \(F\) with trivial coefficient action on
the finite data, using permutation presentations. At all the
corresponding extensions of \(w\) the valuation is still trivial
on these algebraic extensions of \(F\). A character from such a
field is unramified, and all nonzero symbol entries are units.
Every ordinary class is a sum of characters times \(d\)-fold symbols
by \eqref{cartier}. Each product is zero over the henselization,
by the unit argument of Lemma~\ref{det:defect} applied with \(d\)
unit entries and residue \(p\)-rank \(d-1\).
Base change of the transfers proves the assertion. This exhausts
the tests of Theorem~\ref{eqp:theorem} and proves injectivity.
The completion assertion follows from Proposition~\ref{eqp:inertia}.
\end{proof}

\begin{corollary}\label{det:global}
For a finitely generated extension \(E/K\) of transcendence
degree \(i\), the map
\begin{equation}\label{det:horizontal}
 T_{i+1,m}(E)\ \longrightarrow\
 \prod_{v\in|C|}\;\bigoplus_{P\mid E\otimes_K H_v} T_{i+1,m}(P)
\end{equation}
is injective. The inner sum is over field factors.
\end{corollary}

\begin{proof}
First work modulo \(p\). For \(i=0\) this is the Brauer
local-global injection for \(E\), including when \(E/K\) is
inseparable. For \(i>0\), take a nonzero class and a place
\(w\in\mathcal V(E)\) detecting it by Theorem~\ref{det:main}.
If \(w\) is nontrivial on \(K\), the henselization \(E_w^{\henc}\)
receives a factor over the corresponding \(H_v\), which must already
detect the class.

Otherwise \(K\) embeds in \(l=\kk(w)\). Choose an orientation
of the value group of \(w\). Its rational rank \(h\) is positive, and
\eqref{eqp:inertiamap} gives a nonzero class in \(T_{i+1-h}(l)\).
We have \(\trdeg_K l=i-h\). By induction it stays nonzero over
some factor of \(l\otimes_K H_v\). As \(w\) is trivial on \(K\),
finite separable constant extensions are unramified at \(w\).
To be explicit, for every finite \(K'\subset H_v\) over \(K\),
the chosen residue factor over \(K'\) lifts to a factor of the
finite \'etale algebra \(\cO_{E_w^{\henc}}\otimes_K K'\).
Its fraction field is the henselization at a prolongation of
\(w\) to a field factor of \(E\otimes_K K'\).
These lifts are compatible by the henselian property.
In the lifted fields the value group stays fixed and the residue
identifier \eqref{eqp:lift} commutes with restriction. The class
remains nonzero at every one of these finite levels, hence in
their union by continuity. The union receives the corresponding
factor of \(E\otimes_K H_v\). This finishes the induction.
Apply \eqref{layers} on source and target for the other \(m\).
We prove finite support separately in Section~\ref{sec:comparison}.
\end{proof}

\subsection{The top group at a prescribed henselian place}

One more consequence will be used on models over \(R_v\). We
prove it by descending a class to a global function field and
allowing coefficients induced from a closed subgroup. A valuation
in the resulting test may induce the wrong place of the constant
field. We give a ramification argument to remove it.

\begin{lemma}\label{det:local}
Let \(F/H_v\) be finitely generated of transcendence degree \(d-1\),
\(d\geq2\). If a class of \(T_d(F)\) vanishes in \(T_d(F_w^{\henc})\)
for all nontrivial rank one valuations \(w\) of \(F\) whose
valuation rings contain \(R_v\), then it is zero.
\end{lemma}

\begin{proof}
Write \(F=E H_v\) for a finitely generated extension \(E/K\)
inside \(F\), obtained by taking a finite list of generators.
Then \(d(E)=d\) and \(F/E\) is separable algebraic. Let \(K_i\)
range over the finite subextensions of \(H_v/K\), put \(E_i=E K_i\),
and denote by \(v_i\) the selected place on \(K_i\). These \(E_i\)
are cofinal among the finite intermediate fields of \(F/E\).
Fix compatible separable closures. Shapiro's lemma gives
\begin{equation}\label{det:coind}
 T_d(F)=\varinjlim_i T_d(E_i)
       \simeq T_d\left(E,\varinjlim_i
                         \F_p[G_E/G_{E_i}]\right).
\end{equation}
The transition sends a basis element to the sum over its inverse
images. This is the map giving restriction under Shapiro.

For \(u\in\mathcal V(E)\) the local group on the right of
\eqref{det:coind} is
\[
             \varinjlim_i\bigoplus_{u_i\mid u}T_d((E_i)_{u_i}^{\henc}).
\]
This follows by the orbit decomposition for a decomposition group.
On these orbits the transition is restriction to every higher
branch, by the formula for the basis elements in \eqref{det:coind}.
Every finite-stage branch extends to \(F\).
It injects into the product of \(T_d(F_w^{\henc})\) over prolongations
\(w\) of \(u\). Indeed the henselizations along any one branch have
union \(F_w^{\henc}\), by the universal property and the finite
data in Hensel's lemma. Vanishing on the branch therefore holds
already at a finite level, and then on the whole cylinder of
prolongations agreeing at that level. All prolongations form the
compact inverse limit of the finite sets of branches. Finitely many
such cylinders suffice. Taking a common upper level proves the
injection. By Theorem~\ref{det:main} it remains to remove the \(w\)
for which \(R_v\not\subseteq\cO_w\).

For such a \(w\) choose \(i\) large enough to define the class
and to contain an element of \(R_v\) of negative \(w\)-value in
\(K_i\). Then \(u_i=w|_{E_i}\) restricts to a place \(s\ne v_i\)
of \(K_i\). Set \(B=(E_i)_{u_i}^{\henc}\) and \(A=(K_i)_s^{\henc}\).
There are infinitely many Artin--Schreier characters on \(K_i\)
split at \(v_i\) whose restrictions to the inertia of \(A\)
are linearly independent. For the right sides choose functions
of positive order at \(v_i\) and of distinct negative orders
prime to \(p\) at \(s\), by weak approximation. In a nonzero linear
combination the largest pole order is still prime to \(p\).
There is no root in the maximal unramified extension \(A^{\rm nr}\),
whose value group is \(\Z\) with the normalization at \(s\).

We check that at least one of these characters is ramified over
\(B\). Embed \(A^{\rm nr}\) in \(B^{\rm nr}\) by extension of
residue fields. Every finite
Galois extension \(D/A^{\rm nr}\) inside \(B^{\rm nr}\) is totally
ramified of degree \([\Gamma_D:\Gamma_s]\). Indeed \(A^{\rm nr}\)
is henselian discretely valued with algebraically closed residue
field, so this is the degree formula \cite[Tag 09EB]{Nagata}
with one prolongation and residue degree one. Here \(\Gamma_s\)
is the subgroup generated by the value of a uniformizer at \(s\),
which need not be primitive in \(\Gamma_{u_i}\).

The group \(\Gamma_{u_i}\) is free of finite rank by
Lemma~\ref{eqp:series}. The subgroup
\[
      \Gamma_{u_i}\cap(\Q\cdot\Gamma_s)
                 \ \subset\ \Gamma_{u_i}\otimes\Q
\]
contains \(\Gamma_s\) with finite index. This index bounds
\([D:A^{\rm nr}]\), since \(\Gamma_{B^{\rm nr}}=\Gamma_{u_i}\).
If all the characters became unramified over \(B\), adjoining any
\(r\) of their roots to \(A^{\rm nr}\) would give such a subextension
of degree \(p^r\). Choose a character which remains ramified.

Its roots lie in \(H_v\) by the splitting condition at \(v_i\).
Over \(B\) it gives a cyclic extension \(B'/B\) of degree \(p\)
with trivial separable residue extension. By \eqref{eqp:purecores}
corestriction \(T_d(B')\to T_d(B)\) is an isomorphism. Restriction
is zero because the composite is multiplication by \(p\).
The field \(F_w^{\henc}\) contains \(B'\), so the given class
vanishes there. This proves the missing local vanishings.
\end{proof}

\section{The arithmetic comparison}\label{sec:comparison}

\subsection{A calculation with arbitrary coefficients}
For \(F=K,H_v,L_v\) and any discrete \(\La_m[G_F]\)-module \(B\) put
\[
         U(F,B)=H^1(G_F,\nu_{1,m}(F_s)\otimes_{\La_m}B).
\]
Since \(\nu_{1,m}(F_s)\) is free and \(\operatorname{cd}_p F\leq1\),
this functor is right exact. It commutes with filtered direct limits.
Fix compatible separable closures, so that \(G_{H_v}\) is a
decomposition subgroup \(G_v\) of \(G_K\).

\begin{lemma}\label{lem:reciprocity}
For \(F=H_v,L_v\) there is a natural isomorphism
\begin{equation}\label{localU}
                     U(F,B)\simeq B_{G_F}.
\end{equation}
It commutes with passage from \(H_v\) to \(L_v\).
For \(F=K\) the local restrictions have finite support and
\begin{equation}\label{rightrec}
           U(K,B)\longrightarrow\bigoplus_v B_{G_v}
                    \xrightarrow{\ \sum\ } B_{G_K}\longrightarrow0
\end{equation}
is exact, with the natural quotient on each summand.
\end{lemma}

\begin{proof}
For a transitive permutation module \(\La_m[G_F/J]\) with \(J\)
open, Shapiro's lemma identifies \(U\) with the \(p^m\)-torsion
of the Brauer group of the fixed field of \(J\).
For a henselian discrete valuation field with finite residue
field the invariant is an isomorphism
\(\Br(F)\simeq\Q/\Z\), including the \(p\)-part
\cite[Lemma 1.4(3)]{Kato},
\cite[\S1.4.3, Theorem 3.6.2 and Corollary 3.6.3]{CTS}.
Its normalization is given by the
unramified character cupped with a uniformizer. Restriction
multiplies the invariant by the degree, and corestriction preserves
it. The second rule also follows from the first by divisibility
of the full Brauer group and the formula for corestriction after
restriction. For the henselizations here, completion preserves the
residue field and a uniformizer. The correspondence of finite
separable extensions under completion follows from Krasner's
lemma and henselianity.

The projection of a transitive set induces corestriction, and
sending each basis element to the sum of the elements over it
induces restriction. These two operations have exactly the same
effects on coinvariants. They generate the homomorphisms between
permutation modules additively over \(\La_m\). Indeed the image of
one basis element is a sum of orbit sums for its stabilizer, and
each orbit sum is obtained by using the intersection of two
stabilizers. This proves naturality on permutation modules, including
direct sums. For arbitrary \(B\) use the functorial presentation
\[
        \La_m[J_B]\longrightarrow\La_m[B]\longrightarrow B
           \longrightarrow0,\qquad J_B=\ker(\La_m[B]\to B),
\]
where the brackets denote free modules on the underlying sets.
Right exactness proves \eqref{localU} and its compatibility with
completion.

For a transitive permutation module over \(K\), \eqref{rightrec}
is the Brauer reciprocity sequence of the corresponding finite
separable extension of \(K\), restricted to \(p^m\)-torsion.
The same holds for a direct sum of such modules. Any element of
\(U(K,B)\) lifts to \(U(K,\La_m[B])\), giving finite support and
the vanishing of the composite. Lift a tuple of total sum zero
to the local terms for \(\La_m[B]\). Its sum comes from
\((J_B)_{G_K}\). At a single place use the surjection
\((J_B)_{G_v}\to(J_B)_{G_K}\) to subtract a correction.
The corrected tuple lifts globally for the permutation module.
Mapping the lift to \(B\) proves exactness.
\end{proof}

\begin{theorem}\label{thm:comparison}
For finite type schemes over \(F=H_v\) or \(L_v\) there is a
natural isomorphism of complexes
\begin{equation}\label{localD}
                  \KC^{(1)}_\bullet(X;m)\simeq D^F_\bullet(X;m).
\end{equation}
For every finite type \(K\)-scheme \(X\) there is a short exact
sequence of complexes
\begin{equation}\label{globalD}
 0\longrightarrow\KC^{(1)}_\bullet(X;m)\xrightarrow{f_m}
      \bigoplus_v\KC^{(1)}_\bullet(X_{H_v};m)
        \longrightarrow D^K_\bullet(X;m)\longrightarrow0
\end{equation}
given by restriction and the sum of the natural maps to geometric
coinvariants. In particular \(f_m\) takes values in the direct sum.
The comparisons commute with proper pushforwards.
\end{theorem}
\begin{proof}
All three base fields have \(p\)-rank one. For a point field \(E\)
of relative transcendence degree \(i\), formula \eqref{relativeH}
reads \(T_{i+1,m}(E)=U(F,W_m(E/F))\). Summing gives
\begin{equation}\label{complexU}
  \KC^{(1)}_\bullet(X;m)\simeq
    H^1\!\left(G_F,\nu_{1,m}(F_s)\otimes_{\La_m}
                                M_\bullet(X_{\bar F};m)\right),
\end{equation}
where \(H^1\) is taken term by term. Continuous cohomology commutes
with these direct sums. Lemma~\ref{lem:functor} identifies the
pointwise differential with the one induced by the geometric
Milnor complex. This also gives finite support of each boundary,
the relation \(\partial^2=0\) and proper functoriality over these
imperfect base fields. When \(F=K\), the sum of
the corresponding groups on \(E\otimes_K H_v\) is
\(U(H_v,W_m(E/K))\). In this tensor product there are only finitely
many field factors, since \(H_v/K\) is separable algebraic and the
number of separable constants is finite. All points after this
base change arise in this way, with dimensions preserved.
Apply Lemma~\ref{lem:reciprocity} to the module \(W_m\) and sum
over the points. Lemma~\ref{lem:functor} identifies the differentials
and the proper pushforwards. In degree zero the arrow from a local
summand in \eqref{globalD} to the corresponding orbit of geometric
points is the local invariant. For a purely inseparable closed
point extension this follows also by transferring to its separable
subextension. Corestriction preserves the invariant there by the
norm-residue formula.

This proves exactness at the last two terms of \eqref{globalD}.
For injectivity apply Corollary~\ref{det:global} to each point field.
\end{proof}

\begin{remark}\label{rem:layers}
The point groups of \(D^K\) satisfy the
short exact coefficient sequences of the form \eqref{layers}.
Apply the snake lemma to the first two terms using the injectivity
at the quotient level. On the tensor product in \eqref{tensor}
one lifts both entries and multiplies by the indicated power of
\(p\) once. This convention agrees with the invariant on permutation
modules by the inclusions of Brauer groups and hence on all modules
by the presentation in Lemma~\ref{lem:reciprocity}.
Indeed take the free module on the elements of the module at
level \(a'+b'\), map onto that module and reduce this presentation
at the two smaller levels. This works for the geometric symbol
modules since the reductions are their coefficient quotients.
The permutation basis is then the same at all three levels.
No left exactness of coinvariants is required.
\end{remark}

\section{Passage to the completion}\label{sec:completion}

\begin{theorem}\label{thm:complete}
Let \(H=H_v\) and \(L=L_v\). For every finite type \(H\)-scheme \(X\)
the natural map
\begin{equation}\label{rigidity}
        \KC^{(1)}_\bullet(X;m)\longrightarrow
        \KC^{(1)}_\bullet(X_L;m)
\end{equation}
is termwise injective and a quasi-isomorphism.
\end{theorem}

The argument has two parts. The first identifies the map with
extension of algebraically closed constants in \eqref{localD}.
The second uses only Milnor symbols and a reduced modulus on a
parameter curve. In Jannsen's general rigidity theorem the modulus
may be nonreduced, and the completion example assumes invertibility
of the coefficient integer \cite[Definition 0.1, Examples 0.2(iii)
and Proposition 1.3]{JR}.

\subsection{Compatibility of the comparison with restriction}

The fields \(H,L\) have the same absolute Galois group under
restriction and a common \(p\)-basis consisting of a uniformizer.
In particular \(L/H\) is regular. Indeed separability follows from
the common \(p\)-basis and \(H\) is relatively separably closed in
\(L\) by henselianity. With compatible choices,
\(\bL=L\overline H\). The assertion for separable closures follows
from the Galois group isomorphism and the remaining assertion
from \(L^{1/p^j}=LH^{1/p^j}\).

For each point field \(P/H\) its extension is the fraction field
\(P_L\) of \(P\otimes_H L\). The generic point occurs with
multiplicity one. The fields \(H P^{p^j}\) extend to \(L P_L^{p^j}\),
and restriction commutes with the pure norms in
\eqref{definitionPhi}. In fact the tensor products for those
finite extensions are fields after passing to the generic point
of the base change, and their degrees are unchanged by regularity.
The powered symbols in that formula restrict to the same powered
symbols. These statements apply factor by factor over the two
separable closures as well. Together with \eqref{localU} they
identify \eqref{rigidity} with
\[
        M_\bullet(X_{\overline H};m)_{G_H}\longrightarrow
        M_\bullet(X_{\bL};m)_{G_L}.
\]
In particular this description proves compatibility with the
differential even though completion can add points.
Replacing \(H,L\) by their perfections changes neither complex
in this last display. The perfections are henselian and the
smaller one is dense in the larger one, by taking roots of
approximations at each fixed level. Theorem~\ref{thm:complete}
therefore follows from the next proposition.

\begin{proposition}\label{prop:rigid}
Let \(E\subset P\) be perfect henselian valued fields of
characteristic \(p\), with compatible nontrivial valuations of
rank one. Suppose \(E\) is dense in \(P\) and
\(G_P\to G_E\) is an isomorphism. For a finite type \(E\)-scheme
\(X\) the map \(D^E_\bullet(X;m)\to D^P_\bullet(X_P;m)\) is
termwise injective and induces an isomorphism on homology.
\end{proposition}

\begin{proof}
Write \(G=G_P=G_E\). Every intermediate field \(F\) relatively
algebraically closed in \(P\) is perfect, henselian and dense in
\(P\). Indeed a \(p\)-th root and a simple Hensel lift in \(P\)
are algebraic over \(F\). Since \(P/F\) is regular, \(G_P\to G_F\)
is surjective, and the composite to \(G_E\) is an isomorphism.
Thus both maps are isomorphisms, and we may take \(\bF=F\bE\)
and \(\overline P=P\bE\).

\smallskip
\noindent\emph{A divisor with reduced modulus.}
Let \(S/F\) be a smooth projective geometrically integral curve,
\(B\) a finite reduced closed subscheme, and \(y\in S(P)\) a point
mapping to the generic point of \(S\). We may enlarge \(B\) to be
nonempty. There exist \(x\in (S-B)(F)\), a divisor \(Z\) on
\(S_P\) disjoint from \(B_P\), and \(f\in P(S)^\times\) such that
\begin{equation}\label{divisor}
   \operatorname{div}(f)=[y]-[x_P]-p^m Z,\qquad f|_{B_P}=1 .
\end{equation}
In fact \(F\)-points approximate \(y\) arbitrarily closely.
Use an \'etale coordinate near \(y\), approximate the coordinate
and the finitely many coordinates of the chosen simple root by
elements of \(F\), and apply Hensel's lemma with nonzero Jacobian.
The generalized Jacobian \(J_B\) is semiabelian. Its torus is
\((\operatorname{Res}_{B/F}\mathbf G_m)/\mathbf G_m\), since \(B\)
is finite \'etale. Multiplication by \(p^m\) is an isogeny.
Factoring out the connected component of its kernel gives first
a finite radicial surjection, surjective on \(P\)-points by
perfection, and then an \'etale isogeny, open on \(P\)-points by
henselianity. Hence \(p^m J_B(P)\) is open. For \(x\) close enough
to \(y\), the class of \([y]-[x_P]\) belongs to this subgroup.
Using the description of \(J_B(P)\) by divisors with modulus
\cite[\S1, (1.2.1)--(1.2.3)]{JR} gives \eqref{divisor}.
Here there is a rational point off the modulus, and the
trivialization on \(B_P\) of a line bundle may be extended to
a generator over the semilocal ring at \(B_P\). Thus the divisor
representatives can indeed be taken disjoint from \(B_P\).

\smallskip
\noindent\emph{Specialization of chains.}
Write \(M_i\) with the fixed coefficients \(\La_m\).
For \(\gamma\in M_i(X_{\bar F(S)})\) let
\(\widetilde\gamma\) be the chain on \(X_{\bF}\times S_{\bF}\)
formed by taking closures with the same Milnor coefficients.
The supports now have dimension \(i+1\), with symbols of degree
\(i\). Here \(\bF(S)\) is the function field of \(S_{\bF}\).
For \(c\in S(F)\) and a uniformizer \(\pi_c\in F(S)\), put
\begin{equation}\label{specialization}
             s_c\gamma=\partial_c
                    \big(\widetilde\gamma\cdot\{\pi_c\}\big),
\end{equation}
where \(\partial_c\) takes the part of the boundary on the fibre
at \(c\). This is a \(G\)-equivariant chain map and is the identity
on constant chains. Indeed the horizontal boundary of the product
is \(-\widetilde{\partial\gamma}\cdot\{\pi_c\}\) by the unit rule
with our last-slot convention. Taking the part over \(c\) of the
second boundary gives \(\partial s_c=s_c\partial\). These operations
commute with extension of the algebraically closed constants
by the flat pullback and proper pushforward formulas
\cite[Proposition 4.4, Lemma 4.5 and Proposition 4.6]{Rost}. For a finitely generated
field extension one applies flat pullback along the projection
from a product with an integral model of the extension and then
restricts to its generic fibre. The dimension shifts cancel.
Arbitrary field extensions follow by passage to the limit as
in the finite descent argument below.

Specialization can depend on the uniformizer. Replacing it by
a unit times itself changes the result by the negative of the
vertical boundary multiplied on the right by the residue symbol
of that unit, by the last-slot rule. Thus the choice is immaterial
where this vertical boundary vanishes. After extension to
\(\overline P\), specialization at \(y\) with any parameter there equals
the flat restriction for the embedding \(\bF(S)\hookrightarrow
\overline P\) given by \(y\). To verify the multiplicities, all
nonzero symbol entries are units at the generic points of this
fibre, since \(y\) lies over the generic point, also over \(\bF\).
Their residues are the restricted symbols. At each such point
the sum of the orders of the parameter on the normalization branches
times the residue degrees is the length of the local ring of the
fibre. This follows by multiplication by the parameter on the
one-dimensional local domain and its finite normalization. On
their finite length quotient the kernel and cokernel of that
multiplication have equal length. This accounts for inseparable
generic fibres in flat pullback.

\smallskip
\noindent\emph{Why reduced modulus suffices.}
Suppose that \(\gamma\) represents a cycle modulo coinvariants,
so that for a finite set of chains \(b_j\) we have
\begin{equation}\label{cyclemod}
             \partial\gamma=\sum_j(g_j-1)b_j,\qquad g_j\in G .
\end{equation}
Let \(B\) contain the images in \(S\) of the vertical support
of \(\partial\widetilde\gamma\). These form a finite set of closed
points. After extension of the algebraically closed constants,
horizontal components still dominate the curve and all vertical
boundary terms are still over \(B\). Take the boundary
of \(\widetilde\gamma_{\overline P}\cdot\{f\}\) with \(f\) as in
\eqref{divisor}, and push it down along the proper projection to
\(X_{\overline P}\). The result is a boundary. Its horizontal
part is zero in coinvariants by \eqref{cyclemod}, since \(f\) is
\(G\)-invariant. Over \(B\) the unit rule gives a factor \(\{1\}\).
Elsewhere write \(f=\pi_c^{n_c}u\) at a geometric point \(c\)
of the curve. The unit term is zero because the original vertical
boundary vanishes there. The remaining contribution is
\(n_c s_c\gamma_{\overline P}\). Formula \eqref{divisor} leaves only
the terms at \(y\) and \(x_P\), with opposite signs. We obtain
\begin{equation}\label{lower}
        [\gamma|_{\overline P}]=[(s_x\gamma)|_{\overline P}]
                   \quad\text{in }H_i(D^P_\bullet(X_P;m)).
\end{equation}
The calculation uses a value of \(f\) on the reduced boundary,
with no conditions on derivatives.

\smallskip
\noindent\emph{Descent of finite data.}
As \(A\) runs through the subfields of \(P\) finitely generated
over \(E\), we have
\[
             M_\bullet(X_{\overline P})=
                 \varinjlim_A M_\bullet(X_{A\bE})
\]
equivariantly, where the group acts on \(\bE\) and fixes \(A\).
The transition maps are the flat restrictions on cycles with
coefficients. For this continuity assertion one descends equations
of the supports, the entries of the symbols and their finitely
many relations. To test equality of two chains one may first
descend the final reduced irreducible components and their
generic lengths. A finite filtration at each generic point
computing the length descends after shrinking around that point
and enlarging \(A\). The descended reduced components are
geometrically integral, as is checked over \(\overline P\).
This proves the equality also when a support at an earlier stage
splits or becomes nonreduced. Boundaries commute with restriction
by the same flat pullback rule.

Descend a chain and a relation \eqref{cyclemod} to one such \(A\).
If \(\trdeg_E A=r>0\), let \(F\) be the relative algebraic closure
in \(P\) of the field generated by the first \(r-1\) members of
a transcendence basis. The compositum \(FA\) is a regular function
field in one variable over \(F\), so \(FA=F(S)\) as above.
Its inclusion in \(P\) gives the point \(y\). Formula \eqref{lower}
represents the class by a chain over \(\bF\). The latter and its
cycle relation now descend to data of transcendence degree at
most \(r-1\). Repetition proves surjectivity since \(E\) is
relatively algebraically closed in \(P\).

For injectivity, descend an equality
\[
       \xi|_{\overline P}=\partial b+\sum_j(g_j-1)c_j
\]
for a constant cycle \(\xi\). At each curve step choose any of
the approximating \(F\)-points \(x\) and apply \(s_x\) to this
equality over \(\bF(S)\). The left side stays constant and the
right side keeps the displayed form. The same descent reduces
to \(E\). Taking \(b=0\) throughout works for an arbitrary
constant chain \(\xi\) and proves termwise injectivity.
\end{proof}

\begin{corollary}\label{cor:completion}
For every finite type \(K\)-scheme \(X\), the map of cones obtained
by replacing all \(H_v\) by \(L_v\) is a quasi-isomorphism.
The completed restriction has finite support and is termwise
injective. The completed cokernel is quasi-isomorphic to \(D^K_\bullet(X;m)\).
\end{corollary}
\begin{proof}
Take the direct sum of \eqref{rigidity} and the identity on the
global complex. Finite support comes from the factorization
through \eqref{globalD}. The assertion on cokernels follows from
the short exact sequences of complexes. Completion can introduce
new point summands, so the last assertion is made in the derived
category.
\end{proof}

\section{Alterations with prescribed split fibres}\label{alt:section}

A Frobenius element acts on the sheets of a finite \'etale cover
above a closed point. Its order is the least common multiple of the
residue degrees. In the norm argument below we will need this order to
be prime to \(p\) at several points at once. The degree of the cover
itself may be divisible by \(p\).

\begin{theorem}\label{alt:pointed}
Let \(X\) be an integral projective variety over a finite field \(k\)
of characteristic \(p\), let \(Z\subsetneq X\) be closed, and let
\(S\) be a finite set of closed points in the smooth locus of
\(X\) outside \(Z\). There exists a dominant generically finite
separable morphism \(h:X'\to X\) from a smooth integral projective
variety such that
\begin{enumerate}
\item \(h^{-1}(Z)_{\red}\) is a strict normal crossings divisor,
possibly empty,
\item \(h\) is finite \'etale over an open neighbourhood of \(S\),
\item for every \(s\in S\) and \emph{every} \(s'\in h^{-1}(s)\),
\(p\nmid[\kk(s'):\kk(s)]\).
\end{enumerate}
\end{theorem}

We use the construction of a good curve through the prescribed points
as in the refined alteration theorem of Bhatt and Snowden
\cite[Theorems 1.1 and 2.6]{alt:BS}. To control the residue fields,
we retain the maps of the curves into \(X\) when compactifying the
family. This gives a point with trivial automorphism group on the
parameter stack. We will cut out a scheme over the stack by prescribing
all the solutions of a system of equations over this point.

\subsection{A projective multisection of a stack}

\begin{lemma}\label{alt:stack}
Let \(k\) be a perfect field of positive characteristic and
\(\YY\) a proper integral algebraic stack of finite type over \(k\)
with finite diagonal. Suppose there is a map to a projective scheme
with only finitely many geometric isomorphism classes in each
geometric fibre. Suppose also that a vector bundle \(E\) on \(\YY\)
is faithful on the automorphism group scheme at every geometric point.
Let \(U\subset\YY\) be a nonempty smooth scheme open and let \(B\)
be a finite set of closed points in \(U\).

There exists a normal integral projective scheme \(T\) with a dominant
generically finite separable map to \(\YY\), finite \'etale over a
neighbourhood of \(B\). If \(k\) is infinite the map can be chosen
so that every fibre over \(b\in B\) is split over \(\kk(b)\).
\end{lemma}

\begin{proof}
We may add a closed point to \(B\) if it is empty. Write
\(b_0=\dim\YY\) and \(h=\operatorname{rank}E\), taking \(h>0\)
by adding a trivial summand if necessary. Choose \(m\) with
\(m>b_0\) and \(m-h+1>b_0\). Form the bundle of lines
\[
 \mathcal P=\PP(E^{\oplus m}\oplus\cO^{\oplus m}),
 \qquad R=m(h+1)-1 .
\]
In each fibre exclude the locus where the last \(m\) coordinates are
all zero and the locus where the first \(m\) vectors fail to span the
fibre of \(E\). Their union \(D\) is closed. The two loci have
codimensions \(m\) and \(m-h+1\), respectively. An automorphism
preserving a line in the complement acts on it by the identity,
as one of the last coordinates is a unit locally. It therefore fixes
a spanning set in \(E\). This argument works over every test algebra
over the geometric point, so the stabilizer group scheme is trivial.
Since the inertia is finite and has its identity section, triviality
on the geometric fibres implies triviality by Nakayama's lemma.
Thus \(\mathcal P-D\) is an algebraic space.

Let \(P\) denote the coarse space of \(\mathcal P\), and write
\(\widetilde P\) for its normalization. The Keel--Mori theorem
\cite[Theorem 1.1]{alt:Conrad} gives a separated algebraic space
of finite type. The coarse map is proper and quasi-finite, induces
a homeomorphism on the underlying topological spaces, and commutes
with flat base change, in particular with open restriction.
It follows that \(P\) is proper
and integral, the open corresponding to \(\mathcal P-D\) is that
space itself, and over \(U\) we have the original projective bundle,
which is normal. Normalization is finite. If \(D'\) is the inverse
image in \(\widetilde P\) of the image of \(D\), then
\begin{equation}\label{alt:bad}
 \dim\widetilde P=b_0+R,\qquad \dim D'<R .
\end{equation}
One can compute the dimensions after the finite cover used next.

We give the projectivity argument since the inertia can be nonreduced.
By \cite[Theorem B]{alt:Rydh} there is a finite surjective map from
a scheme to \(\YY\). Take the normalization \(Y_1\) of a reduced
irreducible component dominating \(\YY\). Its composite map to the
projective scheme in the hypothesis is proper with finite geometric
fibres, hence finite. Indeed each of the finitely many geometric
objects has only finitely many lifts even with an identification of
its image specified. Thus \(Y_1\) is projective. The projective bundle
\(P_1\) over \(Y_1\) obtained from \(\mathcal P\) is normal and
projective. The map \(P_1\to P\) is proper with finite geometric
fibres by the same argument and the defining property of a coarse
space on geometric points. It is surjective and induces a finite
surjection \(P_1\to\widetilde P\). On \(P_1\) the two excluded
loci are the relative linear and determinantal loci of the stated
codimensions. Finite surjections preserve their dimensions, proving
\eqref{alt:bad}. The degree and the separability of this auxiliary
cover play no role in the multisection.

Here is the descent of projectivity in this situation. For a normal
proper integral space \(V\) with a finite surjection from a normal
integral projective scheme \(V_1\), normalize \(V\) in the maximal
separable subextension of \(k(V_1)/k(V)\), obtaining \(V_2\).
For a sufficiently large power \(q\) of \(p\) the relative Frobenius
of \(V_1\) factors through \(V_2\). On \'etale affine charts the
\(q\)-th power carries the larger integral closure into the smaller
one, since it does so on their total rings of fractions. These maps
agree on overlaps. The resulting \(V_2\to V_1^{(q)}\) is proper and
quasi-finite, since \(V_1\to V_2\) is surjective and the composite
is finite. It follows that \(V_2\) is a projective scheme. Normalize
\(V\) in a Galois closure of \(k(V_2)/k(V)\), with group \(G\).
This normalization \(V_3\) is finite over \(V_2\), hence projective.
It has a projective scheme quotient \(Q=V_3/G\). Indeed, tensor the
translates of an ample line bundle and take the invariant section
ring. Invariant sections nonvanishing on a given closed orbit are
obtained by multiplying the translates of a section nonvanishing
there, and the corresponding affine quotients give the projective
quotient. To identify \(Q\) with \(V\), take the reduced image
of \(V_3\) in \(Q\times V\). Both projections of this image are proper
and quasi-finite, since both maps from \(V_3\) are finite.
Its function field lies in \(k(V_3)^G=k(V)=k(Q)\), as both maps
are invariant. Thus the projections are finite birational maps to
normal spaces, hence isomorphisms. This proves projectivity of
\(\widetilde P\).

Over each \(b\in B\) the fibre \(F_b\) of the bundle over \(U\)
is a closed subscheme \(\PP^R_{\kk(b)}\) of \(\widetilde P\).
Put \(F=\coprod_b F_b\). A high power \(L\) of a very ample line
bundle has surjective restriction of global sections to \(F\)
and \(\mathcal I_F L\) is generated by its global sections. Write
\(L|_{F_b}=\cO(d_b)\), where \(d_b>0\).
First suppose \(k\) infinite. On each \(F_b\) prescribe \(R\)
equations of degree \(d_b\), in suitable coordinates, of the form
\[
       \prod_{j=1}^{d_b}(x_i-c_{ij}x_0)=0
                    \qquad (1\le i\le R),
\]
with \(c_{ij}\in\kk(b)\) distinct for each fixed \(i\). There are
\(d_b^R\) distinct rational solutions over \(\kk(b)\), all in
\(x_0\ne0\), with invertible relative Jacobian. A general linear
change of coordinates moves all of them off \(D'\cap F_b\), since
this is a proper closed subset and \(\kk(b)\) is infinite.

Lift these sections and vary the lifts independently by sections of
\(\mathcal I_F L\). Each point of \(D'-F\) over an algebraic closure
imposes one independent linear condition on each lift. By
\eqref{alt:bad} the incidence of common zeros there has dimension
strictly less than the parameter space. Thus general lifts have
intersection disjoint from \(D'\). Over a finite field make the same
choices over an algebraic closure on the finitely many geometric
fibres. The sections and intersection then descend to a finite
extension of \(k\). In this case regard the intersection over that
extension as a projective scheme over \(k\), using separability of
the extension.

The intersection maps to \(\YY\) by the open of the coarse space
identified above, composed with normalization and projection. The
map is proper since its source is proper and \(\YY\) is separated.
At every point over \(B\) it is \'etale by the relative Jacobian
criterion in the bundle over \(U\). Properness now gives an open
neighbourhood of \(B\) over which the entire inverse image is finite
\'etale. A reduced irreducible component through one of these points
dominates \(\YY\), since its image contains an open subset and is
closed. Over the indicated neighbourhood in \(U\) it is an open
and closed part of a regular finite \'etale scheme. This part is
nonempty, so it surjects onto the entire neighbourhood, which is
integral. Normalizing this component preserves the assertion over
\(B\), including splitting when \(k\) is infinite.
\end{proof}

\subsection{The family of curves}

\begin{lemma}\label{alt:curves}
Let \(k\) be an infinite perfect field, \(X\) a normal geometrically
integral projective \(k\)-variety of dimension \(d\ge2\), and \(Z\)
empty or the support of an effective Cartier divisor. Let \(S\) be
a finite set of smooth closed points outside \(Z\). There are sections
\(s_0,\ldots,s_{d-1}\) of one very ample bundle on \(X\), with \(s_0\)
nonzero at \(S\), for which the following holds. On an open
neighbourhood \(U\) of \(y=[1:0:\cdots:0]\) in \(Y=\PP^{d-1}_k\),
with coordinates \(u_i\) in the first chart, the equations
\[
                  s_i=u_i s_0\qquad(1\le i<d)
\]
define a smooth projective family of geometrically integral curves
in \(X\times U\). Its fibre at \(y\) contains \(S\), and
\(Z_{\red}\) cuts out a finite \'etale divisor on the family over
\(U\). The family is birational to \(X\) by projection and is the
graph of \([s_0:\cdots:s_{d-1}]\) wherever \(s_0\ne0\) and this
map takes values in \(U\).
\end{lemma}

\begin{proof}
Use a sufficiently high power of a very ample bundle. Sections
vanishing on the reduced union \(S\) give an immersion off \(S\)
and prescribe arbitrary linear parts at \(S\). The latter assertion
follows from Serre vanishing for the square of the ideal of \(S\).
Since \(k\) is perfect, the geometric points above \(S\) are distinct.
Choose \(d-1\) general such sections \(s_1,\ldots,s_{d-1}\).
Off \(S\) use Bertini for smoothness on the smooth locus and for
geometric irreducibility, successively on the reduced intersections
of dimension at least two
\cite[Tags 0FD4 and 0G4C]{Nagata}. The same smoothness
argument on the smooth part of \(Z_{\red}\) gives transverse
intersection there. The singular locus of \(X\) and the singular
locus of \(Z_{\red}\) each have dimension at most \(d-2\), so the
last intersection misses both by the dimension bound for a general
linear slice. At the prescribed points the linear parts of the
\(d-1\) sections can simultaneously be taken independent. These
requirements hold on nonempty opens of the parameter spaces,
so the sections can be chosen over \(k\). Every component of the
intersection has dimension at least one, hence meets the complement
of \(S\). The resulting curve is smooth and geometrically integral.

Choose \(s_0\) nonzero at \(S\) and the boundary points of this curve
and not identically zero on it. Along the fibre over \(y\) the
relative equations have independent differentials. On \(Z_{\red}\)
the corresponding Jacobian has full rank as well. By properness,
after shrinking about \(y\) we have a smooth family of curves and a
finite \'etale boundary. Geometric connectedness persists after
shrinking, hence so does geometric integrality. The graph description
follows by solving the displayed equations. It is dense since the
total space is integral and the graph is nonempty.
\end{proof}

\begin{lemma}\label{alt:moduli}
Let \(Y\) be integral projective over \(k\), and \(U\subset Y\)
a nonempty smooth open. Suppose a smooth family of geometrically
integral projective curves over \(U\) is given with a closed immersion
into \(X\times U\) for some projective \(X/k\), and with an unordered
finite \'etale divisor of markings. There is a proper integral stack
\(\YY\) over \(Y\), equal to \(U\) over \(U\), satisfying the
hypotheses of Lemma~\ref{alt:stack} on the diagonal, the map to a
projective scheme and the vector bundle. Over \(\YY\) the marked
family extends to a projective family of nodal curves with a map to
\(X\) and unordered markings in the smooth locus.
\end{lemma}

\begin{proof}
Fix a very ample bundle on \(X\), the genus, the degree of the maps
and the number \(n\) of markings. Let \(\mathcal M\) be the stack of
stable maps to \(X\) with these data, modulo permutation of the
ordered markings by \(\mathfrak S_n\). The maps in the given family
are stable since they are closed immersions. The ordered stack is
proper with finite stabilizers by
\cite[Theorem 2.8 and \S\S2.3, 2.5]{alt:AO}. In particular its
diagonal is proper and quasi-finite, hence finite. The quotient
stack by the finite group again has finite diagonal and is proper.

Let \(\mathcal Z\) be the reduced closure of the graph of \(U\to\mathcal M\) in
\(Y\times\mathcal M\). Over \(U\) the graph is already a closed
immersion. Indeed it is finite by base change of the diagonal, and
a monomorphism since a closed immersion of a curve into \(X\)
admits only the identity automorphism over \(X\), even after
arbitrary base change. Distinct markings rule out any residual
permutation fixing this map and the ordered sections.

Let \(Z\) be the coarse algebraic space of \(\mathcal Z\).
The morphism \(Z\to Y\) is proper and an isomorphism over \(U\)
by \cite[Theorem 1.1]{alt:Conrad} and open restriction. By
\cite[Tag 087G]{Nagata} there is a blowup \(Y'\to Y\), an
isomorphism over \(U\), factoring through \(Z\).
Take for \(\YY\) the reduced closure of \(U\) in
\(\mathcal Z\times_Z Y'\). This stack is proper and integral,
has finite diagonal and restricts to \(U\) over \(U\). Its map to
the projective scheme \(Y'\) has at most one isomorphism class in
each geometric fibre by the geometric point property of the
original coarse map. This uses neither preservation of coarse
spaces by a nonflat base change nor projectivity of a moduli space
of stable maps.

For the bundle assertion, let \(\pi:\mathcal C\to\mathcal M\)
be the universal curve, \(D\) the sum of the markings and \(f\)
the universal map. The line bundle
\[
               \omega_\pi(D)\otimes f^*\cO_X(3)
\]
has positive degree on each geometric component. This follows from
stability on contracted components and from the bound \(-2\) for
the degree of the dualizing bundle on any component on which the
map has positive degree. The bundle is relatively ample. For one
sufficiently high power, the direct image is locally free, commutes
with base change and gives a relative closed immersion by the
complete linear system. These assertions can be checked on a
quasi-compact smooth atlas by relative Serre vanishing and base
change. The construction descends under permutations of the markings.
On any test algebra over a geometric point, an automorphism acting
trivially on this direct image fixes the embedded curve pointwise.
It must also fix every marking. This proves faithfulness as a
statement about group schemes, including infinitesimal stabilizers.
Pull back to \(\YY\) to obtain the required bundle and family.
The map to \(\mathcal M\) is representable, being the composite
of a closed immersion, a base change of a morphism of algebraic
spaces, and the graph closure followed by projection. Faithfulness
therefore survives the pullback.
\end{proof}

\begin{lemma}\label{alt:toroidal}
Let \(B\) be smooth and integral over a perfect field, and
\(\Delta\subset B\) a strict normal crossings divisor, possibly empty.
Let \(C\to B\) be a projective flat family of nodal curves with smooth
geometrically integral generic fibre, smooth off \(\Delta\), with
disjoint unordered markings finite \'etale over \(B\) in the smooth
locus. Write \(D\) for the union of the markings and the reduced
inverse image of \(\Delta\). There is a projective birational
modification of \(C\), an isomorphism off \(D\), with smooth source
and strict normal crossings reduced inverse image of \(D\).
The construction is functorial for isomorphisms of the pair, in
particular for finite group actions preserving the pair, including
semilinear actions.
\end{lemma}

\begin{proof}
The total space is integral by flatness and integrality of its generic
fibre. Use the divisorial log structure of \(D\) on the \'etale site.
At smooth points of the family we have the boundary coordinates on
the base and, at a marking, a further relative coordinate. At a
node the \'etale local equation is \(uv=a\) with \(a\) on the base
\cite[Tag 0H8M]{Nagata}. After shrinking, the locus \(a=0\)
is supported on the pullback of \(\Delta\). Indeed the locus \(u=v=0\)
in the local model lies under nodes on an open neighbourhood of the
given point in \(V(a)\), by openness of the \'etale chart. In the
regular local base ring, unique factorization gives
\(a=\epsilon\prod_{j=1}^r t_j^{n_j}\) with \(\epsilon\) a unit and
\(t_j\) the boundary parameters. Absorb the unit into \(u\).
The resulting pair is \'etale locally smooth over the toric pair
whose monoid in \(\Z^r\oplus\Z\) is generated by
\[
          (e_j,0),\quad (0,1),\quad ((n_1,\ldots,n_r),-1).
\]
Indeed the remaining base coordinates are smooth parameters, and
inverting all \(t_j\) makes both \(u\) and \(v\) units. This monoid
is saturated. A vector \((c,b)\) belongs to it exactly when
\(c_j\ge\max(0,-b)n_j\) for all \(j\). Thus the log scheme is
fine, saturated and log regular. The local description also allows
monodromy interchanging the branches of a node.

Apply the saturated log blowups of
\cite[Theorem 3.4.9, Lemma 3.4.6 and \S4.1.1]{alt:IT}.
They give a regular scheme with a normal crossings boundary, by
normalized blowups along ideals supported on the boundary. They
are projective since normalization is finite here. To make the
crossings strict, blow up the deepest stratum of the strict transform
of the original normal crossings boundary, repeating in decreasing
order of depth as in \cite[\S\S4.1.6--4.1.8]{alt:IT}. In local
coordinates these are the deepest remaining coordinate intersections.
The centre at each stage is regular and meets the previous
exceptional divisors transversely. The depth of the strict transform
drops by one, and the accumulated exceptional boundary is strict
normal crossings. Both procedures are intrinsic under isomorphisms
of the pair. In particular all actions asserted in the statement
lift to the tower. Regularity over a perfect field gives smoothness.
\end{proof}

\subsection{Splitting a prescribed fibre and descent of constants}

\begin{proposition}\label{alt:infinite}
Over an infinite perfect field of characteristic \(p>0\), for
geometrically integral \(X\) as in Theorem~\ref{alt:pointed}, one
can take \(X'\) geometrically integral and achieve
\[
             X'_s\simeq\coprod_{j=1}^{\deg h}\Spec\kk(s)
                                      \qquad (s\in S).
\]
\end{proposition}

\begin{proof}
Induct on \(d=\dim X\). In dimension zero use the identity and
in dimension one the normalization. In higher dimension first blow
up the ideal of \(Z\) and normalize, retaining the support of the
pulled back ideal as boundary. These operations are isomorphisms at
the prescribed smooth points. The new variety is normal, projective
and geometrically integral, since it is birational to the old one
over a perfect field. Keep the same notation for it.

Apply Lemmas~\ref{alt:curves} and~\ref{alt:moduli}, marking the
intersection with \(Z_{\red}\). Apply Lemma~\ref{alt:stack} to the
resulting \(\YY\) with the single rational point \(y\) of \(U\).
We obtain a normal integral projective \(Y_1\) mapping to \(\YY\)
such that \(g:Y_1\to Y\) is generically finite separable and finite
\'etale with split fibre over \(y\). Here we used that the entire
inverse image of \(U\) in \(\YY\) is \(U\). The scheme \(Y_1\)
is geometrically integral. Indeed any algebraic constant of \(k(Y_1)\)
is regular at a rational point above \(y\) by normality, giving an
embedding of the constant field in \(k\). Now use perfectness of \(k\).

Apply induction to \(Y_1\) with boundary \(Y_1-g^{-1}(U)\) and
prescribed points \(g^{-1}(y)\). We get a smooth projective
geometrically integral \(Y_2\) with strict normal crossings boundary
\(\Delta=(Y_2\times_Y(Y-U))_{\red}\), and \(Y_2\to Y\) is again
finite \'etale and split above \(y\). Pull the family of stable maps
back to \(Y_2\). Its total space \(C_2\) is projective and geometrically
integral by flatness and geometric integrality of the generic fibre.
Apply Lemma~\ref{alt:toroidal} with the pulled back markings and
\(\Delta\). The resulting smooth projective variety \(X'\) maps
to \(X\) and to \(Y\). Over \(U\) the marked family is precisely
the original one after base change. Thus the inverse image of \(Z\)
is supported on the transformed boundary. Since the ideal was made
invertible at the outset and the map is dominant, its support on
\(X'\) is a union of boundary components, as required.

To verify dominance and the fibre assertion, the original family
over \(U\) is birational to \(X\) and has geometrically integral
generic fibre over \(Y\). Its base change to \(Y_2\) therefore gives
a generically finite separable extension of \(k(X)\). The map
\(X'\to X\times Y\) factors through the closure of the graph of
\([s_0:\cdots:s_{d-1}]\), since it does so at the generic point.
In particular every point above \(s\in S\) lies over \(y\), as
\(s_0(s)\ne0\). Near \(s\) the graph is isomorphic to \(X\), its
projection to \(Y\) lands in \(U\), and the points avoid the marked
boundary. The last modification is an isomorphism here. Thus on
this neighbourhood the whole map is the base change of \(Y_2\to Y\).
This gives the asserted splitting and finishes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{alt:pointed}]
Normalize \(X\) and use as constant field the algebraic closure
\(k_0\) of \(k\) in \(k(X)\). The normalization is geometrically
integral over \(k_0\), and the points of \(S\) retain their residue
fields. Over the infinite perfect field
\[
               k_*=\bigcup_{\substack{j\ge1\\p\nmid j}}
                                \F_{|k_0|^j}
\]
apply Proposition~\ref{alt:infinite} to the base change and to the
full inverse image of \(S\). The morphism, its smooth projective
geometrically integral source, the open of finite \'etaleness, the
boundary components and their transverse intersections descend to a
finite intermediate field \(k'/k_0\). The indexing degrees are
closed under least common multiples. We use finite presentation,
enlarging \(k'\) for the finite list of components and smoothness
conditions. In particular we descend, for each \(s\), the isomorphism
of the fibre algebra with a product of copies of
\(\kk(s)\otimes_{k_0}k_*\), together with its inverse. View the
descended variety over \(k\) and compose with the projection to the
original variety. The source is still integral and smooth, and the
extension of constants is finite \'etale. All residue fields above
\(s\) are factors of \(\kk(s)\otimes_{k_0}k'\), so their degrees
over \(\kk(s)\) equal \(n/\gcd(n,r)\) for \(n=[k':k_0]\) and
\(r=[\kk(s):k_0]\), hence are prime to \(p\).
\end{proof}

\section{Generation by norms from smooth alterations}\label{alt:norm-section}

Let \(k\) be a finite field of characteristic \(p\), let \(A\subset F\)
be finitely generated fields over \(k\), and let \(W\) be an integral
projective \(k\)-model of \(A\). Put \(e=\trdeg_k F\). In this section
all coefficient modules and tensor products of modules are over
\(\F_p\). For a field \(E\) of characteristic \(p\) put
\(\nu_j(E)=\KM_j(E)/p\) and write
\[
 V_j(E,M)=H^0(G_E,\nu_j(E_s)\otimes M),\qquad
 T_j(E,M)=H^1(G_E,\nu_j(E_s)\otimes M).
\]
Here \(M\) is a discrete \(G_E\)-module. We use the same letter for
its restriction to any finite separable extension.

\begin{theorem}\label{alt:norm}
Let \(A'\) range over the function fields of generically separable
alterations \(W'\to W\) with \(W'\) smooth, projective and integral.
For every discrete \(G_F\)-module \(M\) the map
\begin{equation}\label{alt:norm-map}
 \bigoplus_{A'}\ \bigoplus_{L\mid F\otimes_A A'}
          V_e(L,M)\ \xrightarrow{\ \sum\cor_{L/F}\ }\ V_e(F,M)
\end{equation}
is surjective. The second sum is over the field factors of the
finite \'etale \(F\)-algebra indicated. There is no condition on
ramification of \(M\), and \(M\) need not descend to \(A\).
\end{theorem}

\begin{corollary}\label{alt:norm-absolute}
For \(A=F=k(W)\), with \(t=\dim W\), the groups \(V_t(A',M)\)
generate \(V_t(A,M)\) by corestriction for every discrete
\(G_A\)-module \(M\).
\end{corollary}

The issue in \eqref{alt:norm-map} is that taking invariants may
destroy surjectivity of the augmentation of a permutation module.
We put its obstruction in a first cohomology group and apply
Theorem~\ref{det:main} repeatedly. At the last step we encounter a
global function field. We will use two additional alterations there.
The first kills the finitely many nonzero local images. The second
kills the remaining class using duality and control of the
decomposition groups of the new cover at selected places.

\subsection{The obstruction and successive residues}

For a nonempty discrete Galois set \(X\) write
\[
 P_X=\F_p[X],\qquad
 I_X=\ker(\epsilon:P_X\to\F_p),\qquad
 B_X(M)=M\otimes I_X,
\]
where \(\epsilon\) sends each basis vector to \(1\), and use direct
sums even for infinite \(X\). For a \(G_F\)-set we have the
sequence
\begin{equation}\label{alt:augmentation}
       0\longrightarrow B_X(M)\longrightarrow M\otimes P_X
                             \longrightarrow M\longrightarrow0 .
\end{equation}
Tensor with \(\nu_e(F_s)\) and fix \(\alpha\in V_e(F,M)\).
Its connecting class
\[
        \delta_X\alpha\in T_e(F,B_X(M))
\]
maps to zero in \(T_e(F,M\otimes P_X)\) and is natural under
addition of disjoint orbits. Let \(X(A')\) be the geometric point
set of \(\Spec(F\otimes_A A')\) and put
\(X_\infty=\coprod_{A'}X(A')\), using a set of representatives of
the alterations. This set is nonempty by Theorem~\ref{alt:pointed}.
For a transitive orbit with stabilizer \(G_L\), the map on
invariants induced by augmentation is corestriction from \(L\)
by Shapiro's lemma. Hence \(\delta_{X_\infty}\alpha=0\) is
equivalent to the desired expression of \(\alpha\) as a finite sum
of norms. We can assume \(M\) finite, since any finite list of
entries of a tensor lies in a finite submodule of \(M\). In contrast,
the module \(B_{X_\infty}(M)\) used for detection may be infinite.

Consider a field \(E\) finitely generated over \(k\), of transcendence
degree \(b\ge2\). For a nontrivial rank one valuation \(v\) without
transcendence defect, put \(r=\trdeg_k\kk(v)\), and denote by
\(J_v\) the inertia group in a chosen decomposition group in \(G_E\).
Restriction and Proposition~\ref{eqp:inertia}, after a choice of
orientation of the value group, give
\begin{equation}\label{alt:step}
 T_b(E,N)\longrightarrow T_b(E_v^{\henc},N)
                     \simeq T_r(\kk(v),N_{J_v})
\end{equation}
for every discrete \(G_E\)-module \(N\). These maps for all such
\(v\) are jointly injective by Theorem~\ref{det:main}.
The residue field is finitely generated, and \(r<b\).

Starting with \(E=F\), iterate \eqref{alt:step} until the residue
field \(l\) has transcendence degree \(r\le1\). The resulting flag
defines a composite valuation \(w\) of \(F\), with a prolongation
to \(F_s\) determined by compatible choices at the successive steps.
Write \(D_w\) and \(J_w\) for its decomposition and inertia groups.
Then the last group for a coefficient module \(N\) on \(F\) is
\begin{equation}\label{alt:end}
                         T_r(l,N_{J_w}).
\end{equation}
Indeed an automorphism preserving the first valuation preserves the
composite precisely when its action on the residue field preserves
the next valuation. The decomposition group for the composite is
thus the inverse image of the next decomposition group, and its
inertia group is the inverse image of the next inertia group.
Here the residue field of the chosen separable closure can contain
a purely inseparable extension of the residue separable closure.
Valuations extend uniquely through this extension, and the absolute
Galois groups are unchanged. Iterated coinvariants therefore give
the stated module over \(G_l=D_w/J_w\).
Rational ranks add under composition, so \(w\) has no transcendence
defect. For \(e\le1\) we include the empty flag, with \(w\)
trivial, \(D_w=G_F\), \(J_w=1\) and \(l=F\).
By induction on the transcendence degree, the maps to
\eqref{alt:end} for all flags are jointly injective.

\subsection{Controlling the residue permutations}

Fix such a flag, put \(w_0=w|_A\) and \(l_0=\kk(w_0)\subset l\).
For a trivial restriction use \(l_0=A\).
The relative Abhyankar inequality
\[
 \dim_\Q\big((\Gamma_w/\Gamma_{w_0})\otimes_\Z\Q\big)
                   +\trdeg_{l_0}l\ \le\ \trdeg_A F
\]
and the absolute one for \(w_0\) add up to equality. Thus \(w_0\)
has no transcendence defect. In particular \(l_0\) is finitely
generated and \(\Gamma_{w_0}\) is a finitely generated free abelian
group. To see this, lift a transcendence basis of \(l_0\) and a
rational basis of values. The field generated by these elements
over \(k\) is rational and \(A\) is finite over it, so the claims
follow from the fundamental inequality. Either \(l_0\) is finite,
or \(l/l_0\) is a finite extension of global function fields.

\begin{lemma}\label{hor:flag-uniformization}
In the notation above, consider the following list of valuations of
\(A\). If \(l_0\) is finite, take just \(w_0\). If \(l_0\) is a
global function field, fix a nonempty finite set \(S_0\) of its
places and take the composites \(w_0\circ x\) for \(x\in S_0\).
There is a projective integral \(k\)-model \(W_0\) of \(A\) with
a birational morphism \(W_0\to W\) on which all the listed
valuations have smooth closed centres.
\end{lemma}

\begin{proof}
The centres on \(W\) are closed because the residue fields of the
listed valuations are finite. Choose an affine open containing
all these centres by taking the nonvanishing locus of a section
of a high power of a very ample bundle nonzero at every centre.
Such sections exist by surjectivity of restriction to the reduced
union of these points. Let \(Z\subset A\) be a finite set of
generators of the coordinate ring of this open. It suffices to
find an affine integral model with smooth centres whose local
rings all contain \(Z\). Indeed the rational map to \(W\) is then
defined on a neighbourhood of the centres. Taking the reduced
closure of its graph in the product of a projective compactification
of the affine model with \(W\) preserves that neighbourhood.

For a single valuation this follows from
\cite[Theorem~1.1]{alt:KK}, applied to the prescribed elements
\(Z\) and the perfect ground field \(k\). If \(A\) is finite one
can simply take \(W\). We give the simultaneous argument for the
composites. It uses a common rational subfield and allows a
different primitive element at each of the selected branches.

Suppose now that \(\trdeg_k l_0=1\).
Let \(h\) be the rational rank of \(w_0\), so that
\(h+1=\trdeg_k A\). Choose \(u_1,\ldots,u_h\in A^\times\) whose
values form a \(\Z\)-basis of \(\Gamma_{w_0}\).
By weak approximation on the curve of \(l_0\), choose
\(\bar t\in l_0^\times\) of order one at each \(x\in S_0\)
and lift it to a unit \(t\) of \(\cO_{w_0}\).
For every composite the values of \(u_1,\ldots,u_h,t\) form
a basis of its value group. Indeed the kernel of projection onto
\(\Gamma_{w_0}\) is a convex copy of \(\Z\) generated by the
value of \(t\). In these bases the order is the same for all
the composites, since one compares first in \(\Gamma_{w_0}\)
and then in the kernel. Distinct monomials have distinct values.
Thus the elements are algebraically independent, and the restrictions
to
\[
                        B=k(u_1,\ldots,u_h,t)
\]
are one and the same valuation \(v\) with residue field \(k\).
This also covers \(h=0\).

Write \(v_i\) for the listed composites. For each \(v_i\) our
basis satisfies both conditions (a) and (b) of
\cite[Theorem~3.4]{alt:KK}. Indeed the base \(k\) with trivial
valuation is defectless, each \(v_i\) has full rational rank and
its residue field is finite separable over \(k\), so the residue
transcendence basis is empty. The last sentence of that theorem
applies to this very basis. Thus \(A/B\) is finite separable
and, on each selected branch, \(A_{v_i}^{\henc}/B_v^{\henc}\)
is unramified.

Here are details of the choice of primitive elements over the
finite residue field. Put \(R=\cO_v\) and let \(\mathcal U\) be
the finite set of all prolongations of \(v\) to \(A\). Their
residue fields are finite by the fundamental inequality. An
element of \(A\) nonnegative at all these prolongations is
integral over \(R\), since all its conjugates are nonnegative
for a fixed extension of \(v\) to an algebraic closure.
Choose \(n>0\) divisible by every \(|\kk(u)^\times|\),
\(u\in\mathcal U\). For \(a\in A\) put
\[
                  d(a)=\left(\sum_{j=0}^{p}a^{nj}\right)^{-1}.
\]
If \(u(a)\geq0\) the denominator reduces to \(1\), both for
zero and for nonzero residue. If \(u(a)<0\) its last term has
strictly least value. Thus \(d(a)\) and \(a d(a)\) are integral
over \(R\), and \(d(a)\) has residue \(1\) in the former case
and \(0\) in the latter.

For each selected \(v_i\), choose a lift \(a\in\cO_{v_i}\)
of a nonzero generator of \(\kk(v_i)/k\). For every other
\(u\in\mathcal U\) choose \(a_u\in\cO_{v_i}\setminus\cO_u\).
Indeed distinct prolongations are incomparable, since a strict
coarsening would kill a nonzero convex subgroup meeting the
finite index subgroup \(\Gamma_v\) nontrivially. Now
\[
               b_i=a d(a)\prod_{u\ne v_i}d(a_u)
\]
is integral over \(R\), with the chosen residue at \(v_i\)
and zero residue at every other prolongation.
Fix a valuation on an algebraic closure of \(B\) above \(v\).
Distinct \(B\)-embeddings of \(A\) inducing \(v_i\) give
distinct residue embeddings on \(\kk(v_i)\). In fact they
extend to distinct \(B_v^{\henc}\)-embeddings of the unramified
henselian extension just obtained, where embeddings are determined
by their residues. Consequently the image of \(b_i\) under
one such embedding has residue different from the residues of
its images under all other embeddings of \(A\). This embedding
is therefore the unique extension of its restriction to \(B(b_i)\).
Since \(A/B\) is separable this implies \(B(b_i)=A\).
The monic minimal polynomial \(f_i\)
of \(b_i\) satisfies \(v_i(f_i'(b_i))=0\) by the product formula
for the derivative.

Apply \cite[Theorem~1.1]{alt:KK} to the single valuation \(v\)
of \(B\), prescribing the coefficients of the \(f_i\) and of
monic integral equations over \(R\) for \(d(z),z d(z)\),
\(z\in Z\). After shrinking around the centre, we obtain a smooth
affine integral model \(\Spec D\) of \(B\) with all these coefficients
in \(D\). Normalize it in \(A\), obtaining a finite affine model
\(\Spec D'\). At the centre of \(v_i\) the local ring of
\(D[b_i]=D[T]/(f_i)\) is regular, since the derivative is a unit
there. This ring is normal with fraction field \(A\), so it is
also the local ring of \(D'\) at that centre. In particular the
centre is smooth over \(k\). Each of these local rings contains
\(d(z),z d(z)\), and \(d(z)\) is a unit there since \(v_i(z)\geq0\).
They all contain \(Z\), as required.
\end{proof}

\begin{lemma}\label{alt:residue-choice}
The following choices can be made among the sets \(X(A')\) of
Theorem~\ref{alt:norm}.
\begin{enumerate}
\item If \(l_0\) is finite, there is a choice on which \(J_w\)
acts trivially and all \(D_w\)-orbits have size prime to \(p\).
\item If \(l_0\) has transcendence degree one, for each nonempty
finite set \(S\) of places of \(l\) there is a choice on which
\(J_w\) acts trivially and the induced \(G_l\)-set is unramified
at \(S\), with Frobenius permutations of order prime to \(p\)
there.
\end{enumerate}
\end{lemma}

\begin{proof}
In the first case choose the model \(W_0\to W\) of
Lemma~\ref{hor:flag-uniformization} for \(w_0\) and apply
Theorem~\ref{alt:pointed} to \(W_0\) at its centre. For the trivial
valuation with \(A\) finite one can simply use the identity.
The alteration pulls back to a finite \'etale cover of
\(\Spec\cO_{w_0}\), since the closed point lies in the open of
finite \'etaleness. Pull back further to \(\Spec\cO_w\).
Thus the permutation action of \(D_w\) on the geometric generic
fibre factors through \(G_l\) and is the action on the geometric
special fibre. This is the equivalence for finite \'etale algebras
over a henselian local ring, applied after henselizing the valuation
ring. The special fibre is obtained by extending finite fields
of degrees prime to \(p\) from the centre to \(l\).
Those extensions are Galois, so each field factor after base
change still has degree prime to \(p\).

In the second case let \(S_0\) be the places of \(l_0\) below \(S\).
For \(x\in S_0\) compose \(w_0\) with \(x\) on its residue field.
Apply Lemma~\ref{hor:flag-uniformization} to this list and
Theorem~\ref{alt:pointed} to the resulting smooth closed centres
on \(W_0\). Compose with \(W_0\to W\) to get an allowed alteration.

For clarity, write \(R_x\) for the valuation ring of the composite
and \(\mathfrak p_x\) for the prime defining the coarsening \(w_0\).
Then
\[
 (R_x)_{\mathfrak p_x}=\cO_{w_0},\qquad
 R_x/\mathfrak p_x=\cO_{l_0,x}.
\]
The pullback to each \(R_x\) is finite \'etale. Localizing gives
the same cover over \(\cO_{w_0}\) for all \(x\), by uniqueness of
the centre map to the separated model. Reducing modulo
\(\mathfrak p_x\) gives an \'etale model of its residue algebra at
\(x\). This also proves triviality of the \(J_w\)-action after
base change to \(F\). At each place of \(S\) base change from
\(\cO_{l_0,x}\) gives a finite \'etale algebra whose closed fibre
has all residue degrees prime to \(p\), again by the finite field
calculation. These degrees are precisely the cycle lengths of
Frobenius on the induced \(G_l\)-set. Their least common multiple
is prime to \(p\).
\end{proof}

\subsection{Two enlargements over a global function field}

For a global function field \(l\) we use its completions \(l_v\)
in this subsection. A finite \(G_l\)-set always has continuous
action. Say that a collection of nonempty finite \(G_l\)-sets
has the required local property if, given any nonempty finite
set of places, one of its members is unramified at all those
places and every corresponding Frobenius has order prime to \(p\)
in its permutation action.

\begin{lemma}\label{alt:two}
Let \(N\) be a finite \(G_l\)-module, \(X\) a nonempty finite
\(G_l\)-set, and
\begin{equation}\label{alt:kernel}
 \beta\in\ker\big[T_1(l,B_X(N))\longrightarrow
                                   T_1(l,N\otimes P_X)\big].
\end{equation}
Given a collection with the required local property, one can add
at most two members of the collection to \(X\) by disjoint union
so that the image of \(\beta\) is zero in the resulting group
\(T_1(l,B_{X_{\mathrm{new}}}(N))\).
\end{lemma}

\begin{proof}
\emph{Killing the local images.}
Only finitely many restrictions of \(\beta\) to \(l_v\) are
nonzero. Indeed, present \(B_X(N)\) as a quotient of a finite
permutation module. The functor \(T_1(l,-)\) is right exact
because \(\operatorname{cd}_p l\le1\). Thus by Shapiro the class
lifts to finitely many Brauer classes of finite separable extensions
of \(l\), each with finite support by Brauer reciprocity.
Choose \(Y\) from the collection at the places of nonvanishing,
adding a place if necessary. For each of these places \(P_Y\)
has a vector \(u\) fixed by the decomposition group and with
\(\epsilon(u)=1\). Take the sum on one orbit divided by its size.
The local inclusion \(I_X\to I_{X\amalg Y}\) factors through
\(P_X\), using the map
\[
              P_X\longrightarrow I_{X\amalg Y},\qquad
                      b\longmapsto (b,-\epsilon(b)u).
\]
After tensoring with \(N\), \eqref{alt:kernel} therefore kills all
these restrictions. The new class still satisfies \eqref{alt:kernel}
by naturality. In the rest of the proof write \(X\) and \(\beta\)
for the enlarged set and the locally trivial class.

\emph{Choosing the next set.}
Let \(L/l\) be finite Galois trivializing \(N\) and \(X\), with
group \(G\). For a list of generators of a Sylow \(p\)-subgroup
\(P\) of \(G\), choose unramified places realizing their conjugacy
classes by Chebotarev \cite[\S6.4]{alt:FJ}. Degrees of the places
can vary, so a constant subextension imposes no obstruction.
Choose \(Y\) from the collection at these places and all ramified
places of \(L/l\), including any one place if the list is empty.
Let \(L'/l\) be the Galois extension cut out by the permutation
action on \(Y\), with group \(H\). At the specified places the
decomposition groups in \(H\) are cyclic of order prime to \(p\).
In the common quotient \(\Gal(L\cap L'/l)\) each chosen generator
has trivial image, since its image has both \(p\)-power order
and order prime to \(p\). It follows that
\[
                          p\nmid [L\cap L':l].
\]
For a Sylow \(p\)-subgroup \(Q\) of \(H\), the fibre product description
of \(\Delta=\Gal(LL'/l)\) therefore gives a Sylow \(p\)-subgroup
\begin{equation}\label{alt:sylow}
                        D=P\times Q\subseteq\Delta .
\end{equation}
In fact both factors map trivially to the common quotient and
the index of their product in \(\Delta\) is prime to \(p\).

\emph{Duality.}
For a finite module \(B\) put \(B^\vee=\operatorname{Hom}(B,\F_p)\)
and use \(B^\vee\) also for the corresponding finite \'etale group
scheme. Its Cartier dual is \(\mu_p\otimes B\), with the tensor
taken as flat sheaves over \(\F_p\). There is a natural identification
\[
       T_1(l,B)\simeq H^2_{\mathrm{fppf}}(l,\mu_p\otimes B)
\]
and the same formula holds over \(l_v\). On a separable closure the
Kummer sequence for the flat topology gives zero in degrees zero
and two and \(\nu_1(l_s)\otimes B\) in degree one, since the Brauer
group there is zero. The formula follows by descent. Write
\(\mathop{\rm Sha}\nolimits^i(l,-)\) for the kernel of restriction
to all completions, using flat cohomology, which agrees with Galois
cohomology for the \'etale coefficients here. By finite flat duality
\cite[Lemma 4.4(c), (4.4.2) and Remark 4.5]{alt:Ces} we have perfect
pairings
\begin{equation}\label{alt:pairing}
 \mathop{\rm Sha}\nolimits^2(l,\mu_p\otimes B)
       \times \mathop{\rm Sha}\nolimits^1(l,B^\vee)
                                       \longrightarrow \Q/\Z .
\end{equation}
For the finite diagram of coefficients and arrows under consideration
choose models over a single sufficiently small open of the base curve.
The pairings there come from cup product and evaluation, so they are
compatible with all these arrows.

Set \(V=N^\vee\). We write \(V^X\) for the space of functions from
\(X\) to \(V\) with the diagonal action. Then
\[
        B_X(N)^\vee=V^X/V,\qquad
        B_{X\amalg Y}(N)^\vee=(V^X\oplus V^Y)/V,
\]
where \(V\) consists of the constant functions, embedded diagonally.
It suffices to prove the inclusion
\begin{align}
 &\im\big[\mathop{\rm Sha}\nolimits^1(l,(V^X\oplus V^Y)/V)
                  \longrightarrow\mathop{\rm Sha}\nolimits^1(l,V^X/V)\big]
 \nonumber\\[-2pt]
 &\hspace{15mm}\subseteq
 \im\big[\mathop{\rm Sha}\nolimits^1(l,V^X)
                  \longrightarrow\mathop{\rm Sha}\nolimits^1(l,V^X/V)\big].
 \label{alt:sha-lift}
\end{align}
Indeed \(\beta\) pairs trivially with the right hand side by
\eqref{alt:kernel}. By \eqref{alt:pairing} its image after the
second enlargement then pairs trivially with the entire dual group.

\emph{Lifting the dual class.}
Let \(\xi\) be a locally trivial class for \((V^X\oplus V^Y)/V\)
and \(\eta\) its image for \(V^X/V\). Both come by inflation from
\(\Delta\). Their restrictions to \(LL'\) are locally trivial
continuous homomorphisms to finite trivial modules, hence zero by
Chebotarev. Inflation is injective also for the finite decomposition
groups inside \(\Delta\) and the corresponding local absolute groups.
Consequently the classes on \(\Delta\) vanish on every decomposition
group and its conjugates, in particular on every cyclic subgroup by
Chebotarev.

On \(1\times Q\) the module \(V^X/V\) is trivial. The restriction
of \(\eta\) there is a homomorphism vanishing on all cyclic subgroups,
hence zero. Thus \(\eta|_D\) is inflated along the projection to \(P\)
from its restriction to \(P\times1\). For any \(y\in Y\) the map
\[
 (V^X\oplus V^Y)/V\longrightarrow V^X,\qquad
                  [(a,b)]\longmapsto (a_x-b_y)_{x\in X}
\]
is \(P\times1\)-equivariant. Apply it to \(\xi|_{P\times1}\)
and inflate along \(D\to P\). We obtain a class
\(\theta\in H^1(D,V^X)\) lifting \(\eta|_D\).

Let \(D_v'\) be any conjugate of any decomposition group in
\(\Delta\). If \(v\) is unramified in \(L/l\), then the projection
of \(D_v'\cap D\) to \(P\) is cyclic. The restriction of \(\xi\)
to the associated cyclic subgroup of \(P\times1\) is zero.
Therefore \(\theta\) vanishes on \(D_v'\cap D\). If \(v\) is
ramified in \(L/l\), the projection of \(D_v'\) to \(H\) has
order prime to \(p\) by the choice of \(Y\). Now
\(D_v'\cap D\subseteq P\times1\), so the same vanishing follows
from \(\xi|_{D_v'}=0\). The double coset formula implies that
\[
              [\Delta:D]^{-1}\cor_D^\Delta\theta\in H^1(\Delta,V^X)
\]
vanishes on every decomposition group. Its image in \(H^1(\Delta,V^X/V)\)
is \(\eta\), since corestriction after restriction multiplies by
the index. Inflation to \(l\) proves \eqref{alt:sha-lift} and
completes the proof.
\end{proof}

\subsection{Proof of the norm theorem}

\begin{proof}[Proof of Theorem~\ref{alt:norm}]
Fix a flag. Choose \(X=X(A')\) by Lemma~\ref{alt:residue-choice}.
We can make this choice separately
for each flag because the inclusions of these sets in \(X_\infty\)
carry \(\delta_X\alpha\) to the same class \(\delta_{X_\infty}\alpha\).

If \(l_0\) is finite, averaging a single orbit gives a
\(D_w\)-equivariant section of \(P_X\to\F_p\). Thus
\eqref{alt:augmentation} splits over \(D_w\) and remains split
after taking \(J_w\)-coinvariants. In \eqref{alt:end} the image of
\(\delta_X\alpha\) is zero since it maps to zero for \(M\otimes P_X\)
and the map to those coefficients is split injective.

If \(l_0\) has transcendence degree one, put \(N=M_{J_w}\).
The choices in Lemma~\ref{alt:residue-choice}(2) furnish a
collection with the required local property for \(l\).
For every \(X\) in this collection,
\[
      (B_X(M))_{J_w}=B_X(N),\qquad
      (M\otimes P_X)_{J_w}=N\otimes P_X ,
\]
because \(J_w\) acts trivially on \(X\). By naturality of
\eqref{alt:step}, the terminal image of \(\delta_X\alpha\) is a
class of the form \eqref{alt:kernel}. Lemma~\ref{alt:two} kills it
after adjoining two more allowed sets. If a choice occurs twice,
map each copy to the same summand of \(X_\infty\) by the identity
on that set. The induced map of permutation modules still commutes
with augmentation. Thus the terminal image of
\(\delta_{X_\infty}\alpha\) is zero in either case.

Joint injectivity of the flag maps proves
\(\delta_{X_\infty}\alpha=0\). Exactness on invariants now gives
\eqref{alt:norm-map}, since an element of the direct sum defining
the permutation module involves only finitely many summands.
\end{proof}

\section{Galois alterations at specified points}\label{sel:section}

We need a smooth projective variety mapping to a given proper variety
with geometrically integral smooth fibres near specified smooth points.
A finite \'etale neighbourhood alone can have disconnected geometric
fibres. We first construct an alteration with a group action, then use
the group to twist a curve. A transverse slice of the quotient can have
singular inverse image along the wild branch locus. We control the
normalization there by fixing sufficiently many terms of the equations
of the slice.

\subsection{A discriminant bound}

\begin{lemma}\label{sel:rigidity}
Let \(R\) be a local ring, complete and separated for the powers of a
nonzerodivisor \(t\) in its maximal ideal. Let \(B\) be a nonzero finite
free commutative \(R\)-algebra, \'etale after inverting \(t\), with
discriminant \(t^D\) times a unit. If another finite free commutative
\(R\)-algebra \(B'\) satisfies
\[
              B'/t^N B'\simeq B/t^N B,\qquad N>2D ,
\]
as \(R/t^N\)-algebras, then \(B'\simeq B\) as \(R\)-algebras.
\end{lemma}

\begin{proof}
Choose a basis of \(B\) containing \(1\), and lift its image modulo
\(t^N\) to a basis of \(B'\) with the same unit. This is possible by
Nakayama's lemma. The multiplications on the common module are \(m\)
and \(m+f\), with \(f(B,B)\subset t^N B\). Use \(m\) for products
written by juxtaposition. For a basis \(a_i\) and its trace dual \(b_i\)
in \(B[1/t]\), the inverse trace matrix gives \(b_i\in t^{-D}B\).
The separability element \(e=\sum_i a_i\otimes b_i\) satisfies
\[
      \sum_i a_i b_i=1,\qquad (x\otimes 1)e=e(1\otimes x).
\]
Both identities may be checked after an \'etale splitting over \(R[1/t]\).

Extend \(f\) by \(R[1/t]\)-bilinearity and put
\[
 u(x)=\sum_i a_i f(b_i,x),\qquad
 (\partial f)(b,x,y)=b f(x,y)-f(bx,y)+f(b,xy)-f(b,x)y .
\]
Associativity of \(m+f\) gives
\(
 (\partial f)(b,x,y)=f(f(b,x),y)-f(b,f(x,y)).
\)
On \(B^3\) this takes values in \(t^{2N}B\). The identities for \(e\)
give
\[
 x u(y)-u(xy)+u(x)y=f(x,y)-\sum_i a_i(\partial f)(b_i,x,y).
\]
Thus \(u(B)\subset t^{N-D}B\), \(u(1)=0\), and the sum on the right
lies in \(t^{2N-D}B\). The module automorphism \(P=1-u\) preserves the
unit. In
\[
        (m+f)(Px,Py)-P(xy)
\]
the terms linear in \(u\) cancel \(f(x,y)\) modulo \(t^{2N-D}B\),
and the remaining terms lie in \(t^{2(N-D)}B\). Applying \(P^{-1}\)
therefore gives a new multiplication congruent to \(m\) modulo
\(t^{2(N-D)}\). The successive exponents satisfy
\(N_{r+1}-2D=2(N_r-2D)\). The products of the changes of basis and
of their inverses converge in the \(t\)-adic topology to mutually
inverse maps, giving the required isomorphism.
\end{proof}

\subsection{The equivariant construction}

\begin{proposition}\label{sel:galois}
Let \(k\) be finite, let \(X\) be an integral projective \(k\)-variety
with a faithful action by \(k\)-automorphisms of a finite group \(\Gamma\), and let
\(Z\subsetneq X\) be a \(\Gamma\)-stable closed subset. Let \(S\) be a
finite \(\Gamma\)-stable set of closed points of \(X_{\mathrm{sm}}-Z\)
at which the geometric stabilizers are trivial. There are a surjection
\(\Gamma'\twoheadrightarrow\Gamma\) and an equivariant projective
alteration \(h:X'\to X\) with the following properties.
\begin{enumerate}
\item The variety \(X'\) is smooth, projective and integral over \(k\).
The reduced inverse image of \(Z\) is a strict normal crossings divisor,
possibly empty.
\item The extension \(k(X')/k(X)^\Gamma\) is finite Galois. The
action on \(X'\) over \(k\) induces, by inverse pullback, an isomorphism
\[
                \Gamma'\simeq\Gal(k(X')/k(X)^\Gamma).
\]
\item Over some open neighbourhood of \(S\), the entire inverse image
is finite \'etale. The geometric stabilizers for \(\Gamma'\) above \(S\)
are trivial.
\end{enumerate}
\end{proposition}

The case \(\Gamma=1\) will be used below. The general group is needed
when the base of a family is replaced by a Galois closure. The control
of the \'etale locus in \cite[Theorem~2.6]{alt:BS} motivates the choice
of one fibre containing all the specified points.

\begin{proof}
We induct on \(d=\dim X\), allowing all finite ground fields. In dimension
zero use the identity and in dimension one use normalization. The
function field assertion in both cases is the fixed field theorem.
Suppose \(d\ge 2\). The free locus is dense since the action is faithful.
If \(S\) is empty, add one orbit in the free smooth locus outside \(Z\).
Blow up the radical ideal of \(Z\) and normalize, keeping the notation
\(X,Z\) for the new variety and the inverse image as a closed set.
Both operations are equivariant and preserve a neighbourhood of \(S\).
We may thus assume that \(X\) is normal and \(Z\) is the support of an
effective Cartier divisor.

\smallskip
\noindent\emph{The quotient and its slices.}
Write \(F=k(X)\), \(F_0=F^\Gamma\), and let \(k_1\) be the algebraic
closure of \(k\) in \(F\). Then \(k_0=k_1^\Gamma\) is the constant field
of \(F_0\) and \(\Gamma\to\Gal(k_1/k_0)\) is onto. Put \(Q=X/\Gamma\)
and denote the finite quotient map by \(\pi\).
The quotient is projective by the invariant section ring construction
in Lemma~\ref{alt:stack}. On affine invariant opens, the geometric
fibres are single orbits. Indeed disjoint closed orbits over the algebraic
closure can be separated by the product of the translates of a function
taking values zero and one on them. Invariants commute with the flat
extension of constants. On the free locus the map is a torsor for
the finite constant group
(\href{https://stacks.math.columbia.edu/tag/07S7}{Stacks, Tag 07S7}).
These facts hold also when the characteristic divides the group order.

The quotient is normal by the affine invariant ring description.
Normality makes the constants regular on both varieties. Over \(k_0\)
the variety \(Q\) is geometrically integral, and over \(k_1\) so is \(X\).
Near \(\pi(S)\) the map \(\pi\) is \'etale and \(Q\) is smooth.
Remove a closed subset \(B\subset Q\) of codimension at least two so
that on \(Q-B\) the base is smooth, \(\pi\) is finite flat, and the
reduced union \(\Delta\) of the discriminant locus and \(\pi(Z)\) is a
smooth divisor or empty. Indeed, finite torsion free modules are free
over the local rings of \(Q\) of height one, and the reduced divisors
are generically smooth over the perfect field. Remove the remaining
bad loci, including intersections of distinct components. Both \(B\)
and \(\Delta\) avoid \(\pi(S)\). Let \(D\) bound the orders of the trace
discriminant along \(\Delta\), taking \(D=0\) if it is empty. Fix
\(N>2D\).

Embed \(Q\) in projective space over \(k_0\). We choose hypersurface
sections \(s_i\) of successively large degrees \(m_i\), \(1\le i<d\),
so that
\[
           C=V(s_1,\ldots,s_{d-1})\subset Q
\]
is a smooth projective geometrically integral curve through \(\pi(S)\)
avoiding \(B\) and transverse to \(\Delta\), and
\(X_C=X\times_Q C\) is geometrically irreducible over \(k_1\).

Here are details of the simultaneous choice. Stratify \(B\) into
finitely many smooth locally closed pieces and add the strata \(\Delta\)
and \(Q-(B\cup\Delta)\). At each stage cut the current smooth strata
transversely, avoiding strata of dimension zero. At the points of
\(\pi(S)\) prescribe a first jet with value zero and differential
independent of the preceding ones. These conditions have positive
density by \cite[Theorem~1.3]{surf:Poonen}. Indeed each point outside
the prescribed finite set lies on at most one stratum, where the local
condition is smooth intersection of the expected dimension. Its failure
on a stratum of dimension \(r\) has local probability
\((\#\kk(x))^{-r-1}\) at \(x\), summable over the stratum. The finitely
many prescribed conditions all have positive measure. After \(d-1\)
cuts the strata in \(B\) are empty by their dimensions.

At the same stage apply \cite[Theorem~1.6]{sel:CP} over an algebraic
closure of \(k_0\) both to the current section of \(Q\) and to each
geometric component upstairs, taking their reductions and always
using hypersurfaces defined over \(k_0\). Before each cut the maps
to projective space are finite with image of dimension at least two.
Every component of a proper cut has dimension one less by the
principal ideal theorem. Thus no such component is contracted, and
all are horizontal in the sense of \cite[Theorem~1.6]{sel:CP}.
The required irreducibilities hold with density one. Their
intersection with the preceding positive density conditions still
has that positive density.
Upstairs this argument preserves one irreducible component for each
embedding of \(k_1\) over \(k_0\). Moreover \(X_C\) is geometrically
reduced since it is finite flat over \(C\) and \'etale away from
\(C\cap\Delta\). Its normalization is a smooth projective geometrically
integral curve over \(k_1\).

\smallskip
\noindent\emph{Simultaneous normalization near that fibre.}
Let \(Y=(\PP^1_{k_0})^{d-1}\), with coordinates \(u_i\) near the origin
\(y\). Take
\[
 s_{0i}\in H^0(Q,\mathcal I_{\overline{\Delta}}^N(m_i)),
 \qquad s_{0i}|_{\pi(S)}\ne 0\quad\text{at every point}.
\]
The lower bounds on \(m_i\) needed for this interpolation by Serre
vanishing are known before the cuts. Near \(y\) take the closed family
\(\mathcal P\) in \(Q\times_{k_0}Y\) given by
\begin{equation}\label{sel:family}
                          s_i=u_i s_{0i}\quad (1\le i<d).
\end{equation}
The equations have independent differentials in the \(Q\) directions
along \(C\). By properness, after shrinking to an open \(U\ni y\) the
family avoids \(B\) and is smooth and projective with geometrically
integral curve fibres. Here and below we use openness of geometric
connectedness in a smooth proper family of curves. On \(\Delta\) the
equations are constant, cutting out \((C\cap\Delta)\times U\).

Pull \(\mathcal P\) back along \(\pi\) to get
\(\mathcal V=X\times_Q\mathcal P\), finite flat over \(\mathcal P\).
On the locus where all \(s_{0i}\) are nonzero, the two families are
graphs of the corresponding rational maps from \(Q\) and \(X\) to \(Y\).
The first graph is a nonempty open of the integral scheme
\(\mathcal P\), since it contains \(\pi(S)\) on the fibre at \(y\).
Its inverse image in \(\mathcal V\) is schematically dense by flatness
and is an open of \(X\). In particular \(\mathcal V\) is integral with
function field \(F\).

At a geometric point of \(C\cap\Delta\), choose a local equation \(t\)
of \(\Delta\) and trivialize the line bundles. The elements
\(t,s_1,\ldots,s_{d-1}\) are regular parameters on \(Q_{\bk}\) at
that point. The completed local ring of \(\mathcal P_{\bk}\) above
\(y\) is
\[
               R=\bk[[t,u_1,\ldots,u_{d-1}]].
\]
In fact the equations \eqref{sel:family} eliminate the \(s_i\), and
each \(s_i\) maps into \(t^N R\). Consequently the two maps from the
completed local ring of \(Q_{\bk}\) to \(R\), one from the family
and one from the constant family on \(C\), agree modulo \(t^N\).
Let \(B_0\) be the finite free algebra of \(X_C\) over \(\bk[[t]]\)
at this point, retaining all branches. Write the local discriminant
ideal on \(Q_{\bk}\) as \((t^\delta)\), with \(0\leq\delta\leq D\).
Finite flatness gives a common basis before either specialization.
The two multiplication tables agree modulo \(t^N\), and the
trace determinant specializes to \(t^\delta\) times a unit.
The finite free algebra of \(\mathcal V\) over \(R\) is therefore
isomorphic, by Lemma~\ref{sel:rigidity} with \(\delta\) in place of
\(D\), to
\[
              B_0\otimes_{\bk[[t]]} R .
\]
The isomorphism fixes \(t\) and the parameters \(u_i\).

The normalization of \(B_0\) is a product of rings \(\bk[[z]]\),
with \(t\) a unit times a positive power of \(z\) on each branch.
The normalization over \(R\) is the corresponding product of
\(\bk[[z,u_1,\ldots,u_{d-1}]]\). This extension is finite and normal
and is an isomorphism after inverting the nonzerodivisor \(t\).
These rings compute the completions of the actual normalization.
Indeed normalization is finite here, and separable extension of constants
and completion preserve normality, the latter by excellence
(\href{https://stacks.math.columbia.edu/tag/0C23}{Stacks, Tag 0C23}).
The resulting finite map is still an isomorphism off \(t=0\).
Reduction of the inverse image of \(t=0\) also commutes with these
operations, since the reduced quotient is excellent and the constant
field is perfect.

Write \(\mathcal C\) for the normalization of \(\mathcal V\). The
completed equations show that \(\mathcal C\) is smooth over the
parameter space along this part of the fibre and that the reduced
preimage of \(\Delta\) is \'etale there, with equation \(z=0\).
Elsewhere on the fibre the pullback was already \'etale over the
smooth family. Thus the fibre of \(\mathcal C\) at \(y\) is the
normalization of \(X_C\), being smooth, finite over \(X_C\) and an
isomorphism off the indicated points. By properness we can shrink \(U\)
again so that, using the \(k_1\)-structure inherited from \(X\),
\[
                       \mathcal C\longrightarrow U_{k_1}
\]
is a smooth projective family of geometrically integral curves with
a finite \'etale divisor of unordered markings, the reduced preimage
of \(\Delta\). Shrinking over \(k_1\) is allowed here by taking the
intersection of the conjugate neighbourhoods. The family and the
marking divisor carry the action of \(\Gamma\), semilinear on \(k_1\).
In particular, for \(T=k_0(Y)\), the extension \(F/k_1T\) is regular
of transcendence degree one.

\smallskip
\noindent\emph{Galois closure on the base.}
The graph description embeds \(T\) into \(F_0\). The finite map
\(\mathcal C\to X\times_{k_1}U_{k_1}\) gives a family of stable maps
to \(X\) over \(k_1\). Take a \(\Gamma\)-invariant very ample
polarization as above. On the complement of the markings the map to
the product is an immersion. This complement remains schematically
dense after any base change because the markings form a relative
effective Cartier divisor. Every automorphism of a marked map therefore
acts as the identity, including over nonreduced test schemes.

We use the proof of Lemma~\ref{alt:moduli} with this finite map
in place of a closed immersion. In that proof the immersion hypothesis
ensures stability and the absence of automorphisms. The maps here
contract no component, and the preceding argument proves the second
property after arbitrary base change. Thus the graph over \(U_{k_1}\)
is again a finite monomorphism, hence a closed immersion into the
product with the stack of stable maps with unordered markings. Its
reduced closure over \(Y_{k_1}\) restricts to \(U_{k_1}\).
As in that lemma, dominate the coarse space of this graph closure
by a blowup of \(Y_{k_1}\) which preserves \(U_{k_1}\), and use the
reduced closure after this base change. It has the required
finite diagonal, projective target and faithful bundle.
Apply Lemma~\ref{alt:stack} at \(y_{k_1}\).
This gives a normal projective integral variety \(Y_1\) dominating the
closure, with a projective morphism \(Y_1\to Y_{k_1}\) generically
finite and separable, finite \'etale over a neighbourhood of \(y_{k_1}\).
Consequently \(Y_1\to Y\) has the same properties. The family of
stable maps on \(Y_1\) agrees over the inverse image of \(U\) with
the pullback of \(\mathcal C\).

Let \(L/T\) be a Galois closure of \(k(Y_1)/T\), with group \(H\).
Normalize \(Y\) in \(L\). On this normalization take the closure of
the graph of all the conjugate rational maps to \(Y_1\) at once,
then normalize again. We obtain a normal projective integral
\(k_0\)-variety \(Y'\), with \(H\)-action, mapping to \(Y_1\) over \(Y\).
Over the normal neighbourhood where \(Y_1\to Y\) is finite \'etale,
the normalization in \(L\) is finite \'etale too. It is the connected
factor of a fibre power of the cover corresponding generically to the
compositum of all conjugates. On this open all the conjugate maps
already exist, so taking the graph and normalizing do not change it.
Thus \(Y'\to Y\) is an \(H\)-torsor there, as can also be checked on
the geometric generic fibre of the finite \'etale cover.

Apply the induction hypothesis over \(k_0\) to \(Y'\) with group \(H\),
the inverse image of \(Y-U\) as boundary, and the entire inverse image
of \(y\) as the specified set. It gives a smooth projective integral
\(Y_2\) with function field \(L_2\) Galois over \(T=L^H\) and group
\(H_2\twoheadrightarrow H\). The map \(Y_2\to Y\) is finite \'etale
near \(y\), the action of \(H_2\) there has trivial geometric stabilizers
over \(y\), and
\[
                  \Theta=(Y_2\times_Y(Y-U))_{\red}
\]
is a strict normal crossings divisor or empty. For the first assertion,
the open where \(Y_2\to Y'\) is finite \'etale contains the whole fibre
of \(Y'\to Y\) at \(y\), and \(Y'\to Y\) is proper.

\smallskip
\noindent\emph{The action on the family.}
Pull the family of stable maps back from \(Y_1\) to \(Y_2\) and call
its total space \(V_2\). It is projective and flat over the integral
base \(Y_2\), with geometrically integral generic fibre. Hence it is
integral, since flatness makes the generic fibre schematically dense.
It has function field \(FL_2\). In fact \(k_1T\subset L_2\), and
regularity of \(F/k_1T\) gives linear disjointness over \(k_1T\).
In particular
\begin{equation}\label{sel:group}
 \Gal(FL_2/F_0)=
       \Gamma\times_{\Gal(k_1/k_0)}H_2=:\Gamma'.
\end{equation}
Indeed \(F/F_0\) and \(L_2/T\) are Galois, and every pair of their
automorphisms agreeing on \(k_1\) agrees on \(k_1T\) and acts on
the compositum by linear disjointness. Conversely every \(F_0\)-embedding
of the compositum preserves both subfields by normality. Both
restriction homomorphisms to \(\Gal(k_1/k_0)\) are onto.

To extend the action to \(V_2\), take
\((\gamma,\sigma)\in\Gamma'\). Transport the marked family using
\(\sigma\) on \(Y_2\) and \(\gamma\) on the target \(X\). The two
automorphisms agree on constants, so the transported and original
objects are comparable as stable maps over \(k_1\) on the same base.
Above \(U\) they have a specified isomorphism by \eqref{sel:family}
and the equivariance of normalization and of the marking divisor.
The space of isomorphisms is finite over \(Y_2\) by the finite diagonal
in the proof of Lemma~\ref{alt:moduli}. A generic section extends uniquely over a normal
integral base, since its reduced closure is finite and birational over
the base. The group law follows from uniqueness. This argument only
uses the given action on the good family and the action on \(Y_2\).

The marking divisor and the inverse image of \(\Theta\) are stable under
this action. Apply Lemma~\ref{alt:toroidal} to this marked nodal family,
which is smooth off the inverse image of \(\Theta\). It gives an
equivariant projective modification \(X'\to V_2\) with \(X'\) smooth
and the reduced total boundary strict normal crossings, preserving
the complement of the boundary. The map \(V_2\to X\) carries no point
of that complement into \(Z\), since the markings contain the inverse
image of \(Z\) over \(U\).
As \(Z\) was made the support of an effective Cartier divisor, its
pullback by the dominant map \(X'\to X\) is supported on a union of
components of the new boundary. This proves the first assertion.
The modification is birational, so the second follows from
\eqref{sel:group}.

\smallskip
\noindent\emph{The full inverse image of the specified set.}
The map \(X'\to X\times_{k_0}Y\) lands in the graph closure of the
rational projection of \(X\), by integrality and the generic description.
Where every \(s_{0i}\) is nonzero this determines the \(Y\)-coordinate
uniquely. In particular all points over \(S\) map to \(y\).
Shrink around \(S\) so that the projection is defined and lands in the
open of \(U\) where \(Y_2\to Y\) is finite \'etale, and avoid the
preimage of \(\overline\Delta\). Over this neighbourhood the family
\eqref{sel:family} pulled back to \(X\) is the graph, the normalization
is an isomorphism, and neither markings nor vertical boundary occur.
The entire map \(X'\to X\) there is the base change of
\(Y_2\to Y_{k_1}\) along the projection over \(k_1\).
Indeed the morphism \(Y_2\to Y_1\) specifies its \(k_1\)-structure.
Over the open in question \(Y_2\to Y_{k_1}\) is an open and closed
part of the base change of \(Y_2\to Y\) to \(k_1\), by the diagonal
of the finite \'etale extension \(k_1/k_0\). It is therefore finite
\'etale. Finally a geometric stabilizer above \(S\)
has trivial image in \(\Gamma\) by hypothesis and in \(H_2\) by the
choice of \(Y_2\). It is trivial by \eqref{sel:group}. This finishes
the induction.
\end{proof}

\subsection{Replacing the finite cover by a family of curves}

\begin{lemma}\label{sel:free-curve}
For every finite group \(G\) and every finite field \(k\) there is a
smooth projective geometrically integral curve \(D/k\) with a free
action of the constant group \(G\).
\end{lemma}

\begin{proof}
Take a direct sum \(V\) of enough copies of the regular representation
to have \(r=\dim\PP(V)\ge 2\) and the nonfree locus of \(\PP(V)\)
of codimension at least two.
Indeed the geometric fixed points of a nonidentity element are the
union of the projectivizations of its eigenspaces. Every eigenspace
in one regular representation has positive codimension, so its
codimension grows with the number of copies.

Take the finite quotient \(\PP(V)\to M=\PP(V)/G\). The image of the
nonfree locus has dimension at most \(r-2\), and its complement is
smooth since the quotient map there is \'etale. In a projective
embedding of \(M\), intersect successively with \(r-1\) hypersurfaces
so that the section is smooth of the expected dimension on the free
open and avoids the bad locus. At each step require the hypersurface
to miss one closed point on each remaining irreducible component of
the bad locus and use \cite[Theorem~1.2]{surf:Poonen} on the smooth
part of the preceding section. The bad locus drops in dimension at
each step.

The inverse image \(D\) is a smooth complete intersection of dimension
one in \(\PP(V)\). Indeed each pulled back equation has positive degree,
so their joint zero set has dimension at least one, and on the free
open the map is finite \'etale. Over \(\bk\) the Koszul resolution and
the cohomology of negative twists on \(\PP^r\) give
\(H^0(D_{\bk},\cO)=\bk\). Thus \(D\) is geometrically connected and,
being smooth, geometrically integral. The action is free by construction.
\end{proof}

\begin{lemma}\label{sel:choice}
Let \(T\) be a proper integral variety over a finite field \(k\), and
let \(S\) be a finite set of points of \(T_{\mathrm{sm}}\), possibly
nonclosed. Suppose that \(T\) is projective or \(S\) consists of a
single point. There are a smooth projective integral \(k\)-variety \(P\)
and a projective surjection \(P\to T\) which over an open neighbourhood
of \(S\) is smooth with geometrically integral curve fibres.
\end{lemma}

\begin{proof}
For a single point choose an affine open neighbourhood of it in \(T\).
By the form of Chow's lemma preserving a prescribed quasi-projective
open \cite[Corollary~2.6]{hor:Conrad}, there is a projective birational
modification which is an isomorphism over this open and whose source
is quasi-projective over \(k\). Properness makes the source projective.
Thus we can work over a projective integral variety. Replace each
specified point by a closed specialization in the smooth locus.
This suffices since any open containing that specialization contains
the original point.

Apply Proposition~\ref{sel:galois} with trivial initial group and
empty boundary. We obtain \(W\to T\) with \(W\) smooth projective
integral and generic Galois group \(G\) acting on \(W\) over \(T\).
On a common smooth open \(U\) containing the specified points the
map is a finite \'etale \(G\)-torsor. Indeed it is finite \'etale there,
and the canonical map \(G\times W_U\to W_U\times_U W_U\) of finite
\'etale schemes over \(U\) is an isomorphism on the geometric generic
fibre, hence everywhere on the connected base.

Take the curve of Lemma~\ref{sel:free-curve} and set
\[
                         P=(W\times_k D)/G
\]
for the diagonal action. The product is integral by geometric
integrality of \(D\), and its quotient is projective and integral.
The quotient map is finite \'etale because the action is free, so
\(P\) is smooth. The induced map to \(T\) is projective and surjective.
After base change to \(W_U\) it becomes the projection
\(W_U\times_k D\to W_U\), which gives the asserted properties over \(U\).
\end{proof}

\section{Lifting simultaneous equations in corestrictions}
\label{lift:sec-matrix}

Let \(k\) be a finite field of characteristic \(p\). In this section
and the next, all coefficients are in \(\F_p\), and all tensor
products of modules are over \(\F_p\). For an integral projective
\(k\)-variety \(B\) put \(A=k(B)\) and \(t=\dim B\). For a discrete
\(G_A\)-module \(M\) write
\[
 V_A(M)=V_t(A,M),\qquad \mathcal T_A(M)=T_t(A,M),
\]
the invariants and the first cohomology, respectively, of
\(\nu_t(A_s)\otimes M\) under \(G_A\). Thus
\(\mathcal T_A(\F_p)=T_t(A)\). For a finite separable extension
\(A'/A\) inside \(A_s\) we use the same coefficients restricted to
\(G_{A'}\).

The specialization \(F=A\) of Theorem~\ref{alt:norm}
(Corollary~\ref{alt:norm-absolute}) gives an exact sequence
\begin{equation}\label{lift:norm}
 \bigoplus_{B'\to B} V_{k(B')}(M)
       \xrightarrow{\ \sum\cor\ } V_A(M)\longrightarrow 0.
\end{equation}
Here \(B'\to B\) runs over generically separable alterations with
\(B'\) smooth, projective and integral over \(k\). We call
\eqref{lift:norm} for every finite \(M\) condition \(\mathrm{(N)}\)
for \(B\). This finite version suffices for discrete \(M\). Indeed, every finite
set in \(M\) is contained in a finite submodule, as each element has
an open stabilizer. An invariant tensor lies in the invariants of one
such submodule.

For the groups \(\mathcal T\) a single finite separable extension
\(A'/A\) always gives a surjection
\begin{equation}\label{lift:surj}
             \cor:\mathcal T_{A'}(M)\twoheadrightarrow
                          \mathcal T_A(M).
\end{equation}
By Shapiro's lemma this is induced by the augmentation
\(\F_p[G_A/G_{A'}]\otimes M\to M\), and \(\mathcal T_A\) is right
exact since \(\operatorname{cd}_p A\leq 1\). In particular, for a
finite extension \(E'/E\) with \(E\) finitely generated of
transcendence degree \(s\) over \(k\), the map \(T_s(E')\to T_s(E)\)
is surjective. Apply
\eqref{lift:surj} over \(E\) for the separable part and
Lemma~\ref{lem:pure} for the purely inseparable part.

We require lifts which preserve several relations at once. Let
\(E_i\) and \(D_j\) be two finite families of finitely generated
extensions of \(A\), all of transcendence degree \(s\) over \(k\).
Repetitions are allowed. Consider a map
\begin{equation}\label{lift:matrix-map}
 L:\bigoplus_i T_s(E_i)\longrightarrow\bigoplus_j T_s(D_j)
\end{equation}
whose \(ji\)-entry is a linear combination of corestrictions for
specified \(A\)-embeddings \(D_j\hookrightarrow E_i\). Each such
embedding is finite. We allow the fields \(E_i\) to have positive
transcendence degree over \(A\).

For \(A'/A\) finite separable, define \(L_{A'}\) by replacing each
field in \eqref{lift:matrix-map} by all the factors of its tensor
product with \(A'\) over \(A\). Each embedding in the matrix sends
a source factor of the corestriction to a unique target factor,
and we sum the corestrictions into each target factor with the
original coefficients. Write \(\cor_{A'/A}\) on these direct sums
for the sum of the corestrictions to the corresponding original
fields.

\begin{proposition}\label{lift:matrix}
If \(B\) satisfies \(\mathrm{(N)}\), then
\begin{equation}\label{lift:kernel}
            \ker L=\sum_{B'\to B}
                  \cor_{k(B')/A}\bigl(\ker L_{k(B')}\bigr).
\end{equation}
If the map \(f\) of geometric coefficient modules defined below
is surjective, any one of the indicated alterations gives the
equality, independently of \(\mathrm{(N)}\).
\end{proposition}

\begin{proof}
Set \(W_E=W_1(E/A)\) as in Proposition~\ref{prop:relative}. Define
\[
     P=\bigoplus_i W_{E_i},\qquad Q=\bigoplus_j W_{D_j},\qquad
     f:P\longrightarrow Q
\]
by using the same coefficients as in \(L\) and the sums of Milnor
norms on the reduced geometric field factors. By
Proposition~\ref{prop:relative} and Lemma~\ref{lem:functor},
\(L=\mathcal T_A(f)\). Over \(A'\) the corresponding map is
\(\mathcal T_{A'}(f)\), with \(f\) restricted to \(G_{A'}\).

To see the compatibility of the two meanings of
\(\cor_{A'/A}\), take all the factors of \(E\otimes_A A'\) and
view them first over \(A\). Their combined geometric module is
\[
             \F_p[\operatorname{Hom}_A(A',A_s)]\otimes W_E .
\]
Indeed, splitting \(A'\otimes_A\bar A\) gives one copy of the
geometric factors of \(E\) for each embedding of \(A'\). On each
copy the map to \(W_E\) is the identity. The sum of the norms is
therefore the augmentation, which induces the usual corestriction
under Shapiro. This also proves the inclusion from right to left
in \eqref{lift:kernel}.

Put \(I=\im f\), \(D=Q/I\) and \(J=\ker f\). We have exact sequences
\begin{align*}
 \mathcal T_A(J)&\longrightarrow\mathcal T_A(P)
             \longrightarrow\mathcal T_A(I)\longrightarrow 0,\\
 V_A(D)&\xrightarrow{\ \partial_A\ }\mathcal T_A(I)
             \longrightarrow\mathcal T_A(Q).
\end{align*}
They hold also over \(A'\), and the connecting map commutes with
corestriction. Indeed, after induction from \(G_{A'}\) the
augmentation gives a map of short exact sequences of modules, to
which one applies naturality of the connecting map and Shapiro.

For \(\xi\in\ker L\), its image in \(\mathcal T_A(I)\) is
\(\partial_A u\) for some \(u\in V_A(D)\). Write
\(u=\sum_{\ell}\cor_{A_\ell/A}u_\ell\) using \eqref{lift:norm},
where \(A_\ell=k(B_\ell)\) for finitely many of the alterations.
Lift \(\partial_{A_\ell}u_\ell\) to an element
\(\xi_\ell\in\mathcal T_{A_\ell}(P)\). Its image in
\(\mathcal T_{A_\ell}(Q)\) vanishes. Thus \(\xi_\ell\in\ker L_{A_\ell}\)
and \(\xi-\sum_\ell\cor_{A_\ell/A}\xi_\ell\) comes from
\(\mathcal T_A(J)\). By \eqref{lift:surj} this last contribution lifts
over any one generically separable smooth projective alteration of
\(B\). Such an alteration exists by de Jong's theorem
\cite[Theorem 4.1]{lift:dJ}, since \(k\) is perfect and \(B\) is
projective. If \(f\) is surjective, \(D=0\) and only this last step
is needed.
\end{proof}

\section{Lifting cycles to diagrams of smooth projective varieties}
\label{lift:sec-cycles}

Let \(X\) be an open subscheme of a projective \(k\)-scheme \(\bar X\).
We write \(C_i(Y)=\KC^{(0)}_i(Y;1)\) for a finite type \(k\)-scheme
\(Y\), and \(\partial\) for its differential. We shall lift a cycle on
\(X\) to a finite diagram whose maps are defined over \(\bar X\).
This allows us to impose the cycle equations on an open part of a
model.

\subsection{Faces, signs and subdivision}

Consider a finite simplicial complex with ordered vertices, including
the empty face of dimension \(-1\). More generally we may use a
finite poset of faces with least element \(\varnothing\) in which
each interval \([\varnothing,\sigma]\) is the Boolean lattice on
the vertices of \(\sigma\). In this formulation distinct faces may
have the same set of vertices. Fix a total order of the vertices.
A diagram consists of projective schemes \(\bar U_\sigma\), with
\(\bar U_\varnothing=\bar X\), and morphisms
\(\bar f_{\sigma\tau}:\bar U_\sigma\to\bar U_\tau\) for \(\tau\leq\sigma\),
with identity maps on equal faces and
\(\bar f_{\tau\gamma}\bar f_{\sigma\tau}=\bar f_{\sigma\gamma}\) for
\(\gamma\leq\tau\leq\sigma\).
Write \(U_\sigma=\bar U_\sigma\times_{\bar X} X\) and
\(f_{\sigma\tau}:U_\sigma\to U_\tau\) for the induced proper maps
on the open parts.

For a facet \(\tau\) of an \(r\)-face \(\sigma\) let
\([\sigma:\tau]=(-1)^{r-i}\) if vertex \(i\), numbered from zero,
is deleted. In particular deletion of the last vertex has sign \(+1\).
On the nonempty faces use
\begin{equation}\label{lift:total}
 D_{r,q}=\bigoplus_{\dim\sigma=r} C_q(U_\sigma),\qquad
 \delta|_\sigma=\sum_{\tau\text{ facet of }\sigma}
                 [\sigma:\tau](f_{\sigma\tau})_*,
 \qquad d=\delta+(-1)^r\partial .
\end{equation}
Here \(\delta=0\) in column zero. The two ways of deleting a pair of
vertices have opposite signs, and proper pushforward commutes with
\(\partial\). Thus \(d^2=0\). The augmentation
\(\Tot D\to C_\bullet(X)\) is the sum of the vertex pushforwards in
column zero and vanishes in higher columns. It is a chain map.
Multiplication by \((-1)^{r(r+1)/2}\) in column \(r\) identifies
this augmented complex with the convention in which deleting
vertex \(i\) has sign \((-1)^i\), since the ratio of the two
horizontal signs is \((-1)^r\).

\begin{lemma}\label{lift:subdivision}
Replace the diagram by the one indexed by strict flags of nonempty
faces, assigning \(\bar U_{\sigma_r}\) to a flag
\(\sigma_0<\cdots<\sigma_r\). For a subflag use the map between
the respective largest faces. There is a quasi-isomorphism from
\(\Tot D\) to the total complex of this new diagram commuting with
augmentation. The new index set is an abstract simplicial complex.
The bound \(\dim\bar U_\sigma\leq a-\dim\sigma\) on nonempty faces
is preserved.
\end{lemma}

\begin{proof}
Order the vertices of the new complex by any linear extension of
the face order. For a face \(\sigma\) with vertices
\(v_0<\cdots<v_r\), send a chain on \(U_\sigma\) to its copies on
the flags indexed by permutations \(\rho\in\mathfrak S_{r+1}\),
\[
  \sigma_0(\rho)<\cdots<\sigma_r(\rho)=\sigma,\qquad
  \sigma_j(\rho)=\{v_{\rho(0)},\ldots,v_{\rho(j)}\},
\]
each multiplied by \(\operatorname{sgn}(\rho)\). All faces in this
formula are read in the interval under \(\sigma\).
Deleting the flag member in position \(i<r\) cancels the term
obtained by interchanging \(\rho(i)\) and \(\rho(i+1)\).
If \(\rho(r)=j\), deletion of the last member uses the face map
omitting \(v_j\), and the sign of \(\rho\) is \((-1)^{r-j}\)
times that of the permutation on the remaining vertices. This
proves compatibility with \(\delta\). The vertical maps commute
with copying, and the map in column zero preserves augmentation.

Filter by the dimension of the largest face, using the dimension
of the face itself on the source. For an \(r\)-face \(\sigma\) the
corresponding quotient on the target is the total complex of the
relative simplicial chains of the subdivided \(r\)-simplex modulo
its subdivided boundary tensored with \(C_\bullet(U_\sigma)\).
Indeed the only face maps surviving in the quotient keep the
largest member and act by identity on the coefficients. The
relative chains have homology \(\F_p\) in degree \(r\) only,
generated by the signed sum just written. It is a nonzero
relative cycle in top degree, and the pair triangulates a ball
and its boundary. For \(r=0\) the pair is a point and the empty
set. The map thus induces a quasi-isomorphism on every filtration
quotient, which suffices since the filtrations are finite.
A flag is determined by its set of members and its length is at
most one plus the dimension of its largest member. This proves
the last two assertions.
\end{proof}

\subsection{The lifting theorem}

\begin{theorem}\label{lift:cycles}
Let \(a\geq 0\). Suppose \(\mathrm{(N)}\) holds for all integral
projective \(k\)-varieties of dimension at most \(a-2\), an empty
condition if \(a\leq1\). For every cycle \(\alpha\in C_a(X)\)
there is a diagram as above on a finite abstract simplicial complex
of dimension at most \(a\). For every nonempty face \(\sigma\)
the scheme \(\bar U_\sigma\) is smooth projective over \(k\) and
\[
                   \dim\bar U_\sigma\leq a-\dim\sigma .
\]
There is a total cycle of degree \(a\) whose augmentation is
\(\alpha\) as a chain. The schemes \(\bar U_\sigma\) may be
disconnected. No regularity of \(\bar X\) or \(X\) is required.
\end{theorem}

\begin{proof}
We construct chains \(c_\sigma\in C_{a-\dim\sigma}(U_\sigma)\)
on the nonempty faces such that
\begin{equation}\label{lift:identities}
 \sum_v(f_{v\varnothing})_*c_v=\alpha,\qquad
 \partial c_\tau=\sum_{\sigma\succ\tau}
          [\sigma:\tau](f_{\sigma\tau})_*c_\sigma
                 \quad(\tau\ne\varnothing).
\end{equation}
Here \(v\) runs over vertices and \(\sigma\succ\tau\) means that
\(\tau\) is a facet of \(\sigma\). Multiplying column \(r\) of
these chains by \((-1)^{r(r+1)/2}\) gives the asserted cycle for
\eqref{lift:total}. The multiplier in column zero is one.

For each point in the support of \(\alpha\) take a generically
separable smooth projective alteration of its reduced closure in
\(\bar X\), using \cite[Theorem 4.1]{lift:dJ}. Make it a vertex and
lift the given coefficient to its generic point by
\eqref{lift:surj}. This proves the augmentation equation. The zero
chain allows the diagram with no nonempty faces.

\smallskip
\noindent\emph{The next column.}
Suppose the diagram has been constructed up to dimension \(r\),
with the augmentation equation and the boundary equations of
\eqref{lift:identities} in dimensions less than \(r\).
If \(r=a\) we are done. Otherwise put
\[
              s=a-r-1,\qquad b_\sigma=\partial c_\sigma
                    \in C_s(U_\sigma)\quad(\dim\sigma=r).
\]
For each \((r-1)\)-face \(\delta_0\) we have
\begin{equation}\label{lift:initial}
       \sum_{\sigma\succ\delta_0}
            [\sigma:\delta_0](f_{\sigma\delta_0})_*b_\sigma=0 .
\end{equation}
For \(r>0\) this follows by taking the boundary of the equation at
\(\delta_0\). For \(r=0\) take \(\delta_0=\varnothing\) and use
\(\partial\alpha=0\).

If all \(b_\sigma\) vanish, the construction ends. Otherwise take
the subcomplex consisting of the \(r\)-faces with \(b_\sigma\ne0\)
and all their faces. Adjoin the cone on this subcomplex with one
new last vertex \(*\). Denote its new faces by
\(\widehat\tau=\tau\cup\{*\}\), including
\(\widehat\varnothing=\{*\}\). Each old face of the subcomplex
has just one corresponding cone face. In particular the construction
can use abstract simplicial complexes from the outset.
We shall give the new faces of dimension at most \(r\) zero chains
and put the new coefficients on the faces \(\widehat\sigma\) of
dimension \(r+1\).

\smallskip
\noindent\emph{The equations to be preserved.}
Index the nonzero entries of all the \(b_\sigma\) by \(\lambda\).
Each entry specifies an \(r\)-face \(\sigma_\lambda\), a point
\(x_\lambda\in U_{\sigma_\lambda}\) of dimension \(s\), the
field \(E_\lambda=\kk(x_\lambda)\), and a coefficient
\(u_\lambda\in T_s(E_\lambda)\). In the construction an entry
may be replaced by finitely many entries over finite extensions
of its field. We keep its old point and face and require that the
sum of the corestrictions of the new coefficients equal its old
coefficient. We keep separate indices even if two of the resulting
fields or points coincide.

Process the proper faces \(\tau\) of the chosen \(r\)-faces in
increasing order of dimension, starting with \(\varnothing\).
At any stage there is for each current index \(\lambda\) a map
from \(\Spec E_\lambda\) to \(\bar U_{\sigma_\lambda}\) through
\(x_\lambda\), and to \(\bar U_{\widehat\gamma}\) for every
processed \(\gamma<\sigma_\lambda\). They agree under all face maps
already constructed. For \(\eta\leq\sigma_\lambda\) let
\(Z_\lambda(\eta)\) be the reduced closure of the joint image of
this field point in
\begin{equation}\label{lift:product}
 P_\eta=\bar U_\eta\times_k
            \prod_{\substack{\gamma\leq\eta\\\gamma\ {\rm processed}}}
                     \bar U_{\widehat\gamma}.
\end{equation}
The first coordinate is obtained by the old face map.
Each \(Z_\lambda(\eta)\) is integral and projective of dimension
at most \(s\). Its function field has a specified embedding in
\(E_\lambda\). The projection to \(P_\tau\) for \(\tau\leq\eta\)
uses the old map on the first coordinate and forgets the unused
cone coordinates. It carries the generic point of \(Z_\lambda(\eta)\)
to that of \(Z_\lambda(\tau)\).

For every facet \(\delta_0\) of the chosen \(r\)-faces and each
current image \(Z\subset P_{\delta_0}\) of dimension \(s\), maintain
the equation
\begin{equation}\label{lift:invariant}
 \sum_{\substack{\lambda:\ \sigma_\lambda\succ\delta_0\\
                   Z_\lambda(\delta_0)=Z}}
       [\sigma_\lambda:\delta_0]\,
                 \cor_{E_\lambda/k(Z)}u_\lambda=0
                      \quad\text{in }T_s(k(Z)).
\end{equation}
Before any face is processed these are exactly the point equations
of \eqref{lift:initial}. An image of smaller dimension contributes
zero to proper pushforward.

\smallskip
\noindent\emph{Adjoining one cone face.}
Fix the next face \(\tau\). Among the indices with
\(\tau<\sigma_\lambda\), group together exactly those with the same
image \(B=Z_\lambda(\tau)\) in the current \(P_\tau\). For one
such group put \(A=k(B)\) and \(t=\dim B\).
For a facet \(\delta_0\geq\tau\) any equation
\eqref{lift:invariant} meeting the group lies entirely in it.
Indeed the projection \(P_{\delta_0}\to P_\tau\) determines \(B\)
from \(Z\). It also gives the same inclusion \(A\hookrightarrow k(Z)\)
for every term of that equation, with composite to \(E_\lambda\)
equal to the specified inclusion. Consequently all these equations
together form one matrix \eqref{lift:matrix-map} over \(A\), with a
separate row for each pair \((\delta_0,Z)\).

For \(r\geq1\) we have \(t\leq s\leq a-2\), so
Proposition~\ref{lift:matrix} applies by hypothesis. For \(r=0\)
only the empty face occurs. If \(t<s\) there is no equation, and
if \(t=s\) there is a single equation with target \(T_s(A)\).
In this latter case every \(E_\lambda/A\) in the group is finite.
Its reduced geometric factors are copies of \(\bar A\), and the
geometric norm to \(\nu_0(\bar A)=\F_p\) sends each basis vector to
one. Thus the coefficient map is surjective even for inseparable
extensions. The last assertion of Proposition~\ref{lift:matrix}
applies in both cases for \(r=0\).

Choose alterations \(B_\ell\to B\) and simultaneous lifts as in
\eqref{lift:kernel}. For each \(\lambda\) in this group take one
new entry for every \(\ell\) and every field factor of
\[
                      E_\lambda\otimes_A A_\ell,
                       \qquad A_\ell=k(B_\ell).
\]
Give it the coefficient of that factor in the lifted tuple.
Their corestrictions sum to \(u_\lambda\). Entries with zero
coefficient can be retained, and for a zero tuple we may use one
alteration with zero lift. The old maps on field points extend
by restriction to the new fields. Each new field point also maps
to \(B_\ell\) through its generic point.

Take \(\bar U_{\widehat\tau}\) to be the disjoint union of these
\(B_\ell\) over all the groups, keeping the chosen copies separate.
It has dimension at most \(s\). Via \(B\subset P_\tau\) it has
maps to \(\bar U_\tau\) and to \(\bar U_{\widehat\gamma}\) for
all \(\gamma<\tau\). These maps satisfy the face identities. In
fact the identities hold on the field points used to define \(B\),
so the equalizers, closed by separatedness, contain the entire
reduced image \(B\). Composing with the maps to the old faces of
\(\tau\) gives the other required maps. On the new field points
these morphisms recover all the prescribed coordinates.

\smallskip
\noindent\emph{Preservation of the equations.}
If \(\delta_0\) does not contain \(\tau\), its product
\eqref{lift:product} has not changed. Transitivity of corestriction
and the equality for each replaced entry give \eqref{lift:invariant}
again. For \(\delta_0\geq\tau\) denote its old product by \(P^o\)
and fix one old image \(Z\subset P^o\) above \(B\). The projection
\(Z\to P_\tau\) factors through \(B\). In the component of the new
product indexed by \(B_\ell\), the new images lie in
\[
                  Z\times_B B_\ell\ \subset\ P^o\times_k B_\ell .
\]
This is a closed immersion since \(Z\subset P^o\) is closed and
\(B\) is separated. Over the generic point of \(Z\) its left hand
side is the spectrum of the finite \'etale \(k(Z)\)-algebra
\(k(Z)\otimes_A A_\ell\). Thus distinct factors give distinct
image points in the new product with those factors as residue
fields. For each old index above
\(Z\) the factor receiving a new entry is determined by
\[
       k(Z)\otimes_A A_\ell\longrightarrow
       E_\lambda\otimes_A A_\ell\longrightarrow E',
\]
where \(E'\) is its new field. All target factors occur, since
\(E_\lambda/k(Z)\) is faithfully flat. Each new image field is
finite over \(k(Z)\), so the dimension of the image is unchanged. Distinct old images stay distinct by projection,
and the different copies of \(B_\ell\) are disjoint. For \(\dim Z=s\)
the new equations are therefore precisely the equations in the
corresponding rows of \(L_{A_\ell}\), one for each target factor.
They hold by the simultaneous choice of the lifts. This verifies
the induction over the proper faces.

\smallskip
\noindent\emph{Closing the cone.}
For each final entry choose an integral projective model of its
field \(E_\lambda\). Take the reduced graph closure of the rational
maps from this model to \(\bar U_{\sigma_\lambda}\) and all the
\(\bar U_{\widehat\tau}\) for \(\tau<\sigma_\lambda\), retaining the
model itself as a factor. The graph closure has function field
\(E_\lambda\) and all face identities hold on it by separatedness.
Take a generically separable smooth projective alteration of the
graph closure and lift \(u_\lambda\) to its function field using
\eqref{lift:surj}. For each \(\sigma\) the disjoint union of the
resulting varieties with \(\sigma_\lambda=\sigma\) is
\(\bar U_{\widehat\sigma}\), of dimension \(s\). Its generic points
lie above \(X\), and their lifted coefficients define
\(c_{\widehat\sigma}\) on \(U_{\widehat\sigma}\).

The face omitting \(*\) has sign \(+1\). The pushforwards to
\(U_\sigma\) thus give \(b_\sigma\) by the repeated equalities of
corestrictions. On a new face \(\widehat{\delta_0}\) of dimension
\(r\) the sign is
\[
           [\widehat\sigma:\widehat{\delta_0}]
                          =-[\sigma:\delta_0].
\]
At this stage the product \(P_{\delta_0}\) includes
\(\bar U_{\widehat{\delta_0}}\) as a factor, and all the other
coordinates of the joint image are determined by that factor
through its face maps. Projection from the graph to this factor
identifies the image fields. Hence the signed sum of pushforwards
to \(U_{\widehat{\delta_0}}\) vanishes by \eqref{lift:invariant}
and transitivity of corestriction. This is the boundary equation
for its zero chain. All other new faces have only zero chains on
their immediate cofaces. Every old equation below dimension \(r\)
acquires only zero contributions, including at the augmentation.

All newly added schemes have dimension at most \(s=a-r-1\), as
required for faces of dimension at most \(r+1\). Each step uses
only finitely many entries and faces, and in column \(a\) each
\(c_\sigma\) belongs to \(C_0(U_\sigma)\), whose outgoing
differential is zero. This proves \eqref{lift:identities} and hence
the theorem.
\end{proof}

\begin{remark}\label{lift:open}
Let \(\bar C\) be a smooth projective integral \(k\)-curve,
\(\bar X\to\bar C\) a projective morphism, and
\(X=\bar X\times_{\bar C}V\) for an open \(V\subset\bar C\). All products, images, graph closures and
alterations above are formed in projective schemes over \(k\).
Every time a boundary \(b_\sigma\) is taken, it is computed on
\(U_\sigma=\bar U_\sigma\times_{\bar C}V\). Proper pushforward
commutes with this open restriction. Thus any extra boundary of
a chain over \(\bar C-V\) imposes no condition on the construction.
The face maps and their identities nevertheless hold over all of
\(\bar C\). They can be restricted, together with the equations
on \(V\), to the henselization at a closed point \(v\in V\).
Indeed the restrictions to the pointed \'etale neighbourhoods of
\(v\) commute with residue and proper pushforward. Passing to
the filtered direct limit on chains preserves the equations.
Here a point of the generic fibre has index one plus its relative
dimension, and a point of the closed fibre has its dimension over
\(\kk(v)\).
\end{remark}

\section{Realizing diagrams by intersections of divisors}\label{emb:section}

We will have a finite diagram of projective schemes with proper maps
to a fixed scheme. To cut by hypersurfaces we need a single smooth
ambient scheme in which the face maps are induced by closed immersions.
We allow projective bundles and blowups on the individual terms, since
their pushforwards induce isomorphisms on Kato homology.

Koll\'ar \cite[Theorem 1]{emb:Kollar} realizes a prescribed simplicial
complex as a dual complex. For an arrangement already embedded in a
smooth variety, blowing up all its members is a case of the wonderful
compactification construction \cite[Theorems 1.2 and 1.3]{emb:Li}.
Here we have to construct the arrangement from the given morphisms
and keep track of the maps on all its intersections. We give the
construction over the ground field, including when it is finite.

\begin{theorem}\label{emb:realization}
Let \(\Sigma\) be a finite abstract simplicial complex, including the
empty face. Over any field \(k\), give projective schemes
\(\bar U_\sigma\) for \(\sigma\in\Sigma\), with
\(\bar U_\varnothing=\bar X\), and morphisms
\(\bar f_{\tau\sigma}:\bar U_\tau\to\bar U_\sigma\) for
\(\sigma\subseteq\tau\), respecting identities and compositions.
Let \(X\subseteq\bar X\) be open and suppose that all
\(U_\sigma=\bar U_\sigma\times_{\bar X}X\), including \(X\), are
smooth over \(k\). Write \(f_{\tau\sigma}\) for the restricted maps.

There is a smooth scheme \(W\), projective over \(X\), obtained from
\(X\times\PP^N\) by blowups in smooth closed centres, and a strict
normal crossings divisor \(D=\bigcup_{\sigma\ne\varnothing}D_\sigma\)
on \(W\). Each label denotes a smooth divisor, possibly disconnected
or empty. Distinct labels can meet only in a flag
\(\lambda=(\sigma_0\subsetneq\cdots\subsetneq\sigma_r)\). For each
such flag the scheme intersection admits a morphism
\begin{equation}\label{emb:flags}
 D_\lambda=\bigcap_{i=0}^rD_{\sigma_i}
       \xrightarrow{\ q_\lambda\ } U_{\sigma_r}
\end{equation}
which is a composite of projective bundles of positive rank vector
bundles and blowups in smooth centres of positive codimension.
In particular \(D_\lambda\ne\varnothing\) exactly when
\(U_{\sigma_r}\ne\varnothing\). For a nonempty subflag \(\mu\subseteq
\lambda\), the closed immersion \(i_{\lambda\mu}:D_\lambda\to D_\mu\)
satisfies
\begin{equation}\label{emb:compatibility}
    q_\mu i_{\lambda\mu}
       = f_{\max\lambda,\max\mu}\,q_\lambda .
\end{equation}
The same equality holds for the empty subflag with
\(D_\varnothing=W\), \(q_\varnothing:W\to X\) and
\(\max\varnothing=\varnothing\).
The integer \(N\) can be made arbitrarily large.
\end{theorem}

\subsection{Compatible projective embeddings}

We first work on the projective schemes, allowing singularities
everywhere. All unions of closed subschemes are defined by intersections
of ideals. An upper set of faces contains every coface of each of its
members. A strict coface of \(\tau\) is a face strictly containing
\(\tau\).

Suppose given projective schemes \(V_\tau\) on an upper set \(I\)
with compatible closed immersions from cofaces to faces. Suppose also
that ample line bundles \(L_\tau\) are given, with identifications
under restriction satisfying the composition law. We use the following
induction hypothesis inside each \(V_\tau\). For any upper set of
strict cofaces, the structure sheaf of their union is the equalizer
of the restrictions along the face maps. In other words, a section
is a tuple agreeing under all the restrictions, with sheaves pushed
forward to \(V_\tau\). Two such unions intersect in the union
indexed by the intersection of their index sets. The empty union
is empty.

\begin{lemma}\label{emb:linear}
For a further compatible system of line bundles \(M_\tau\) on the
diagram, the bundles \(B_\tau=L_\tau^{\otimes n}\otimes M_\tau\)
for \(n\) sufficiently large give compatible closed immersions into
one projective space, pulling back the hyperplane bundle with its
given identifications. In this space the equalizer and intersection
assertions hold for the unions \(Y_J\) indexed by all upper sets
\(J\subseteq I\).
\end{lemma}

\begin{proof}
Take \(n\) large enough that every \(B_\tau\) is very ample and,
for each union \(Z\) in the induction hypothesis,
\(\mathcal I_{Z/V_\tau}\otimes B_\tau\) is generated by global
sections and has vanishing first cohomology. These are finitely
many applications of Serre vanishing and generation by ample twists
\cite[Tag 01XO]{Nagata}.
Tensoring the equalizer with an invertible sheaf preserves it. Thus,
writing \(H_\tau=H^0(V_\tau,B_\tau)\), we have surjections
\[
      H_\tau\longrightarrow
          \varprojlim_{\delta\supsetneq\tau} H_\delta .
\]
Here the target is zero when there are no strict cofaces. Choose a
linear section of each surjection and write \(E_\tau\) for the kernel
of the surjection. Starting with maximal faces, a compatible tuple is
specified uniquely by the successive choices in the kernels, added
to the chosen lifts of the values already prescribed. The same rule
on every upper set gives
\begin{equation}\label{emb:blocks}
 H=\varprojlim_{\tau\in I}H_\tau=\bigoplus_{\delta\in I}E_\delta,
 \qquad
 H_\tau=\bigoplus_{\delta\supseteq\tau}E_\delta ,
\end{equation}
with restriction given by coordinate projection. In particular the
evaluation maps from \(H\) induce the required closed immersions
in the space of lines in \(H^\vee\). They agree as morphisms, with
the prescribed identifications of the evaluating line bundles.

The union \(Y_J\) lies in the linear subspace of lines in
\(\bigoplus_{\delta\in J} E_\delta^\vee\). For \(\tau\notin J\),
the equations of this subspace restrict in \(H_\tau\) to the
kernel of restriction to the tuple on
\(\{\delta\in J:\delta\supsetneq\tau\}\), by \eqref{emb:blocks}.
These are precisely the sections vanishing on the corresponding
union inside \(V_\tau\). They generate its twisted ideal, so that
\[
       V_\tau\cap Y_J =
       \bigcup_{\substack{\delta\in J\\\delta\supsetneq\tau}}V_\delta
\]
as schemes. In this equality the inclusion from right to left also
uses the compatibility of the embeddings.

Add the members of any upper set in an order putting strict cofaces
first. The exact sequence for a union of two closed subschemes
\[
 0\to\cO_{A\cup B}\to\cO_A\oplus\cO_B
                   \xrightarrow{\ \mathrm{difference}\ }\cO_{A\cap B}\to0
\]
and the displayed intersection formula give the equalizer assertion
at every step. Now take \(A=Y_{J_1}\), \(B=Y_{J_2}\).
The difference of restrictions to \(Y_{J_1\cap J_2}\) is also
surjective as a sheaf map. By the equalizer assertion its kernel
is \(\cO_{Y_{J_1\cup J_2}}\), since the two tuples then give a
single compatible tuple. Thus the closed immersion
\(Y_{J_1\cap J_2}\to A\cap B\) is an isomorphism.
\end{proof}

Compatible morphisms on the members of \(J\) glue to a morphism
on \(Y_J\). Indeed the maps on spaces agree on intersections and
the cover is finite and closed. On the inverse image of each
affine open of the target, the equalizer glues the ring maps.
This observation also applies to the graph of the glued morphism.

We construct
\[
       V_\sigma=\bar U_\sigma\times\PP^{N_\sigma},
       \qquad p_\sigma:V_\sigma\to\bar U_\sigma ,
\]
in an order putting strict cofaces first, ending with the empty face.
At a new face \(\sigma\) choose a very ample bundle \(A_\sigma\)
on \(\bar U_\sigma\). Apply Lemma~\ref{emb:linear} to its strict
cofaces with
\[
             M_\tau=(\bar f_{\tau\sigma}p_\tau)^* A_\sigma^{-1}.
\]
The resulting union maps to \(\bar U_\sigma\) by gluing the maps
\(\bar f_{\tau\sigma}p_\tau\). Its graph is closed in the product
with the projective space since \(\bar U_\sigma\) is separated.
Use a linear inclusion into a larger projective space if needed
so that every strict coface has codimension at least two at every
point of the smooth open under consideration. For an empty union
one simply chooses \(N_\sigma\). The equalizer and intersection
assertions persist under a closed immersion of the union, since
sums and intersections of its subideals can be computed in the
quotient defining the union.

Replace the line bundles on \emph{all} previously constructed faces
by their common \(n\)-th powers, with the same exponent as in
Lemma~\ref{emb:linear}. Set
\(L_\sigma=A_\sigma\boxtimes\cO(1)\). Its restriction on each
strict coface is the prescribed \(L_\tau^{\otimes n}\), since the
two twists by \(A_\sigma\) cancel, with compatible identifications.
This proves the induction hypothesis for the next step. In particular
inside \(V_\varnothing=\bar X\times\PP^N\) we have
\begin{equation}\label{emb:intersections}
        V_\sigma\cap V_\tau= V_{\sigma\cup\tau},
\end{equation}
using the empty scheme for a union of labels that is not a face.
Indeed the principal upper sets of \(\sigma,\tau\) intersect in
the principal upper set of their union if it exists. All projections
to the original diagram commute with these inclusions.

\subsection{Simultaneous coordinates and blowups}

Restrict now to \(X\times\PP^N\), retaining the notation \(V_\sigma\)
for the restricted schemes. All these schemes are smooth. The
equalizers persist under this restriction and under field extension,
by flatness. We show that the whole arrangement is given locally
by coordinate subspaces in one system of parameters.

Work at a closed point \(x\) after base change to \(\bar k\).
By \eqref{emb:intersections} the faces through it are the subsets
of a single face \(S\), their union. We claim that there are blocks
of parameters \(z_\delta\), possibly empty, such that
\begin{equation}\label{emb:coordinates}
  \widehat{\cO}_{V_\sigma,x}
      =\bar k[[z_\delta:\sigma\subseteq\delta\subseteq S]]
                 \qquad(\sigma\subseteq S),
\end{equation}
and each restriction retains the indicated blocks and sets all
other variables equal to zero.

Start with parameters on \(V_S\). Assume the assertion for the
strict cofaces of \(\sigma\) through \(x\). The completed local
ring of their union is the inverse limit of their completed local
rings. This follows from the equalizer, since completion is exact
on finite modules over the ambient Noetherian local ring. The limit
is the power series ring in the blocks \(z_\delta\) with
\(\sigma\subsetneq\delta\subseteq S\), modulo the monomials that
occur in none of the coface rings. Indeed the cofaces retaining a
given monomial, when nonempty, have a largest member, the intersection
of the labels of its variables, or \(S\) for the constant monomial.
The coefficient is therefore the same in all of them. Conversely
one such coefficient for every surviving monomial specifies a
compatible tuple of series. No variable is killed in this quotient,
so these variables form a basis of its cotangent space.

Lift the variables to the local ring of \(V_\sigma\) at \(x\).
This can be done in the ordinary local rings throughout the
induction. For a variable already chosen, take its germ on the
cofaces that retain it and zero on the others. These germs agree
by induction, and the equalizer gives a germ on the union.
The map of cotangent spaces onto that of the union is surjective,
with kernel the image of the ideal of the union. Complete the
lifts to a regular system of parameters by elements \(z_\sigma\)
in this ideal. Smoothness gives \eqref{emb:coordinates}, with the
claimed restrictions. Continuing to the empty face proves the claim.
In the ambient local ring each ideal is generated by the omitted
parameters, since this holds after faithfully flat completion.
Shrinking around \(x\), the parameters thus give simultaneous
\'etale coordinates over \(\bar k\).

\begin{proof}[Completion of the proof of Theorem~\ref{emb:realization}]
In \(V_\varnothing\) blow up the strict transforms of all the
nonempty faces in the same order as before, omitting empty centres.
Write \(D_\sigma\) for the final strict transform of the exceptional
divisor at step \(\sigma\). We verify the geometry of these blowups
using the affine charts of \cite{Nagata}.

At each step the previous exceptional divisors are coordinate
hyperplanes. Each remaining member of the arrangement is a coordinate
subspace defined using none of the exceptional coordinates. Two
remaining members intersect in the transform of their common
intersection in \eqref{emb:intersections} if its label is still
unprocessed, and are disjoint otherwise. In particular every other
remaining member meeting the next centre \(Z\) contains \(Z\), since
an intersection strictly smaller than \(Z\) would already have been
processed.

These statements hold initially by \eqref{emb:coordinates}. Write the
ideal of \(Z\) as \((x_i:i\in I)\) in a coordinate chart. On the
chart indexed by \(a\in I\) use \(x_a\), the ratios \(x_i/x_a\)
for \(i\in I-\{a\}\), and the coordinates outside \(I\). The new
exceptional equation is \(x_a=0\). A member containing \(Z\) with
equations indexed by \(J\subsetneq I\) has empty strict transform
in this chart if \(a\in J\). Otherwise its transform has equations
\(x_j/x_a=0\) for \(j\in J\). Thus two members with
\(J_1\cup J_2=I\) have been separated, and for a proper union of
the two index sets the intersection is the strict transform of the
old intersection. Previous exceptional equations are unchanged.
At a point of a chart one can translate the free coordinates by
their values, discarding the members missing that point. This proves
the induction and shows that incomparable exceptional labels are
disjoint, since the later centre misses the earlier divisor in
that case. The checks over \(\bar k\) give smoothness and the
expected codimensions of all labelled intersections over \(k\).
Consequently the local equations of the labelled divisors through
any point are part of a regular system of parameters there. This
gives strict normal crossings over \(k\).

We verify the factorization of \eqref{emb:flags}, including
nonemptiness. Just before processing \(\sigma\) its centre \(Z\)
is obtained inside \(V_\sigma\) by blowing up precisely its strict
cofaces in the indicated order. Indeed each earlier centre either
lies in the then current transform of \(V_\sigma\) or misses it.
In the former case the chart calculation restricts to the blowup
of that transform, and the exceptional divisor restricts to the
exceptional divisor of this blowup. This remains true at subsequent
steps by the same calculation. The arrangement of strict cofaces
inside \(V_\sigma\) has the same intersection and coordinate
properties, with fewer members.

Induct on the number of members, starting with the ambient scheme
alone. For a flag with least member \(\sigma\), the other members
cut out on \(Z\) the flag intersection of this smaller arrangement,
or all of \(Z\) if the flag has length one. By induction it maps
to \(V_{\max\lambda}\) by the asserted operations. When \(Z\) is
blown up, the new flag intersection is the restriction to this
locus of the projective bundle of normal directions of \(Z\).
This follows also from the chart, since all old exceptional
equations are outside \(I\). Each subsequent centre meets the
current flag intersection transversely or misses it. Its effect
on that intersection is therefore a blowup along a smooth centre
of the same positive codimension as in the ambient scheme.
In particular none of these steps erases a component. Composing
with \(p_{\max\lambda}\) gives \(q_\lambda\). All the maps to
\(V_{\max\lambda}\) are factorizations of the original blowdown
to \(V_\varnothing\). The closed immersions \(V_\tau\to V_\sigma\)
and their compatibility with the projections \(p_\sigma\) give
\eqref{emb:compatibility}, also when the largest member is deleted.
Projectivity over \(X\) follows at every step. Linear enlargement
at the empty face allows any sufficiently large \(N\).
\end{proof}

The map \(q_\lambda\) gives a bijection on connected components,
also after extension of the ground field. Indeed a connected smooth
scheme is integral, and the operations in \eqref{emb:flags} preserve
integrality and surject onto the base. Thus when all nonempty faces
carry geometrically integral schemes the geometric dual complex of
\(D\) is the barycentric subdivision of \(\Sigma\).

\begin{corollary}\label{emb:henselian}
Suppose \(\bar X\) is projective over a projective integral
\(k\)-curve \(\bar C\), and \(X\) is its inverse image over a smooth
open \(U\subseteq\bar C\). Assume the smoothness over \(k\) in
Theorem~\ref{emb:realization} and flatness of \(X\to U\). Let
\(R=\cO_{U,v}^{\henc}\) at a closed point \(v\in U\). Then \(W_R\)
is regular, projective and flat over \(R\), and \(D_R\) is a strict
normal crossings divisor on it. Equations \eqref{emb:flags} and
\eqref{emb:compatibility} persist, with regular centres in the
factorizations. The maps \(q_{\lambda,R}\) induce bijections of
connected components preserving dominance over \(\Spec R\).
Some labels may be empty over \(R\), and vertical components of
the divisor are allowed.
\end{corollary}

\begin{proof}
The map \(\Spec R\to U\) is a limit of pointed \'etale
neighbourhoods. It is flat and its fibres have local rings which
are separable algebraic field extensions. After base change the
local maps are flat with field fibres at each point. A regular
system of parameters therefore remains a regular system of
parameters, by flatness and generation of the maximal ideal.
This applies to the ambient scheme, the centres and every
intersection. Flat base change preserves the blowups, their
regular immersions and conormal bundles, and the intersections.
The restricted \(V_\sigma\), their blowups and the labelled
intersections are projective over \(U\) before this base change.

Each connected component of a regular Noetherian scheme is integral.
On one such component a projective bundle is integral and a blowup
in positive codimension is integral and surjective. This proves
the component statement and preserves dominance over the base.
Every component of \(X_R\) dominates the base by flatness, hence
the same is true of \(W_R\). Its local rings are torsion free over
the discrete valuation ring \(R\), which proves flatness.
\end{proof}

\subsection{Pushforward along the modifications}

We return to a finite field \(k\) of characteristic \(p\).
For \(Y\) of finite type over \(k\), or over the ring \(R\) of
Corollary~\ref{emb:henselian}, write
\[
    C_i(Y)=\bigoplus_{\pdim\kk(y)=i} T_{i,m}(\kk(y))
\]
with the residue differential, allowing any finite level \(m\).
Over \(k\) this is \(\KC^{(0)}_\bullet(Y;m)\). Over \(R\) the
index on the special fibre is dimension over the residue field, and
on the generic fibre it is dimension over \(\Frac R\) plus one.
These conventions apply also on open subschemes.

We use localization and proper pushforward. For the henselian base
these operations can equivalently be computed at the pointed
\'etale neighbourhoods. A finite diagram of finite presentation
with its proper arrows descends to such a neighbourhood, and the
complexes there give the complex over \(R\) by filtered direct limit.
Indeed the points on the generic fibre split according to their
finite separable constants, the coefficients commute with the
resulting field unions, and vertical terms away from the chosen
point disappear on shrinking. Residues and proper pushforwards
commute with the transition maps by \'etale base change.

\begin{lemma}\label{emb:line}
For any field \(F\) of characteristic \(p\) and finite \(p\)-rank \(b\),
the sum of the finite residues is an isomorphism
\[
 T_{b+1,m}(F(t))\ \simeqq\
         \bigoplus_{z\in(\A^1_F)_{(0)}}T_{b,m}(\kk(z)).
\]
Consequently pushforward on \(C_\bullet\) is a quasi-isomorphism
for projective bundles and for blowups in regularly immersed
centres of positive codimension.
\end{lemma}

\begin{proof}
Over \(\bF\), factorization of rational functions and divisibility
of the constants give an isomorphism of \(G_F\)-modules
\[
  \bF(t)^\times/\bF(t)^{\times p^m}
      \ \simeqq\ \bigoplus_{a\in\bF}\La_m,\qquad
  g\longmapsto\bigl(\ord_{t=a}(g)\bmod p^m\bigr)_a .
\]
The inverse sends the basis vector at \(a\) to \(t-a\).
Apply \(H^1(G_F,\nu_{b,m}(F_s)\otimes_{\La_m} -)\).
The orbits on the right are the closed points of the affine line,
with one basis vector for each \emph{reduced} geometric point.
By \eqref{relativeH} and Lemma~\ref{lem:functor} the resulting
isomorphism is the asserted residue map. This includes inseparable
closed points. Continuous cohomology commutes with the direct sums.

Filter \(C_\bullet(Y\times\A^1)\) by the index of the image point
on \(Y\), using the subcomplexes where that index is at most \(b\).
In the quotient for \(b\), each point of index \(b\) contributes the
preceding two term complex over its residue field in degrees \(b+1,b\).
Indeed the differential preserving the image point is computed on
the affine line over that point, by localization at the generic
point of its closure. The filtration is finite, so the complex is
acyclic. Iteration gives the same assertion for every affine space
of positive dimension. Localizing at a hyperplane in a trivial
projective bundle gives a quasi-isomorphism by inclusion of that
hyperplane. Induction down to a section and composition with the
projection prove the claim for the pushforward. A finite
stratification trivializing the bundle and localization prove the
general case. For a blowup the exceptional divisor is a projective
bundle over the centre, and the open complements are isomorphic.
Compare the localization sequences by proper pushforward.
\end{proof}

\subsection{The augmentation and repeated simplices}

For a diagram on a face poset \(\mathcal P\) as in
Lemma~\ref{lift:subdivision}, write \(B(\mathcal P,U)\) for
the double complex of \eqref{lift:total}, with \(C_\bullet\)
as above. Thus deletion of member \(i\) in column \(r>0\) has
sign \((-1)^{r-i}\), and the vertical differential has sign
\((-1)^r\). The augmentation uses the proper pushforwards from
the vertices and is zero on the positive columns.

\begin{lemma}\label{emb:subdivision}
The subdivision comparison of Lemma~\ref{lift:subdivision} holds
over \(R\) and at every finite level \(m\), with the same
augmentation and the same dimension bound on the original
projective schemes.
\end{lemma}

\begin{proof}
In the filtration by largest simplex the relative chains of a
subdivided \(r\)-simplex modulo its boundary can first be taken
over \(\Z\). The sign convention is conjugate to the usual one by
multiplication by \((-1)^{j(j+1)/2}\) in column \(j\).
The signed sum of the maximal flags is an integral fundamental
chain, since each top simplex occurs with coefficient \(1\) or
\(-1\) and the orientations agree along interior facets.
The resulting comparison from \(\Z[r]\) is a homotopy equivalence:
its cone is a bounded acyclic complex of free abelian groups and
splits. Tensoring with \(C_\bullet(U_\sigma)\) therefore preserves
the comparison over either base. All face maps retaining the largest
simplex are identities on this coefficient complex, so the filtration
argument applies verbatim. The formula on vertices and the dimension
bound are independent of the coefficients and of the base change.
\end{proof}

\begin{proposition}\label{emb:transfer}
In Theorem~\ref{emb:realization} over a finite field, or after
the base change of Corollary~\ref{emb:henselian}, form the double
complex of intersections
\[
        E_{r,s}=\bigoplus_{|\lambda|=r+1} C_s(D_\lambda),
                           \qquad r,s\geq0 .
\]
There is a zigzag of quasi-isomorphisms over \(C_\bullet(X)\)
\begin{equation}\label{emb:zigzag}
 C_\bullet(D)\ \longleftarrow\ \Tot E
 \ \longrightarrow\ \Tot B(\operatorname{sd}\Sigma,U_{\max})
 \ \longleftarrow\ \Tot B(\Sigma,U).
\end{equation}
Here \(\operatorname{sd}\Sigma\) denotes the complex of strict flags
of nonempty faces, \(|\lambda|\) the number of labels in a flag,
and \(U_{\max}\) the assignment \(\lambda\mapsto U_{\max\lambda}\).
In the henselian case all entries denote the base changes to \(R\).
For an original poset \(\mathcal P\) with repeated vertex sets,
first subdivide the diagram on the projective schemes and use
\(\Sigma=\operatorname{sd}\mathcal P\) in the construction. In either
case the image of the original augmentation in each
\(H_i(C_\bullet(X))\) equals the image of proper pushforward from
\(H_i(C_\bullet(D))\).
\end{proposition}

\begin{proof}
In the complex of intersections use the alternating sum of
the closed immersions \(i_{\lambda\mu}\) for deletion of one
label, in increasing flag order and with the signs just specified.
The left arrow is the augmentation of this closed cover.
For a fixed point of \(D\), the labels through it form a nonempty
flag. Its summand in the augmented horizontal row is the augmented
chain complex of the full simplex on these labels with the given
point coefficient. Indeed the closed immersions preserve the point
and its residue field, so every incidence map there is the identity
with the incidence sign. Appending the last vertex when absent and
using zero when it is present contracts this complex. This computes
the row even when one label groups several disjoint components.
Taking total complexes proves the first comparison.

The rightward arrow is the sum of the \((q_\lambda)_*\).
Equation \eqref{emb:compatibility} and functoriality of proper
pushforward give commutation with the horizontal maps. In particular,
on deleting the maximum, a point with image of smaller dimension
in \(U_{\max\mu}\) contributes zero on both sides. Otherwise the
two composites are the same corestriction by transitivity.
Every column map is a quasi-isomorphism by Lemma~\ref{emb:line},
hence so is the total map. The remaining arrow is
Lemma~\ref{emb:subdivision}. All augmentations commute by
\eqref{emb:compatibility} for the empty subflag and by the vertex
formula for subdivision. If two original simplices have the same
vertices, they give distinct vertices in the first subdivision.
The second subdivision in \eqref{emb:zigzag} then records the
actual divisor intersections. This proves the assertion with all
repetitions retained.
\end{proof}

\section{Projective schemes over a finite field and over a henselian curve}
\label{proj:section}

We now pass from fields to schemes. The two statements below have
the same proof in positive degrees. A horizontal component over a
henselian local ring contributes nothing in degree zero. It is
precisely this distinction that allows the closed fibre to have
arbitrary singularities.

\begin{theorem}\label{ff:projective}
Let \(Y\) be smooth and projective over a finite field of
characteristic \(p\). Evaluation on arithmetic Frobenius, summed
on each connected component, gives a quasi-isomorphism
\[
           \KC^{(0)}_\bullet(Y;m)\longrightarrow
                  \La_m[\pi_0(Y)][0].
\]
\end{theorem}

\begin{theorem}\label{loc:projective}
Let \(R=R_v\). For every regular projective flat \(R\)-scheme
\(Y\) the complex \(C_\bullet(Y)\) with coefficients \(\La_m\)
is acyclic. In particular the vertical residues give a
quasi-isomorphism
\[
        \KC^{(1)}_\bullet(Y_{H_v};m)
          \longrightarrow \KC^{(0)}_\bullet(Y_{\kk(v)};m),
\]
where the residue from relative degree \(i\) is multiplied
by \((-1)^i\).
\end{theorem}

We write \(C_i(Y)=\bigoplus_{\pdim\kk(y)=i} T_{i,m}(\kk(y))\)
as in Section~\ref{emb:section}. In this section \(Y\) is projective
over a finite field or over \(R\). A regular such scheme is a disjoint
union of integral regular components. A component over \(R\) either
lies in the closed fibre or is flat, since its local rings are then
torsion free over \(R\). We call a component over a finite field,
including one lying in the closed fibre, \emph{vertical} and a flat
component over \(R\) \emph{horizontal}. In both cases dimension means
total dimension. For a regular \(Y\) put
\[
         L(Y)=\F_p[\{\text{vertical connected components of }Y\}].
\]
For a proper map the corresponding map on \(L\) sends a generator
to the component containing its image if that component is vertical,
and to zero otherwise.

\subsection{Passage to the henselization}

\begin{lemma}\label{lem:spread}
Let \(\YY/R_v\) be integral, regular, proper and flat. When the morphism is projective we may retain a chosen
projective embedding in the spreading out below. A cycle in
\(C_i(\YY)\) comes from a cycle on a smooth integral
\(k\)-variety \(Y_U\) proper and flat over a connected pointed
\'etale curve neighbourhood \((U,u)\to(C,v)\), where
\(\kk(u)=\kk(v)\). Its pullback along the selected map
\(\Spec R_v\to U\) is \(\YY\), and \(\dim Y_U=\dim\YY\).
\end{lemma}
\begin{proof}
Use finite presentation and the limit description of \(R_v\)
to spread the scheme and its proper flat morphism
\cite[\S8 and \S11]{EGA}, \cite[Chapter 32, \S\S8, 10, 13]{Nagata}.
We shrink pointed neighbourhoods
freely. The local rings at the points over the distinguished
closed fibre become the given regular local rings after passage
to the corresponding localizations of the henselian base change.
Regularity descends by faithful flatness at these points.
As \(k\) is perfect, the nonsmooth locus over \(k\) is closed
and misses that fibre. Its image in \(U\) is closed by properness.
After shrinking, the total space is smooth and we can retain its
unique component over the given integral henselian model. The
dimension assertion follows from flatness over a curve and the
dimension of the generic fibre.

For clarity, the complex on \(\YY\) is the filtered direct limit
of the complexes on these neighbourhoods with \'etale restriction.
Vertical points over the distinguished point are unchanged, and
a finite collection of other vertical points disappears after
shrinking. On the generic fibre, finite equations of a support
descend to a finite separable stage. For a fixed point field the
factors after extension of constants stabilize in number because
the separable constant field is finite. Their fields are filtered
unions of the corresponding finite stages. Symbols and continuous
cocycles, as well as their finite relations, commute with this
limit. Normalization and the unramified residue formula give
compatibility of the differentials. These observations also show
directly that once the finitely many entries of a chain descend,
the equation saying its boundary vanishes holds at a further stage.
\end{proof}

In particular any such regular model, near a specified point, is
obtained from a smooth \(k\)-scheme by localizations and ind-\'etale
base change. In the projective case we spread the closed immersion
into projective space, descending finitely many homogeneous equations.
For a vertical component no spreading is needed.

\subsection{The two ends of the complex}

Work first with \(m=1\). The degree zero group of a regular
projective \(Y\) is \(H_0(C_\bullet(Y))=L(Y)\), naturally for
proper maps. On a vertical integral component this follows from
reciprocity on curves. More explicitly, the sum of Frobenius
values kills every boundary, by applying Brauer reciprocity on
the normalization of each curve. Any two closed points lie on
a common smooth integral projective curve if the component has
positive dimension. For dimension at least two take successive
sufficiently ample hypersurfaces through the two points with
nonzero prescribed first derivatives, using \cite[Theorem 1.2]{surf:Poonen}.
Over the full constant field geometric connectedness is preserved
at each cut, by Serre duality and vanishing for sufficiently large
twists. Brauer reciprocity on the curve realizes the difference
of the two generators as a boundary. On a single finite point
there is just one generator.

On a horizontal integral component \(Y\) every closed point \(x\)
lies on a horizontal integral curve finite over \(R\). In
\(\cO_{Y,x}\) complete a uniformizer of \(R\) to a system of
parameters and take a minimal prime over the ideal generated by
the other parameters. By the regular sequence property this gives
a one dimensional branch on which the uniformizer is nonzero.
Its closure is the desired curve by the dimension formula,
properness and quasi-finiteness. Its normalization is finite and
is the spectrum of a henselian discrete valuation ring, since it
is integral and finite over \(R\). Cupping an unramified character
with a uniformizer realizes any character of its residue field.
Transfer between finite fields preserves the Frobenius value, so
the generator at \(x\) is a boundary. The same transfer rule
proves the asserted naturality.

\begin{lemma}\label{proj:top}
If \(Y\) is integral regular and proper over a finite field or
integral regular proper and flat over \(R\), and \(d=\dim Y>0\),
then the first differential
\[
      T_d(k(Y))\longrightarrow
              \bigoplus_{x\in Y^{(1)}}T_{d-1}(\kk(x))
\]
is injective. Here \(k(Y)\) denotes the function field in either
case.
\end{lemma}

\begin{proof}
For a curve over a finite field use Brauer reciprocity. A
horizontal curve is finite over \(R\), so the assertion there is
the local invariant formula. Suppose \(d\ge2\) and let the class
have all residues zero. At each nongeneric point \(x\) put
\(S=\cO_{Y,x}^{\henc}\), \(c=\dim S\). This is an excellent regular
local ring. A regular system of parameters \(t_1,\ldots,t_c\)
together with lifts \(b_1,\ldots,b_{d-c}\) of a residue \(p\)-basis
gives a basis of \(\Omega_S^1\) by taking their differentials.
Indeed on a smooth model this follows from the cotangent sequence,
the dimension count and Nakayama's lemma. The assertion persists
under the localizations and ind-\'etale maps of Lemma~\ref{lem:spread}.
In particular \(\pdim\Frac S=d\).

The class on \(\Frac S\) has zero residues, since localization
and \'etale restriction preserve the residue maps. Shiho's Gersten
theorem \cite[Theorem 5.2, \(q=1,\ i=N=d\)]{Shiho} puts it in
the image of \(H^1_{\et}(S,\Omega^d_{\log})\). By
\cite[Proposition 2.10]{Shiho} and affine vanishing for the
quasi-coherent sheaf \(\Omega^d\), it is represented by a regular
top form on \(S\). Here all top forms are closed. We use
\(1-C\) in place of Shiho's \(C-1\), with the same image.
Written in the
logarithmic volume basis of \(b,t\), its coefficient is divisible
by \(t_1\cdots t_c\), hence is an Artin--Schreier difference in
\(S\) because \(c>0\). Thus the class vanishes on \(\Frac S\)
by \eqref{cartier}.

Each valuation in Theorem~\ref{det:main} in the vertical case,
or Lemma~\ref{det:local} in the horizontal case, has a nongeneric
centre on \(Y\) by properness. The map from the local ring to
the henselized valuation ring extends to \(S\) and is injective.
For the latter assertion each pointed connected \'etale
neighbourhood, shrunk about its marked point, is integral and
has a field as generic fibre over the local base. The map is
injective after passage to that fibre. Thus the class vanishes
in all the required henselizations, which proves the lemma.
\end{proof}

\subsection{A transverse auxiliary divisor}

Let \(Y\) be integral regular projective of dimension \(d\ge2\)
over one of the two bases, flat if the base is \(R\). Let
\(B=\bigcup_{i\in I}B_i\) be a strict normal crossings divisor.
We can group mutually disjoint components under one label. For
a set \(J\) of distinct labels put \(Y_J=\bigcap_{j\in J}B_j\)
and \(Y_\varnothing=Y\). Each nonempty \(Y_J\) is regular of pure
dimension \(d-|J|\).

\begin{lemma}\label{proj:cut}
After fixing a projective embedding there is a hypersurface
section \(A\) of arbitrarily high degree with the following
properties on every connected component \(S\) of every \(Y_J\).
\begin{enumerate}
\item The section is transverse on \(S\), in the sense that the
intersection is empty or is a regular divisor on \(S\).
\item If \(S\) is horizontal, the intersection is flat over \(R\).
In particular a horizontal curve is missed.
\item If \(S\) is vertical of dimension zero, the section misses it.
If \(S\) is vertical of positive dimension, the section meets every
geometric component. For \(\dim S\ge2\) the section on each
geometric component is geometrically connected.
\end{enumerate}
In particular the induced intersections with the \(B_i\) on \(A\)
give a strict normal crossings divisor.
\end{lemma}
\begin{proof}
Over \(R\) work first in the special fibre, and over a finite
field work on the whole scheme. Choose a common stratification
by finitely many disjoint smooth locally closed subschemes over
the finite field, refining the reduced traces of all \(S\) and
their irreducible components. Such a stratification follows by
successively taking smooth dense opens of the remaining components.
Require the hypersurface to be transverse to each stratum, including
avoidance on the zero dimensional strata. At a closed point of a
stratum of dimension \(b\), the forbidden first jets have relative
measure \(\#\kk(x)^{-(b+1)}\). The product of the allowed measures
is positive, by convergence of the zeta product of each stratum at
\(b+1\). Poonen's theorem with local conditions
\cite[Theorem 1.3]{surf:Poonen} applies to these finitely many
smooth strata. Over \(R\) lift the resulting homogeneous polynomial.

At a closed point of intersection the differential along the
stratum is nonzero. Thus the equation is part of a regular system
of parameters on \(S\). Regularity at all points follows by
specialization to closed points and localization. On each horizontal
\(S\) the section contains no component of the special fibre.
Since this fibre is Cohen--Macaulay, the uniformizer and the
section form a regular sequence at the intersection. Permuting
them proves flatness of the cut. Properness shows that a horizontal
curve, whose special fibre was missed, is missed altogether.
The local parameter criterion applied also on each \(Y_J\)
gives the normal crossings assertion.

For positive dimensional vertical \(S\) ampleness gives nonemptiness
on every geometric component. On such a component \(S'\) of
dimension at least two, Serre duality and Serre vanishing give
\(H^j(S',\cO_{S'}(-A))=0\) for \(j=0,1\) once the degree is large.
It follows that the sections of \(\cO\) on the cut are exactly
the constants. This proves geometric connectedness. The same proof
applies simultaneously to a finite disjoint union of regular
projective components of the given dimension in a common embedding.
One uses the union of their finite stratifications and takes the
degree large enough for all of them. Thus the lemma can be iterated
even when a section is disconnected.
\end{proof}

\subsection{Lifting residues along the strata}

\begin{proposition}\label{proj:residues}
For \(Y,B\) as in Lemma~\ref{proj:cut} the pushforward
\[
               H_{d-1}(C_\bullet(B))\longrightarrow
                              H_{d-1}(C_\bullet(Y))
\]
is zero modulo \(p\).
\end{proposition}

\begin{proof}
We will exhibit a single rational top form on \(Y\) bounding
a given cycle. Denote the generic labels on \(B_i\) by \(\alpha_i\),
one per component. We shall use \eqref{cartier} on all the strata.
If a rational top form on a regular stratum has at most a simple
pole at a divisor, the Kato residue of its class is the class of
its differential residue, with the logarithmic differential of
a local parameter placed last. To fix the sign, for a logarithmic
volume form \(\theta\) and \(z^p-z=f\), we have
\((1-C)(z^p\theta)=f\theta\). The connecting cocycle
\(\sigma\mapsto(\sigma z-z)\theta\) thus uses the usual
Artin--Schreier character, evaluated by absolute trace over
a finite field. In the logarithmic basis
of a lifted residue \(p\)-basis followed by that parameter, the
coefficient is integral. Over the henselization the corresponding
Artin--Schreier character is unramified and depends only on its
reduction. Cupping with the symbol of the basis gives the asserted
formula. A regular form has zero residue.

For an ordered tuple \(J=(i_1,\ldots,i_r)\) of distinct labels set
\[
          \alpha_J=\partial_{i_r}\cdots\partial_{i_2}\alpha_{i_1}
             \ \in\ \bigoplus_{S\in\pi_0(Y_J)}
                         T_{d-r}(k(S)),
\]
using the indicated intersections component by component.
These labels are alternating, and on \(Y_J\) their residues are
supported on the next intersections. For \(r=1\) the support claim
and the first interchange follow from the original cycle equation.
At a codimension two point of a stratum only the two further
components through the point can contribute to the second boundary.
If just one further component occurs, its contribution is zero.
If two occur their contributions sum to zero. By \(\partial^2=0\)
this proves the support assertion and the interchange of the last
two entries inductively. The other interchanges follow from the
preceding levels.

Choose \(A\) as in Lemma~\ref{proj:cut}. For each nonempty \(J\)
we construct, in increasing order of dimension, alternating rational
top forms \(\omega_J\) on \(Y_J\) such that
\begin{equation}\label{proj:omega}
        [\omega_J]=\alpha_J,\qquad
        \operatorname{res}_i\omega_J=\omega_{Ji}
                         \ \text{on }Y_{Ji}-A .
\end{equation}
On \(Y_J-A\) we allow at most simple poles along the next components
and no other poles. All these complements are affine since they are
closed in the complement of a hypersurface in projective space
over an affine base. In dimension zero lift a prescribed class over
a finite field \(l\) to an element of \(l\) using \(T_0(l)=l/(1-C)l\).
Choose one ordering and extend by the sign rule.

We record the local calculation for the lifting step, including
its use at \(J=\varnothing\). On one component \(S\) of dimension
\(n\) let \(D_i\) be the next divisors and write \(D=\sum D_i\).
On \(S-A\) the residue homomorphism
\begin{equation}\label{proj:diff}
  \Omega_S^n(D)\longrightarrow
       \bigoplus_i\Omega_{D_i}^{n-1}\bigl((D-D_i)|_{D_i}\bigr)
\end{equation}
has kernel \(\Omega_S^n\) and image the tuples whose two iterated
residues on each pairwise intersection sum to zero. In parameters
\(x_1,\ldots,x_q\) cutting out the components through a point, use
a generator formed from \(\dd\log x_1,\ldots,\dd\log x_q\) and the
remaining regular differentials. The residues of this generator
give generators for the summands, and their iterated residues have
opposite signs. Thus the condition on the coefficients is equality
modulo each \((x_i,x_j)\). To lift them, after treating the first
\(j-1\), correct by a multiple of \(x_1\cdots x_{j-1}\). This is
possible since in the regular local ring modulo \(x_j\) the
intersection of the preceding principal parameter ideals is their
product. The same fact gives the kernel. Affineness gives the lift
on global sections. This argument uses absolute differentials,
whose local bases were described in Lemma~\ref{proj:top}.

Suppose \(J\ne\varnothing\) and \(n\ge2\). Apply this calculation
to the already chosen \(\omega_{Ji}\). Alternation and their residue
identities supply the required compatibility. For a lift \(\omega_J\)
the difference \(\alpha_J-[\omega_J]\) has residue supported on
\(S\cap A\). Write this boundary as
\(j_*\beta\) for \(j:S\cap A\hookrightarrow S\).
Since \(j_*\) includes the point summands, it is termwise injective.
Thus \(j_*\partial\beta=\partial^2(\alpha_J-[\omega_J])=0\)
makes \(\beta\) a top cycle on \(S\cap A\). Each component of \(S\cap A\) is regular projective
of positive dimension, vertical or horizontal. Lemma~\ref{proj:top}
on those components makes the cycle zero. Applying the same lemma
on \(S\) gives \eqref{proj:omega}. On a horizontal curve \(S\)
one has \(S\cap A=\varnothing\), so the affine lift and injectivity
on \(S\) suffice.

On a vertical curve \(S\) one extra trace condition has to be met.
Write \(l=H^0(S,\cO_S)\), the full field of constants, and let
\(b_P\in\kk(P)\) be the prescribed residues at the deeper strata.
The sum \(b=\sum_P\Tr_{\kk(P)/l}(b_P)\) has absolute trace zero,
by Brauer reciprocity applied to \(\alpha_J\). Indeed on a finite
field the class of a scalar in \(T_0\) is evaluated by its absolute
trace. Choose \(Q\in S\cap A\), disjoint from the prescribed points,
and choose \(b_Q\) of trace \(-b\) over \(l\). Its absolute trace
is zero, so this extra residue represents zero in \(T_0(\kk(Q))\).
A differential with at most simple poles at these points and the
given residues exists. The residue theorem puts the image in the
kernel of the trace sum, and Riemann--Roch gives it dimension
\(\sum_P[\kk(P):l]+[\kk(Q):l]-1\), with \(P\) ranging over
the originally prescribed points. Thus all the desired residues occur.
Injectivity on \(S\) again proves \eqref{proj:omega}.

Finally apply \eqref{proj:diff} on \(Y-A\) to the forms \(\omega_i\)
to obtain a rational top form \(\omega\) on \(Y\). Its class has
the prescribed residues along \(B\), with all remaining residues
on \(A\). These latter residues constitute a top cycle on \(A\)
because the prescribed chain is closed. The components of \(A\)
have dimension \(d-1\ge1\), so Lemma~\ref{proj:top} kills this
cycle. We have obtained \(\partial[\omega]=\sum_i\alpha_i\).
\end{proof}

\subsection{Induction on the homological degree}

\begin{proof}[Proof of Theorems~\ref{ff:projective} and
\ref{loc:projective}]
Work modulo \(p\) and suppose \(a>0\). Assume that in every
dimension the two assertions are known through degree \(a-1\).
The base in degree zero was proved above. Together with
Lemma~\ref{proj:top}, the hypothesis gives both assertions in
\emph{all} degrees for regular projective schemes of total dimension
at most \(a\). In particular on each of these schemes homology is
concentrated in degree zero with the functorial description \(L\).

Take an integral regular projective \(Y\) of dimension \(d>a\)
and a cycle \(\alpha\in C_a(Y)\). If \(Y\) is vertical,
Theorem~\ref{lift:cycles} applies with \(\bar X=X=Y\), by
Corollary~\ref{alt:norm-absolute}. If \(Y\) is horizontal, spread
\(Y,\alpha\) by Lemma~\ref{lem:spread} to a projective morphism
\(X\to U\) with smooth total space over \(k\) and a cycle
\(\alpha_U\). Choose a smooth projective completion \(\bar C\)
of \(U\). In \(\bar C\times\PP^N\) take the reduced closure
\(\bar X\) of \(X\). Apply Theorem~\ref{lift:cycles} to the open
\(X\subseteq\bar X\) and the cycle \(\alpha_U\).
As in Remark~\ref{lift:open}, all the face maps extend over the
projective closure, whereas the cycle equations are required only
over \(U\). Restrict the diagram and the cycle to the selected
henselization. In either case the resulting total cycle maps to
\(\alpha\). Each nonempty face has a regular projective source of
dimension at most \(a\), possibly with several components. In the
horizontal construction the dimension bound follows by the
dimension formula on components dominating \(\bar C\) and directly
on components in a closed fibre.

By Theorem~\ref{emb:realization}, Corollary~\ref{emb:henselian}
and Proposition~\ref{emb:transfer} there exist a regular projective
\(W\to Y\) and a strict normal crossings divisor \(D\subset W\)
such that
\begin{equation}\label{proj:image}
       [\alpha]\in\im\bigl(H_a(C_\bullet(D))
                                  \longrightarrow H_a(C_\bullet(Y))\bigr).
\end{equation}
We may choose \(W\) integral of dimension \(n\ge a+1\), flat over
\(R\) in the horizontal case. Indeed the starting ambient scheme
is a projective space over \(Y\), and the blowups have positive
codimension centres. There are no nonempty intersections of more
than \(a+1\) labels. For a flag of length \(r+1\), the intersection
\(D_\lambda\) has pure dimension \(n-r-1\) when nonempty.
Its homology is concentrated in degree zero by Lemma~\ref{emb:line}
and the dimension bound on the source of its maximal face.
The degree zero group is \(L(D_\lambda)\), since the projective
bundles and blowups give bijections on components preserving whether
they are horizontal or vertical.

Consider the alternating complex of intersections
\[
       L_r(D)=\bigoplus_{|\lambda|=r+1} L(D_\lambda)
\]
with the signs of \eqref{lift:total}. Computing first the internal
homology in the intersection complex of
Proposition~\ref{emb:transfer} gives a natural identification
\[
                        H_a(C_\bullet(D))=H_a(L_\bullet(D)).
\]
This computation uses the components of the actual intersections.
In particular, if a vertical component maps to a horizontal one,
its contribution to the differential of \(L_\bullet\) is zero.

Apply Lemma~\ref{proj:cut} repeatedly, to the ambient scheme and
the current boundary, until the ambient dimension is \(a+1\).
Write \(P\subseteq W\) for the result, \(B=P\cap D\), and
\(B_\lambda=P\cap D_\lambda\). If no cut is needed take \(P=W\).
The \(B_\lambda\) have dimension \(a-r\) when nonempty, so the
induction hypothesis with the top lemma gives the analogous
identification \(H_a(C_\bullet(B))=H_a(L_\bullet(B))\).
The map \(L_r(B)\to L_r(D)\) is an isomorphism for \(r<a\)
and is surjective for \(r=a\). Indeed a horizontal component
remains flat or becomes empty. A vertical component cut to positive
dimension keeps its geometric connected components, and hence its
arithmetic connected components. A vertical component cut to
dimension zero is met, and each of the new closed points contributes
with coefficient one. These are the maps induced by inclusion
on the intersection complexes.

It follows that \(H_a(C_\bullet(B))\to H_a(C_\bullet(D))\) is
surjective. A cycle in column \(a\) lifts term by term, and its
boundary is zero by injectivity in column \(a-1\). But the composite
from \(B\) to \(Y\) also factors through \(P\). On each connected
component of \(P\), Proposition~\ref{proj:residues} gives zero
on \(H_a\). Thus the image in \eqref{proj:image} is zero.
This proves the induction step in every dimension.

For every point field use \eqref{layers} with \(a'=1\) and
\(b'=m-1\). The resulting short exact sequences of complexes,
augmented on vertical components, give the assertions for all
\(m\) by induction. Finally the subcomplex of vertical points of
a flat \(Y/R\) is the complex of its closed fibre. The quotient
is the generic complex moved up one degree, with the horizontal
differential. The vertical part of the boundary anticommutes with
the horizontal differentials. It gives the claimed signed chain
map, an isomorphism on homology by the localization sequence.
\end{proof}

\section{The two localization sequences}\label{sec:cones}

For a finite type \(K\)-scheme \(X\) put
\[
 \mathcal D(X;m)=
 \Cone\!\left(\KC^{(1)}_\bullet(X;m)\xrightarrow{f_m}
                  \bigoplus_v\KC^{(1)}_\bullet(X_{H_v};m)\right).
\]
For a chain map \(f:A\to B\) our convention is
\[
 \Cone(f)_j=B_j\oplus A_{j-1},\qquad
          d(b,a)=(d_B b+f(a),-d_A a).
\]
We write \(A[1]_j=A_{j-1}\) with differential \(-d_A\).

\begin{lemma}\label{lem:cone}
In a commutative diagram of complexes with exact rows
\[
 \begin{CD}
 0 @>>> V @>>> A @>>> Q @>>> 0\\
 @. @V{\id}VV @V{f}VV @V{g}VV @.\\
 0 @>>> V @>>> B @>>> Q' @>>> 0 ,
 \end{CD}
\]
assume \(B\) is acyclic. There are natural quasi-isomorphisms
\begin{equation}\label{bridge}
        \Cone(g)\ \xleftarrow{\ \sim\ }\ \Cone(f)
                  \ \xrightarrow{\ \sim\ }\ A[1].
\end{equation}
\end{lemma}
\begin{proof}
The left arrow is the quotient on both summands. Its kernel is
\(\Cone(\id_V)\), contracted by \((v,u)\mapsto(0,v)\).
Projection to the second summand has kernel \(B\).
Both maps commute with morphisms of the given diagrams.
\end{proof}

\begin{proposition}\label{loc:double}
Let \(\XX\) be a smooth projective integral \(k\)-scheme dominating
\(C\), with generic fibre \(X\). Then the sum of invariants on the
closed point entries defines a quasi-isomorphism
\[
                     \mathcal D(X;m)\longrightarrow\La_m[0] .
\]
These chain maps commute with proper pushforwards over \(C\).
\end{proposition}

\begin{proof}
The morphism to \(C\) is projective by its graph, and flat by
torsion freeness over each discrete valuation ring.
Each \(\XX_{R_v}\) is regular by ind-\'etale base change, and is
projective and flat over \(R_v\). Put
\[
     V=\bigoplus_v\KC^{(0)}_\bullet(\XX_{\kk(v)};m),\qquad
     A=\KC^{(0)}_\bullet(\XX;m),\qquad
     B=\bigoplus_v C_\bullet(\XX_{R_v}).
\]
The two localization sequences take the form
\begin{equation}\label{loc:rows}
 \begin{CD}
 0 @>>> V @>>> A @>>> \KC^{(1)}_\bullet(X;m)[1] @>>> 0\\
 @. @V{\id}VV @V{f}VV @V{f_m[1]}VV @.\\
 0 @>>> V @>>> B @>>> \displaystyle\bigoplus_v
             \KC^{(1)}_\bullet(X_{H_v};m)[1] @>>> 0 .
 \end{CD}
\end{equation}
The maps from \(V\) include the vertical summands. The quotient
maps in degree \(i+1\) project to the horizontal points and multiply
by \((-1)^i\), converting the differential to that of the shift.
The map \(f\) is restriction. It is the identity on vertical
summands and has finite support on horizontal summands by
Theorem~\ref{thm:comparison}. Compatibility with the differential
can be checked separately at each place by the \'etale limit in
Lemma~\ref{lem:spread}. The rows commute with proper pushforward.
For finite extensions of horizontal point fields this follows
from separable base change of the transfer. A drop in dimension is
preserved by the extension, and on the closed fibre the maps agree.

By Theorem~\ref{loc:projective}, \(B\) is acyclic, including when
some \(\XX_{R_v}\) are disconnected. Lemma~\ref{lem:cone} gives
\[
  \mathcal D(X;m)[1]\simeq\Cone(f_m[1])
       \ \xleftarrow{\ \sim\ }\ \Cone(f)
             \ \xrightarrow{\ \sim\ }\ A[1].
\]
The first identification sends \((y,x)\) to \((y,-x)\).
Theorem~\ref{ff:projective} computes the last complex.
To check normalization take a tuple of local closed point entries,
a horizontal chain \(b\in B_1\). Its boundary belongs to \(V_0\).
The pair \((b,-d_B b)\) is a cycle of \(\Cone(f)_1\), using
\(V_0\subset A_0\). Use the negative of the Frobenius augmentation
after projection to \(A[1]\). The value is the Frobenius sum of
\(d_B b\). The closure of each of the given points is finite over
the henselian discrete valuation ring, by properness and
quasi-finiteness. Its normalization is the valuation ring of the
finite point field extension. The residue followed by corestriction
to the finite field gives exactly the local invariant. Thus the
comparison in degree zero is the stated sum. This sum vanishes on
boundaries by pushforward to \(\Spec K\) and Brauer reciprocity, so
placing it in degree zero and taking zero in positive degrees gives
the desired chain map. Invariance of the local invariant under
corestriction proves naturality.
\end{proof}

\section{Descent over a finite field and the horizontal components}
\label{hor:section}

Fix the finite field \(k\). We first describe a simplicial diagram
for a proper \(k\)-scheme \(Y\). The same diagram, applied to a
proper model \(Y\to C\), will compute the arithmetic cone of its
generic fibre. The relative norm assertion~\ref{alt:norm} allows
us to lift point labels by sums of transfers and thus prove descent
in each degree of the Kato complex. We then compute the complex
of components by adding a vertex over one integral image at a time.

\subsection{The simplicial diagram}

We allow disjoint unions of proper schemes of finite type over \(k\).
For such a union all chain groups are direct sums. A map between
two such unions gives a pushforward by adding the pushforwards
from the individual connected components of the source. Each
component maps into one component of the target and the resulting
map between these two schemes is proper. This defines a functor,
since every chain has finite support. We use this convention also
over a field extension and on taking generic fibres. Finite limits
of the diagrams over \(k\) used below are again unions of the same
kind. Indeed, after specifying a summand for each entry, one has
finite products and closed equalizers of proper schemes.

Construct a split augmented simplicial scheme \(P_\bullet\to Y\).
Put \(M_0=Y\). Once the degrees below \(a\) have been constructed,
let \(M_a\) be the matching scheme of compatible proper faces of
an \(a\)-simplex over \(Y\). For the new nondegenerate part of
\(P_a\) take the disjoint union of the sources of \emph{all} maps
\[
                         U\longrightarrow M_a
\]
with \(U\) a smooth projective integral \(k\)-variety. We may fix
a set of representatives of the possible sources and use every
map from each representative. Adjoin one copy of the nondegenerate
part from degree \(b<a\) for each order preserving surjection
\([a]\twoheadrightarrow[b]\), where \([a]=\{0,\ldots,a\}\).
The faces on new summands are the given matching data. The other
structure maps are determined by the unique factorization of an
order preserving map as a surjection followed by an injection.
The matching schemes are as in \cite[Definition 2.4]{hor:KSQ}.
We prove descent for these unions with componentwise proper
maps below. In particular, even a boundary already
filled by a degenerate simplex can be filled using any prescribed
smooth projective integral source mapping to its matching scheme.

We always use the unnormalized alternating complex of a simplicial
abelian group. Write
\[
    W_a(P)=\Z[\pi_0(P_a)],\qquad
    W_a^{\hor}(P)=
      \Z[\{U\in\pi_0(P_a):U\longrightarrow C\text{ is dominant}\}]
\]
with the second notation used when \(Y\to C\) is given.
Here \(\pi_0\) denotes connected components over \(k\).
A face takes a generator to the component containing its image,
with coefficient one. A horizontal component has horizontal faces,
so \(W^{\hor}\) is a subcomplex.

\subsection{Transfers and tuples of algebraic points}

For the next three lemmas let \(V\to T\) be a finite fibre product
over \(T\) of pullbacks of matching maps \(P_a\to M_a\), allowing
different maps from \(T\) to the matching schemes. We include
the empty product \(T\to T\). The schemes \(T\) may be disjoint
unions as above. For a point \(x\in T\) put \(F=\kk(x)\) and
\(\Sigma=V_x(\bF)\). For every finitely generated \(E/F\) choose
\(\bF\subset\overline E\) and regard \(\Sigma\) as a discrete
\(G_E\)-set.

\begin{lemma}\label{hor:transfers}
Put \(s=\trdeg_k E\). For every discrete \(\F_p[G_E]\)-module
\(B\), the group
\[
  \mathcal V_E(B)=V_s(E,B)=H^0(G_E,\nu_s(E_s)\otimes_{\F_p}B)
\]
is generated by the corestrictions from \(\mathcal V_L(B)\)
over finite separable extensions \(L/E\) in \(E_s\) for which
\(\Sigma^{G_L}\ne\varnothing\). Here \(E_s\) denotes a separable
closure and \(B\) on \(L\) denotes its restriction.
\end{lemma}

\begin{proof}
Take first a single matching map and write \(z\) for the image
of \(x\) in its matching scheme. Put \(A=\kk(z)\). Choose a
projective integral model of \(A\) mapping birationally to
\(\overline{\{z\}}_{\red}\) by Chow's lemma. Apply Theorem~\ref{alt:norm}
to \(A\subseteq E\), this model and the coefficient module \(B\).
For a smooth projective alteration with finite separable field
\(A'/A\) occurring there, the composite to the matching scheme is
one of the allowed maps. Its generic point gives an \(A'\)-point
above \(z\). On each field factor \(L\) of \(E\otimes_A A'\) this
gives a point fixed by \(G_L\). Indeed its coordinates over \(F\)
belong to the compositum \(FA'\) in \(L\), which is finite over
\(F\). Thus it belongs to the indicated set of algebraic points
even when \(E/F\) is transcendental.

For a product, apply the assertion to the first factor and then
to each of the finitely many terms of the resulting expression
with the next factor, now over the corresponding \(L\).
The extensions at every step remain finitely generated over the
point field of each matching scheme. The points already obtained
remain fixed upon further restriction. Transitivity of
corestriction proves the assertion after all factors have been
treated. For the empty product one can take \(L=E\).
\end{proof}

\begin{lemma}\label{hor:tuples}
With the same notation let \(P_j'=\F_p[\Sigma^{j+1}]\)
for \(j\geq0\), \(P_{-1}'=\F_p\), with the alternating deletion
maps and the ordinary augmentation. Put
\[
   \mathcal T_E(B)=T_s(E,B)=H^1(G_E,\nu_s(E_s)\otimes_{\F_p} B).
\]
The augmented complex \(\mathcal T_E(P_\bullet')\) is exact.
\end{lemma}

\begin{proof}
The set \(\Sigma\) is nonempty, for example by taking a closed
point of the fibre of an alteration as in
Lemma~\ref{hor:transfers} for each factor. Write \(J_{-1}=\F_p\)
and let \(J_j\) be the kernel of the differential out of
\(P_j'\). Prepending any one element of \(\Sigma\) contracts the
underlying augmented complex of vector spaces, so that
\[
       0\longrightarrow J_j\longrightarrow P_j'
           \longrightarrow J_{j-1}\longrightarrow0
                 \qquad(j\geq0)
\]
is exact. The functor \(\mathcal T_E\) is right exact since
\(\operatorname{cd}_p E\leq1\). It follows that exactness holds
in degrees \(-1,0\), and the homology in degree \(j+1\) is
\[
    \ker\bigl(\mathcal T_E(J_j)\to\mathcal T_E(P_j')\bigr)
    =\im\bigl(\mathcal V_E(J_{j-1})\xrightarrow{\delta}
                                    \mathcal T_E(J_j)\bigr).
\]
Indeed \(\mathcal T_E(P_{j+1}')\to\mathcal T_E(J_j)\) is
surjective with kernel the image from degree \(j+2\).
Over each \(L\) in Lemma~\ref{hor:transfers}, prepending
a fixed element gives a \(G_L\)-equivariant contraction, so
the connecting map over \(L\) vanishes. Connecting maps commute
with corestriction. Applying Lemma~\ref{hor:transfers} to
\(J_{j-1}\) proves \(\delta=0\). These kernels can be infinite
discrete modules, which accounts for the coefficient generality
needed here.
\end{proof}

\subsection{Descent in a fixed degree}

\begin{lemma}\label{hor:cech}
For \(s\geq0\), \(m\geq1\), set \(A_s(T)=\KC_s^{(0)}(T;m)\).
For \(V\to T\) as above, the alternating \v{C}ech complex
\[
 \cdots\longrightarrow A_s(V\times_T V)
 \longrightarrow A_s(V)\longrightarrow A_s(T)\longrightarrow0
\]
is exact.
\end{lemma}

\begin{proof}
First take \(m=1\). In this single degree the complex splits as
a direct sum over the image point \(x\in T\). Fix \(x\), write
\(D=V_x\), and keep \(F,\Sigma\) as above.
For \(r,q\geq-1\) form a group \(B_{r,q}\) on the points \(z\) of
\[
                   D^{r+1}\times_F D^{q+1}
\]
for which \(\trdeg_k\kk(z)=s\) and each of the first \(r+1\)
coordinates is a closed point of \(D\). An empty power means
\(\Spec F\). Take one copy of \(T_{s,1}(\kk(z))\) per such
point, with direct sums. Delete coordinates in the two blocks
by the usual pushforwards, zero when transcendence degree drops.
The two directions commute by transitivity of transfer and
monotonicity of transcendence degree. The row \(B_{-1,\bullet}\)
is precisely the desired augmented complex at \(x\).

For fixed \(q\geq-1\), split the first direction according to
the image point \(u\in D^{q+1}\). Its field \(E=\kk(u)\) must
have transcendence degree \(s\) over \(k\), as all the extra
coordinates are algebraic. Above \(u\) the points are indexed by
\(G_E\backslash\Sigma^{r+1}\). Indeed, for fixed closed
coordinates with residue fields \(F_0,\ldots,F_r\), the algebra
\[
               E\otimes_F F_0\otimes_F\cdots\otimes_F F_r
\]
has one reduced field factor for each orbit of geometric lifts.
For such a field \(\kk(z)\) let \(L/E\) be its largest separable
subextension. Corestriction to \(L\) is an isomorphism by
Lemma~\ref{lem:pure}, since both fields have \(p\)-rank \(s\).
Shapiro's lemma then identifies the summand with
\[
   \mathcal T_E\bigl(\F_p[G_E/G_L]\bigr).
\]
For a projection of tuples the separable subfields are nested.
Transitivity of corestriction followed by the transfer description
of Shapiro's lemma identifies the pushforward with the map on
permutation modules sending each basis element to its image.
In particular no multiplicity of a nonreduced factor enters here.
Cohomology commutes with the direct sums, so
Lemma~\ref{hor:tuples} gives exactness in the first direction,
including \(q=-1\).

For fixed \(r\geq0\) duplicate the first coordinate of the first
block at the head of the second block. The resulting point has
the same field, and deleting the new coordinate recovers the
original point. All other deletions in the second block commute
with this operation, including when their pushforwards vanish
by dimension. This contracts the augmented complex in \(q\).
On the double complex with \(r,q\geq0\) the two augmentations
therefore give quasi-isomorphisms to \(B_{-1,\bullet}\) and
\(B_{\bullet,-1}\) with their terms of degree \(-1\) omitted.
They agree after augmentation to \(B_{-1,-1}\). Exactness for
\(q=-1\) proves the claim. Finally, the short exact sequences
\eqref{layers} on the individual point fields commute with
pushforwards. Induction on \(m\) proves the full assertion.
\end{proof}

\begin{proposition}\label{hor:row}
The augmentation of \(P_\bullet\) gives descent for
\(\KC_s^{(0)}(-;m)\) in every fixed degree \(s\), also after
base change by any proper \(k\)-scheme of finite type over \(Y\).
If \(Y\to C\) has generic fibre \(X\), then
\[
 \cdots\longrightarrow \KC_i^{(1)}(P_{1,F};m)
 \longrightarrow \KC_i^{(1)}(P_{0,F};m)
 \longrightarrow \KC_i^{(1)}(X_F;m)\longrightarrow0
\]
is exact for every \(i\geq0\) and \(F=K\) or \(H_v\).
Here \(P_{a,F}=P_a\times_C\Spec F\).
\end{proposition}

\begin{proof}
Use the relative coskeleton \(P^{(a)}\) of the truncation
through degree \(a\), with \(P^{(-1)}\) the constant target.
For \(U=P^{(a-1)}\) and \(V=P^{(a)}\), the map \(V_j\to U_j\)
is a finite fibre product of pullbacks of \(P_a\to M_a\).
Indeed, given the lower faces, the choices are independent
for the injections \([a]\hookrightarrow[j]\). Noninjective
maps factor through lower degrees and give prescribed
degeneracies. This description survives any of the stated
base changes.

Apply \(A_s\) degreewise to the bisimplicial object
\(V^{\times_U(b+1)}\), \(b\geq0\). In the \(b\)-direction
Lemma~\ref{hor:cech} identifies the homology with \(A_s(U)\)
in degree zero. In the other direction each projection to \(V\)
is a simplicial homotopy equivalence with inverse the diagonal.
To see this, two maps from a simplicial object to \(V\) over
\(U\) agree below degree \(a\). On the product of their source
with the simplicial interval, use this common map in the lower
degrees. In degree \(a\) use the first map when the last vertex
of the interval simplex is zero and the second otherwise.
This respects faces, and it respects degeneracies from lower
degrees since the two maps agree there. The coskeleton property
extends the homotopy over \(U\). Applying it in each coordinate
proves the assertion about the diagonal. Products here with the
simplicial interval mean finite coproducts in each degree, so
the usual alternating homotopy formula applies after \(A_s\).

Thus after homology in the simplicial direction all deletions
in \(b\) induce the identity under the diagonal identifications.
Only degree zero survives. The inclusion of \(b=0\) followed by
the augmentation is the map from \(A_s(V)\) to \(A_s(U)\).
The two computations show that it is a quasi-isomorphism on
alternating complexes. In degree \(h\) of homology it suffices to
continue up to \(a=h+1\), since the coskeleton agrees with
\(P_\bullet\) through that degree. This proves the first assertion.

For the generic fibre retain only point summands lying over the
generic point of \(C\). This is a direct summand of the augmented
alternating complex in each fixed degree, since every face and
augmentation is over \(C\). With \(s=i+1\) it gives the asserted
complex over \(K\). For each finite separable subextension
\(K'/K\) of \(H_v/K\), let \(C'\) be the normalization of \(C\)
in \(K'\). Pull the diagram back by the finite proper morphism
\(Y\times_C C'\to Y\) and use the same direct summand over the
generic point of \(C'\).
Pass to the filtered colimit of the fields using restriction.
For each point the number of factors stabilizes because its
relative separable constant field is finite. The resulting
fields are the unions of the chosen factors, and the labels
commute with these unions by continuity. All points after the
algebraic separable extension arise this way. Restriction
commutes with face pushforwards by separable base change of
finite transfers, and dimension drops are preserved. Exactness
of filtered colimits proves the assertion over \(H_v\).
\end{proof}

\subsection{Comparison with the component complexes}

\begin{theorem}\label{hor:models}
For the diagram above there are zigzags of quasi-isomorphisms
\begin{align}
  \KC_\bullet^{(0)}(Y;m)&\simeq W_\bullet(P)\otimes\La_m,
                                  \label{hor:finite}\\
  \mathcal D(X;m)&\simeq W_\bullet^{\hor}(P)\otimes\La_m
                                  \label{hor:generic}
\end{align}
where the second assertion uses a proper \(Y\to C\) with generic
fibre \(X\). It holds also for the cone with completed places.
\end{theorem}

\begin{proof}
Use the alternating simplicial differential and multiply the
internal differential in simplicial degree \(a\) by \((-1)^a\).
By Proposition~\ref{hor:row}, augmentation gives a quasi-isomorphism
\[
      \Tot_a\KC_\bullet^{(0)}(P_a;m)
                \longrightarrow\KC_\bullet^{(0)}(Y;m).
\]
This double complex lies in the first quadrant irrespective of
the dimensions of the sources. In each simplicial
degree the Frobenius augmentations on the connected summands
are quasi-isomorphisms by~\ref{ff:projective}. Corestriction of
characters of finite fields preserves the value on arithmetic
Frobenius, so these maps commute with all faces. This gives
\eqref{hor:finite}.

For the second assertion use Proposition~\ref{hor:row} on both
terms of the arithmetic cone and take the direct sum over the
places on the local side. The comparison of
Theorem~\ref{thm:comparison} gives finite support and commutation
with proper maps. Thus the alternating complex of each cone degree
also has exact augmentation, giving a quasi-isomorphism
\[
                 \Tot_a\mathcal D(P_{a,K};m)
                       \longrightarrow\mathcal D(X;m).
\]
Here and below complexes on the unions are interpreted as direct
sums. A summand of \(P_a\) mapping to a closed point of \(C\)
has empty generic fibre. On every horizontal summand \(U\), Proposition~\ref{loc:double}
gives a quasi-isomorphism
\[
              \mathcal D(U_K;m)\longrightarrow\La_m[0]
\]
by summing the local invariants on closed point entries.
There the acyclicity of \(U_{R_v}\) follows by applying
Theorem~\ref{loc:projective} to its regular connected components.
These chain maps commute with every face from a horizontal
summand since such a face lands in a horizontal summand.
Their totalization, still in the first quadrant, proves
\eqref{hor:generic}.
Finally, apply Theorem~\ref{thm:complete} at the places of \(X\)
to compare the two cones.
\end{proof}

\subsection{Coning over a fixed image}

\begin{proposition}\label{hor:contraction}
Let \(Y\) be integral and proper over \(k\).
If \(Y\) is smooth, the augmentation \(W_\bullet(P)\to\Z[0]\)
is a quasi-isomorphism. If \(Y\) dominates \(C\) and its generic
fibre is regular, then the augmentation
\(W_\bullet^{\hor}(P)\to\Z[0]\) is a quasi-isomorphism.
Both assertions remain true after tensoring with any abelian
group.
\end{proposition}

\begin{proof}
We work in the augmented complex, placing \(\Z\) in degree \(-1\).
For a simplex \(\sigma\) denote its smooth projective integral
source by \(U_\sigma\), and its reduced image in \(Y\) by
\(Z_\sigma\). This image is integral and closed. In the horizontal
case only simplices dominating \(C\) are used. In either case
the generic point of every \(Z_\sigma\) lies in the smooth locus
of \(Y/k\). Indeed in the horizontal case its local ring is the
same as on the generic fibre, and \(k\) is perfect.

Assign the empty simplex the image \(Y\). If \(\tau\) is a face
of \(\sigma\), then \(Z_\sigma\subseteq Z_\tau\). Consequently
the generators with \(\dim Z_\sigma\geq j\) form a subcomplex.
This finite descending filtration has associated graded complexes
which split further by the actual integral image \(Z\), since a
face of the same image dimension has the same image. Fix \(Z\)
and a cycle in its summand. Include its finitely many simplices
and all their faces in a finite list \(\mathcal S\), with the
empty simplex included. Every image on the list contains \(Z\).

We construct a new first vertex \(c\varnothing\) and for every
nonempty \(\sigma\in\mathcal S\) a simplex \(c\sigma\) such that
\begin{equation}\label{hor:coneidentities}
   d_0 c\sigma=\sigma,\qquad
   d_i c\sigma=c(d_{i-1}\sigma)\quad(i>0),\qquad
   Z_{c\sigma}=Z_\sigma .
\end{equation}
A single choice must work for a face common to several simplices.
The following construction keeps track of the points needed to
make these choices compatible.

Apply Lemma~\ref{sel:choice} to \(Y\) at the single smooth
point \(\eta_Z\). It gives a smooth projective integral \(A\to Y\)
which over an open \(V\) containing \(\eta_Z\) is smooth and
surjective with geometrically integral fibres. Take \(A\) for \(c\varnothing\).
It dominates \(Y\), and \(V\) contains every \(\eta_{Z_\sigma}\)
on the list.

For each nonempty \(\sigma\) mark the finite set \(S_\sigma\)
in \(U_\sigma\) consisting of the images of the generic points
of \(U_\rho\) under every face inclusion of \(\sigma\) in
\(\rho\in\mathcal S\), including the identity. All marked points
are over \(V\) and face maps preserve the marked sets.
For an \(r\)-simplex \(\sigma\), a nonempty subset \(J\subseteq[r]\)
denotes a position of a face, written \(\sigma|J\). Throughout
the construction we keep distinct positions even if their face
labels coincide.

Proceed by increasing \(r\). Write \(B_\sigma\) for the source to
be constructed for \(c\sigma\). Assuming the sources for all
proper faces given, let \(N_\sigma\) parametrize
\[
  u\in U_\sigma,\qquad b\in A,\qquad
  b_J\in B_{\sigma|J}\quad(\varnothing\ne J\subsetneq[r]).
\]
The first two entries have the same image in \(Y\). Each \(b_J\)
projects to the prescribed face of \(u\), to \(b\), and to the
entries \(b_I\) for \(\varnothing\ne I\subsetneq J\). These
equalities define a closed subscheme of a finite product of
projective varieties, since all targets are separated. For a
vertex this is just \(U_\sigma\times_Y A\).
We will find open sets
\(\Omega_\sigma\subseteq T_\sigma\subseteq N_\sigma\)
and a map \(B_\sigma\to N_\sigma\) such that
\begin{enumerate}
\item \(T_\sigma\to U_\sigma\) is smooth with geometrically
integral nonempty fibres over its image, which contains \(S_\sigma\).
\item \(\Omega_\sigma\) contains the generic point of the fibre
of \(T_\sigma\) over each marked point.
\item \(B_\sigma\to N_\sigma\) over \(\Omega_\sigma\) is smooth
and surjective with geometrically integral fibres.
\end{enumerate}

Start with the pair \((u,b)\) over \(V\). Impose for each proper
nonempty \(J\) the open condition that the matching data for \(b_J\)
lie in \(\Omega_{\sigma|J}\). This defines \(T_\sigma\).
More explicitly, add the positions \(J\) in any order in which
proper subsets come first. At step \(J\) the previously chosen
coordinates give a map to \(N_{\sigma|J}\). Restrict to the
inverse image of \(\Omega_{\sigma|J}\) and pull back
\(B_{\sigma|J}\) there. Each step is an open restriction followed
by a smooth surjection with geometrically integral fibres.
Thus the partial space remains smooth over \(U_\sigma\) and
its nonempty fibres remain geometrically integral.
For the latter assertion one can extend scalars to an algebraic
closure of the residue field. A smooth surjection with integral
fibres over a smooth integral base has reduced total space.
The images of two nonempty opens intersect in an open set over
which fibrewise irreducibility applies, proving integrality.

We check that no marked fibre disappears. Fix \(s\in S_\sigma\).
The initial fibre is nonempty by the choice of \(A\).
Just before adding \(J\), project the current fibre to
\[
      T_{\sigma|J}\times_{U_{\sigma|J}}\Spec\kk(s).
\]
This map is smooth. In fact, one can reorder the positions already
present by putting all proper nonempty subsets of \(J\) first.
Those steps give exactly the displayed target. Each other position
already present was added by open restriction and smooth base
change, and none depends on the still missing \(J\). The defining
equations and open conditions are independent of the chosen order.
The image of the current nonempty fibre is therefore a nonempty
open. The target is geometrically integral since the image of
\(s\) is marked. The pullback of \(\Omega_{\sigma|J}\) contains
a nonempty open of this target by the second inductive property.
The two opens meet, and the subsequent surjection preserves
nonemptiness. This proves the first property, including for
repeated face labels.

In particular \(T_\sigma\) is smooth and integral, by the same
open mapping argument over its image in \(U_\sigma\).
Take its reduced closure in \(N_\sigma\), a projective integral
variety with smooth open \(T_\sigma\). Apply~\ref{sel:choice}
to the finitely many generic points of its marked fibres in this
open. This gives a smooth projective integral \(B_\sigma\) mapping
to the closure and an open \(\Omega_\sigma\) in \(T_\sigma\)
satisfying the last two properties. The map to \(U_\sigma\) is
dominant since its generic point is marked. The projections from
\(N_\sigma\) give the prescribed compatible faces, so the map
from \(B_\sigma\) occurs among the new simplices of the diagram.
This proves \eqref{hor:coneidentities}. Only the face identities
are used, including when a simplex on the original list was
degenerate.

On the finite list the alternating differential satisfies
\(\partial c+c\partial=1\), with \(\partial c\varnothing\)
equal to the augmentation generator. This identity passes to the
summand with image \(Z\), since a discarded face with strictly
larger image retains that larger image after coning. In particular
if \(Z\ne Y\) the vertex \(A\) vanishes in this summand.
All constructed simplices are horizontal when required.
Hence the chosen cycle is a boundary. The argument works with
any coefficients, and the filtration is finite, proving both
claims.
\end{proof}

\begin{corollary}\label{hor:regular}
Let \(Y\) be a smooth proper connected nonempty \(k\)-scheme.
The Frobenius augmentation gives a quasi-isomorphism
\[
                       \KC_\bullet^{(0)}(Y;m)\longrightarrow\La_m[0].
\]
Let \(X\) be a regular proper connected nonempty \(K\)-scheme.
For the henselian and the completed places the sum of local
invariants on closed point entries gives a quasi-isomorphism
\[
                         \mathcal D(X;m)\longrightarrow\La_m[0].
\]
\end{corollary}

\begin{proof}
For the first assertion apply \eqref{hor:finite} and
Proposition~\ref{hor:contraction}. For the second, \(X\) is
integral, since distinct irreducible components of a regular
scheme are disjoint. Spread out over a nonempty open of \(C\)
and take the reduced closure of the generic fibre in a proper
compactification over \(C\) by Nagata's theorem. Properness of
\(X\) ensures that it is already closed on the generic fibre of
the compactification. This gives an integral proper model
with generic fibre \(X\). Apply \eqref{hor:generic} and the
horizontal assertion of Proposition~\ref{hor:contraction}.

For the normalization of the two maps, in degree zero all
simplicial contributions to the total complexes come from
vertices. The Frobenius value on a closed point, respectively
the invariant on a local closed point, is unchanged by the
proper transfer to the target. The augmentations computed on
the vertices thus give the stated maps. For the arithmetic
cone the sum kills boundaries by proper pushforward to the
point and Brauer reciprocity. Completion preserves the same
invariants.
\end{proof}

\section{The Hasse principle and its variants}\label{sec:consequences}

\begin{proof}[Proof of Theorems~\ref{thm:main} and \ref{thm:finite}]
Corollary~\ref{hor:regular} gives the asserted augmentation over
a finite field. Over \(K\) it computes the homology of the cone
including its map in degree zero. The long exact homology sequence
therefore gives \eqref{positive} and \eqref{zero}.
Theorem~\ref{thm:comparison} gives termwise injectivity and finite
support with henselian places. Theorem~\ref{thm:complete} gives the
same assertions with completed places. Since the local comparisons
hold separately at every place, the conclusion also holds with an
arbitrary choice between the two fields at each place.
\end{proof}

\subsection{Proper models and an open base}

\begin{corollary}\label{thm:local}
The acyclicity and specialization statements of
Theorem~\ref{loc:projective} hold for every regular proper flat
model over \(R_v\).
\end{corollary}

\begin{proof}
Treat one integral component at a time. Use Lemma~\ref{lem:spread}
to write the model as the base change of \(Y_U\to U\) from a pointed
\'etale neighbourhood \((U,u)\to(C,v)\). Take the smooth projective
completion \(C_0\) of this neighbourhood. In particular
\(\cO_{C_0,u}^{\henc}=R_v\) with the chosen point. Compactify \(Y_U\)
over \(C_0\) by Nagata's theorem and take its reduced closure \(Y\).
Over \(U\) this is still \(Y_U\), by properness. Thus \(Y\) is
integral and smooth over \(k\) in a neighbourhood of its fibre at
\(u\).

Take the diagram \(P_\bullet\to Y\) of Section~\ref{hor:section},
with curve \(C_0\). After base change to \(R_v\) its augmentation
is exact in each fixed chain degree \(s\). Indeed that row splits
as a sum of the row on the closed fibre in degree \(s\) and the row
on the henselian generic fibre in degree \(s-1\). Apply
Proposition~\ref{hor:row} with the proper base change \(Y_u\to Y\)
to the first row, and with the place \(u\) to the second.
With the unnormalized alternating chains the resulting double
complex lies in the first quadrant. The row calculation therefore
shows that totalization computes the complex of our model.

Now compute first the homology of each column. A component
dominating \(C_0\) gives zero by Theorem~\ref{loc:projective}.
A component over a different closed point disappears, and one
over \(u\) gives \(\La_m[0]\) by Theorem~\ref{ff:projective}.
Consequently we obtain the summand indexed by \(u\) of
\[
            \bigl(W_\bullet(P)/W_\bullet^{\hor}(P)\bigr)
                           \otimes\La_m .
\]
In this summand a face going to a horizontal component is zero.
Filter by dimension of the integral image in \(Y_u\) as in
Proposition~\ref{hor:contraction}. For each fixed image \(Z\),
include all the horizontal faces as well in the finite list used
there. The image of each of these faces contains \(Z\). Its
generic point is a generalization of \(\eta_Z\), so smoothness
of \(Y\) at \(\eta_Z\) suffices for the whole construction. The new vertex dominates \(Y\), so it vanishes in
the quotient. All other cones preserve their original images.
Thus \eqref{hor:coneidentities} contracts each graded summand
on the given finite cycle. This proves acyclicity. Specialization
follows by the same localization sequence as before.
\end{proof}

\begin{corollary}\label{cor:open}
Let \(U\subset C\) be a nonempty open and let \(\YY\to U\)
be regular, nonempty, connected, proper and flat with generic
fibre \(X\). Put \(A_i=\KC^{(0)}_{i+1}(\YY;m)\), retaining
degree \(-1\) and the original differential. Then
\[
       \Cone\!\left(A_\bullet\longrightarrow
                   \bigoplus_{v\notin U}\KC^{(1)}_\bullet(X_{F_v};m)
              \right)\simeq\La_m[0],
\]
where \(F_v=H_v\) or \(L_v\). The map discards the vertical
summands and restricts to the missing places. This is the open
base assertion in the indexing of \cite[Theorem 8.4]{KS}.
\end{corollary}

\begin{proof}
Write \(G=\KC^{(1)}_\bullet(X;m)\), and use \(L,J\) for the
sums of the local complexes on \(U\) and off \(U\), respectively.
Take henselian places on \(U\). Write \(f_U,f_J\) for the two
restriction maps from \(G\), and put
\(V=\bigoplus_{v\in U}\KC^{(0)}_\bullet(\YY_{\kk(v)};m)\).
The unsigned vertical residue \(\rho:L_i\to V_i\) satisfies
\(d_V\rho=-\rho d_L\) and is a quasi-isomorphism from \(L\)
to \((V,-d_V)\) by Corollary~\ref{thm:local}. In the decomposition
\(A_i=V_{i+1}\oplus G_i\) one has
\[
             d_A(u,x)=(d_Vu+\rho f_Ux,d_Gx)
\]
by \'etale compatibility of residues. Hence the map of cones in
degree \(n\)
\[
 \begin{aligned}
       J_n\oplus L_n\oplus G_{n-1}&\longrightarrow
                              J_n\oplus V_n\oplus G_{n-1},\\
                        (j,l,x)&\longmapsto (j,-\rho l,x)
 \end{aligned}
\]
is a chain map. On quotienting by \(L\) and \((V,-d_V)\)
it is the identity. On these subcomplexes it is a
quasi-isomorphism, hence also on the cones. The source is the
arithmetic cone of \(X\), computed by Theorem~\ref{thm:main}.
On the target the augmentation in degree zero is the sum of
the local invariants of \(j\) minus the Frobenius sum of the
vertical entries.
\end{proof}

\subsection{The pushforward on zero dimensional entries}

\begin{corollary}\label{cor:brauer}
For any geometrically connected nonempty proper scheme \(X\) over
\(F=H_v\) or \(L_v\), proper pushforward induces
\[
           \KH^{(1)}_0(X;m)\simeqq \Br(F)[p^m].
\]
Over \(K\) the analogous assertion holds for geometrically connected
regular proper \(X\).
\end{corollary}
\begin{proof}
Locally \eqref{localD} and right exactness give
\[
         H_0(D^F_\bullet(X;m))=
                    \bigl(\CH_0(X_{\bar F})/p^m\bigr)_{G_F}.
\]
Here \(\CH_0\) is the ordinary group of zero cycles modulo rational
equivalence. Over an algebraically closed field, two points of a
connected proper scheme can be joined by a chain of integral
proper curves. For an irreducible component one can lift the two
points to an integral projective modification by Chow's lemma
and take successive irreducible hypersurface sections through them.
Indeed high powers of a very ample bundle give an immersion off
the two imposed points for the linear system vanishing on those
points. Use Bertini irreducibility there while the dimension is
at least two and take the reduced closure. A point of a Cartier
section in dimension at least two cannot be an isolated component.
For distinct components use a chain of components meeting in closed
points. Normalizing the curves reduces divisibility of each point
difference to surjectivity of multiplication on the points of
a Jacobian over an algebraically closed field. Thus degree gives
\(\CH_0(X_{\bar F})/p^m=\La_m\). By the norm normalization of
Lemma~\ref{lem:functor}, the resulting isomorphism is proper
pushforward followed by the local invariant.

Over \(K\) map \eqref{zero} by proper pushforward to the Brauer
reciprocity sequence of \(K\). The middle and right vertical maps
are isomorphisms, proving the second assertion.

For a smooth projective geometrically connected \(X/K\) there is
also a proof using only the curve case. Indeed,
for a smooth projective geometrically integral curve the global
assertion also follows directly from \cite[Theorem 0.6]{Kato},
the local curve case of \cite[Theorem 4.11(1)]{HS} and comparison
with Brauer reciprocity. Now suppose \(\dim X=d\geq2\).
Each finite set of closed points of \(X\) lies on a smooth
projective geometrically integral curve in \(X\) defined over \(K\).
Here the possible inseparability of the points matters.
For a point with residue field \(E\), the vector space
\(\Omega^1_{E/K}\) has dimension at most one because
\(\pdim E=1\). The conormal sequence therefore supplies \(d-1\)
independent relative differentials of functions vanishing at that
point. Prescribe these first jets simultaneously at the finitely
many points in high powers of a very ample bundle. Off the imposed
points the resulting linear systems separate first jets for high
degree, by very ampleness and generation of the ideal of the fixed
finite subscheme after a sufficiently large twist. Bertini over
the infinite field \(K\), applied successively, gives the desired
smooth intersection. The prescribed differentials ensure smoothness
also at every geometric point over the imposed set. Geometric
connectedness follows at each step from connectedness of an ample
divisor on a smooth projective geometrically integral variety of
dimension at least two.

A class in the kernel of pushforward is represented on such a curve
by the same finite tuple of Brauer entries. Its class on the curve
is zero by the dimension one case just proved, hence so is its
pushforward to \(X\). Surjectivity follows by pushing from any one
such curve. Dimensions zero and one already follow from the
preceding assertions.
\end{proof}

In the smooth projective geometrically integral case, surjectivity
of pushforward is already in \cite[Lemma 4.2]{HS}. The additional
assertion here is injectivity. Hiranouchi and Sugiyama prove the
pushforward isomorphism for products of curves over a local field
in \cite[Theorem 4.11(1)]{HS} and over a global field under their
condition (Pt) on the factors in \cite[Theorem 4.14]{HS}.
Theorem 4.7 and Corollary 4.11 of their subsequent work \cite{HS2}
treat a coefficient prime different from the field characteristic
and prime to the index. The argument above imposes no index
condition for the \(p\)-part.

\subsection{A singular example}

\begin{example}\label{ex:node}
Let \(X\) be the rational proper curve obtained by identifying
two \(K\)-rational points of \(\PP^1_K\). The normalization
square gives a termwise exact sequence of Kato complexes with
terms on the two inverse images of the node, on the normalization
and the node, and on \(X\), in that order. This follows directly
by separating the points over the node. It holds after every
local base change as well. By Theorem~\ref{thm:main} the resulting
cone computation for \(\La_m\) reduces to
\[
     \La_m^2\longrightarrow\La_m^2,\qquad
                     (a,b)\longmapsto(a+b,-a-b)
\]
in degrees one and zero. Both homology groups are \(\La_m\).
This illustrates the extra positive homology that a singular
proper scheme can contribute.
\end{example}

\subsection{The perfect closure of the function field}

\begin{corollary}\label{cor:perfect}
Let \(P=K^{\perf}\), and let \(Y/P\) be smooth and proper.
The componentwise augmentation is a quasi-isomorphism
\[
 \left(\bigoplus_{z\in(Y_{\overline P})_{(\bullet)}}
                 \nu_{\bullet,m}(\kk(z))\right)_{G_P}
                      \longrightarrow \La_m[\pi_0(Y)][0] .
\]
The differential is the geometric Milnor differential and the
coinvariants are taken on chains.
\end{corollary}

\begin{proof}
Descend \(Y\) to a smooth proper scheme \(Y_j\) over \(K^{1/p^j}\)
by finite presentation. This field is again a global function
field. The geometric complex, its Galois action and the arithmetic
connected components are unchanged on extending to \(P\). By
Theorem~\ref{thm:comparison} the geometric coinvariant complex is
the termwise cokernel of the henselian restriction for \(Y_j\),
hence is quasi-isomorphic to its cone. The map in degree zero
is the sum of local invariants on each component by the same
theorem. Apply Theorem~\ref{thm:main} on the connected components
of \(Y_j\).
\end{proof}

\subsection{Higher zero cycles over a finite field}

We give the consequence for the characteristic prime in the
special value calculation of Kerz and Saito. This also specifies
the normalization when the ground field is smaller than the full
constant field. The role of Theorem~\ref{thm:finite} is to remove
the two possible Kato homology terms in the cycle class comparison
in every degree. For earlier forms of the special value statement
see \cite[Theorem 10.1]{KS} and \cite[Proposition 3.6 and
Lemma 3.7]{Miy}.

\begin{corollary}\label{cor:cycles}
Let \(Y\) be smooth, projective, nonempty and connected of dimension
\(d\) over \(k=\F_q\), and put \(c=[H^0(Y,\cO_Y):k]\).
For \(i\ge0\) and \(n\ge1\), the cycle class map gives an
isomorphism of finite groups
\begin{equation}\label{cy:finite}
  \CH^d(Y,i;\Z/n)\simeqq H^{2d-i}_{\et}(Y,\Z/n(d)).
\end{equation}
For every \(j\ge0\) the torsion subgroup of \(\CH^d(Y,j)\)
is finite. With the indicated ground field one has
\begin{equation}\label{cy:zeta}
 \left|\lim_{s\to0}(1-q^{-s})\zeta(Y,s)\right|
   =\frac{1}{c}\prod_{j=0}^{2d}
        \bigl|\CH^d(Y,j)_{\rm tors}\bigr|^{(-1)^j}.
\end{equation}
\end{corollary}

\begin{proof}
For \(\ell\ne p\), \eqref{cy:finite} at \(n=\ell^m\) is
\cite[Theorem 9.3]{KS}. For \(n=p^m\), smoothness over a perfect
field gives the logarithmic cycle map of \cite[(9.4)]{KS}.
The groups on its two sides in the exact sequence
\cite[(9.6)]{KS} are \(\KH^{(0)}_{i+2}\) and \(\KH^{(0)}_{i+1}\).
Both vanish by Theorem~\ref{thm:finite}. Equivalently, in the
filtration by dimension of support, a field of transcendence
degree \(a\) contributes just the Milnor row \(\nu_{a,m}\)
in motivic cohomology by \cite[Theorem 8.3]{GL}, applied on smooth models and then at their generic points. In \'etale
cohomology the one further row is \(T_{a,m}\), since
\(\operatorname{cd}_p\le1\). The comparison on the common row
is the differential symbol, with the residue differentials of
\cite[(9.6)]{KS}. The extra row has only the degree zero
augmentation left and does not affect the displayed map.
Finiteness follows from arithmetic duality
\cite[Corollary 1.12 and Theorem 1.14(a)]{Mil}. In particular the group for \(n=p^m\)
is dual to \(H^{i+1}_{\et}(Y,\Z/p^m)\). Apply the Chinese
remainder theorem to get all \(n\).

For \(i\ge1\), take the direct limit at a prime \(\ell\).
The coefficient sequence of the cycle complex gives
\[
 0\to\CH^d(Y,i)\otimes\Q_\ell/\Z_\ell
  \to H^{2d-i}_{\et}(Y,\Q_\ell/\Z_\ell(d))
  \to\CH^d(Y,i-1)\{\ell\}\to0 ,
\]
where braces denote primary torsion. The middle group is finite.
For \(\ell\ne p\) use \cite[Theorem 2]{CTSS}. For \(\ell=p\)
it is \(H^{d-i}_{\et}(Y,\varinjlim_m W_m\Omega^d_{\log})\),
finite by \cite[\S2.2, Theorem 3]{CTSS} since \(d-i\) is neither
\(d\) nor \(d+1\), and zero for \(d-i<0\).
The divisible left term vanishes. Arithmetic duality and passage
to the limit now give
\begin{equation}\label{cy:dual}
   \CH^d(Y,j)\{\ell\}
       \simeq H^{j+2}_{\et}(Y,\Z_\ell)^\vee,\qquad j=i-1 ,
\end{equation}
where the right side is the Pontryagin dual of the inverse limit
of the finite coefficient groups. This is the argument of
\cite[(10.2)--(10.4)]{KS}, using the logarithmic finiteness theorem
at \(p\). The prime to \(p\) torsion is finite as a whole by
\cite[Theorem 10.1(1)]{KS}, proving the finiteness assertion.

Work first over the full field of constants, so that \(c=1\).
Use Milne's formula \cite[Theorem 0.1]{Mil} at \(r=0\).
The semisimplicity condition is automatic on geometric \(H^0\),
and the exponent of \(q\) in the formula is zero. The exceptional
map in degrees zero and one is cup product with the canonical
generator from the finite field and is an isomorphism. Indeed it
has finite kernel and cokernel by the same theorem. In each
\(\ell\)-part it is a split injection by evaluation of continuous
characters on a lift of Frobenius, since \(Y\) is geometrically
connected. The complement is torsion free as a subgroup of
\(\operatorname{Hom}_{\rm cont}(\pi_1(Y),\Z_\ell)\), hence zero.
The absolute value in \eqref{cy:zeta} therefore equals the
alternating product of the orders of
\(\prod_\ell H^b_{\et}(Y,\Z_\ell)\) for \(b\ge2\), with exponent
\((-1)^b\). Inserting \eqref{cy:dual} with \(b=j+2\) proves
the formula, the groups being zero for \(b>2d+1\).

For general \(c\), the zeta function as a function of \(s\)
is unchanged on using \(\F_{q^c}\) as the ground field, since
the cardinalities of the closed point fields are unchanged.
The ratio \((1-q^{-s})/(1-q^{-cs})\) tends to \(1/c\).
For example \(Y=\PP_k^1\) has signed leading value \(1/(1-q)\),
which explains the absolute value in \eqref{cy:zeta}.
\end{proof}

\appendix
\section{A finite integral complex for all moduli}\label{app:finite}

The diagram of Section~\ref{hor:section} uses all smooth projective
sources and has a direct contraction on the required summands.
For a singular scheme its component groups can have infinite rank.
Here we show that finite choices in each degree suffice to compute
all the cones simultaneously. This additional assertion uses
Temkin's inseparable local uniformization and Gabber's alterations
of degree prime to a prescribed invertible prime.

For \(n\ge1\) use \(\Z/n(j)\) with the logarithmic convention on
the \(p\)-primary summand and the usual roots of unity on the
prime to \(p\) summand. Write \(C^{(0)}(-;n)\) for the corresponding
finite field complex, and \(\mathcal D_n\) for the cone with
these coefficients as in Section~\ref{sec:cones}.

\begin{theorem}\label{app:models}
Let \(Y\) be proper over the finite field \(k\).
One can choose a split augmented simplicial scheme \(P_\bullet\to Y\)
whose terms are finite disjoint unions of smooth projective integral
varieties, such that, simultaneously for all \(n\ge1\),
\begin{equation}\label{app:finitecomparison}
              C^{(0)}_\bullet(Y;n)\simeq W_\bullet(P)\otimes\Z/n .
\end{equation}
If \(Y\) is a model over \(C\) of a proper \(K\)-scheme \(X\),
the same diagram gives, with henselian or completed places,
\begin{equation}\label{app:common}
                \mathcal D_n(X)\simeq W_\bullet^{\hor}(P)\otimes\Z/n .
\end{equation}
In each comparison the integral complex can be replaced by a
finite free complex supported in degrees from zero to the
dimension of the scheme on the left, \(Y\) or \(X\) respectively.
\end{theorem}

\subsection{A criterion on the fibres}

Let \(f:V\to T\) be a proper surjection of finite type \(k\)-schemes.
For a point \(x\in T\) put \(F=\kk(x)\) and
\(\Sigma=V_x(\bF)\). We impose the following conditions.
\begin{enumerate}
\item[(i)] For every prime \(\ell\ne p\), the set \(\Sigma\)
contains a \(G_F\)-orbit of size prime to \(\ell\).
\item[(ii)] For every finitely generated \(E/F\), regard
\(\Sigma\) as a \(G_E\)-set. For each flag \(w\) of successive
rank one valuations without transcendence defect on \(E\)
and the successive residue fields, let \(D_w,I_w\) be its
decomposition and inertia groups. The empty flag is allowed.
When \(l=\kk(w)\) is finite, there is a \(D_w\)-orbit of size
prime to \(p\). When \(l\) is a global function field, for each
finite Galois extension \(L/l\) there is
\(\sigma\in\Sigma^{I_w}\) whose stabilizer in \(G_l=D_w/I_w\)
surjects onto \(\Gal(L/l)\).
\end{enumerate}
The quantifier for finite residue fields includes the flag
obtained by appending a place of a terminal global function field.

These conditions persist under arbitrary finite type base change:
the old algebraic points map into the new ones, and a finite orbit
of size prime to a given prime breaks up with at least one orbit
of size prime to that prime. They also persist on adding other
sources and taking finite products of covers over a common target.
Indeed for the finite orbit conditions the diagonal action on
the product of the selected orbits has total size prime to the
given prime. For the last condition choose the letters in order,
adjoining to \(L\) at each stage a finite Galois extension trivializing
the orbits of all previously chosen letters. An element of the old
stabilizer can then be matched on these orbits and on \(L\) by
an element fixing the new letter. Hence the stabilizer of the
whole tuple still surjects.

\begin{lemma}\label{app:existence}
Every proper \(T/k\) has such a cover by a finite disjoint union
of smooth projective integral \(k\)-varieties.
\end{lemma}

\begin{proof}
We may pass to the reduction, work separately on its integral
components and make a projective birational modification by
Chow's lemma. It suffices to obtain the conditions over a dense
open of each component, with proper sources mapping to the
original scheme. We can continue on the closed complement by
Noetherian induction. Thus let \(T\) be projective integral
with function field \(A\).

For (i), first use a smooth projective alteration of degree \(b\).
For each \(\ell\ne p\) dividing \(b\) add a smooth projective
alteration of degree prime to \(\ell\) by Gabber's theorem
\cite[Theorem 2.2 and proof of Proposition 2.3]{hor:KSQ}, with
trivial group. Shrink to a common dense open of finite flatness.
For each \(\ell\ne p\) one of the fibres has total length over
the point field prime to \(\ell\). Its length is the sum over
geometric orbits of their cardinalities times their local lengths,
so at least one orbit works.

For (ii), take any valuation of \(A\) trivial on \(k\).
By \cite[Theorem 1.3.2 and Remark 1.3.4]{app:Temkin}, there are
a finite purely inseparable extension \(A'/A\) and a projective
integral model \(B\to T\) of \(A'\) such that the unique extension
of the valuation has a smooth centre on \(B\). Indeed we start
in an affine neighbourhood of the centre, take the normalization
in \(A'\) of the affine refinement of the theorem, and take the
closure of the graph to \(T\) in a projective compactification.
Normalizing preserves the indicated smooth open. The ground
field \(k\) is perfect. By Lemma~\ref{sel:choice} there is a
smooth projective integral \(Z\) mapping to \(B\) whose map over
a neighbourhood \(V\) of this centre is smooth and projective
with geometrically integral curve fibres.

Only finitely many triples \((Z_j,B_j,V_j)\) are needed to
cover the valuation space of \(A\) by these conditions on centres.
Indeed the space is compact as in Lemma~\ref{surf:open}.
Membership of an element of a finite pure extension in the
extended valuation ring is tested by membership of a \(p\)-power
in the original ring. Having centre in a specified affine open
of \(B_j\) is tested on its finitely many algebra generators.
These conditions are open in the constructible topology. Shrink to
a dense smooth open \(U\) of \(T\) over which all
\(U_j=B_j\times_T U\to U\) are finite surjective radicial and
\(U_j\subset V_j\). This is possible by comparison with the finite
normalization in \(A_j=k(B_j)\), and properness.

For \(x\in U\) and a valuation \(v\) of \(F=\kk(x)\), one of the
curves above \(x\) now has good reduction in the following precise
sense. Choose a valuation \(u\) of \(A\) centred at \(x\) with
residue field \(F\), by successively taking the discrete valuations
of a regular system of parameters of \(\cO_{U,x}\) on successive
regular quotients. Use the trivial valuation at the generic point.
Apply the finite list to \(u\circ v\). For the resulting \(j\)
the extension of \(u\) is centred at the unique \(x_j\in U_j\)
above \(x\). The centre of the composite lies in \(V_j\). The map
to \(B_j\) from the extended valuation ring of the composite,
on passing to the residue of the first valuation, thus gives a
map from the valuation ring on \(\kk(u')\) centred in \(V_j\),
where \(u'\) is the extension of \(u\). Its generic point maps
to \(x_j\). Restricting to \(F_j=\kk(x_j)\) gives the same centre:
on an affine neighbourhood of that centre all coordinate values
belong to \(F_j\) and are integral. The field \(F_j/F\) is finite
purely inseparable. In particular the curve of \(Z_j\) above
\(x_j\) extends over the valuation ring of the unique prolongation
of \(v\) to \(F_j\), with smooth projective geometrically integral
fibres.

Apply this assertion with \(v=w|_F\), for a flag as in (ii),
and put \(E'=E F_j\). Its extended valuation has residue \(l'\)
finite purely inseparable over \(l\). Let \(l_0\) be the residue
of the restriction to \(F_j\). It is a subfield of \(l'\),
so it is either finite or a global function field. In the latter
case \(l'/l_0\) is finite. Let \(D/l_0\) be the smooth projective
geometrically integral special curve just obtained.

When \(l_0\) is finite, choose on \(D\) a closed point of large
prime degree \(b\ne p\). If \(l\) is global, require \(b\)
also prime to the degree of the field of constants of \(Ll'\)
over \(l_0\). Such points exist by the Weil estimate, or by
\cite{surf:LW} over extensions of prime degree and removal of
the \(l_0\)-points. For finite \(l\) the resulting residue
orbit after extension to \(l'\) has size dividing \(b\).
For global \(l\) its field over \(l'\) is linearly disjoint
from \(Ll'\).

When \(l_0\) is global, choose a closed separable point \(a\)
of \(D\) whose field over \(l_0\) is linearly disjoint from
\(Ll'\). Indeed take a finite separable map of \(D\) to the
line. Its degree is unchanged over every extension of constants
by geometric integrality. Use Hilbert irreducibility over \(l_0\)
on the compositum of its function field with the Galois closure
of the maximal separable part of \(Ll'/l_0\). Choose a rational
parameter off the branch locus where this composite cover stays
connected. Such a specialization exists since a global function
field is Hilbertian \cite[Theorem 13.4.2]{alt:FJ}.
The specialized degrees give the asserted linear disjointness
for the separable part, and a purely inseparable extension
preserves it.

Lift the selected point to an unramified extension of the
henselization of the valued field \(F_j\) with that residue
extension. Smoothness gives the lift by choosing lifts of
\'etale coordinates and using Hensel's lemma. For a trivial
valuation use the point itself. The resulting geometric point
\(\sigma\) is algebraic over \(F_j\), so is a letter of \(\Sigma\)
for the cover containing all \(Z_j\to T\). After embedding into
the chosen valued algebraic closure of \(E'\), the inertia of the
flag fixes it, and its decomposition orbit is a quotient of the
selected residue orbit over \(l'\). This follows by henselian
base change of finite \'etale algebras over the valuation ring.
Purely inseparable extensions preserve the absolute Galois,
decomposition and inertia groups. In the finite field case the
orbit thus has size prime to \(p\). In the global case linear
disjointness gives the required surjection for the stabilizer
of the selected residue point, hence also for the stabilizer
of its image. This proves (ii) and the lemma.
\end{proof}

\subsection{Exactness on tuples}

\begin{lemma}\label{app:tuples}
For a cover as above the augmented \v{C}ech complex in any fixed
chain degree of \(C^{(0)}(-;n)\) is exact, also after finite type
base change.
\end{lemma}

\begin{proof}
Use the two blocks of coordinates in the proof of
Lemma~\ref{hor:cech}. For \(E/F\) and \(s=\trdeg_k E\), it suffices
to prove exactness on the block of algebraic coordinates, with
\(G_E\)-set \(\Sigma\). The contraction obtained by duplicating
one coordinate in the other block works over all coefficient
rings. The description by orbits uses the maximal separable
subfield of each point field as before: for coefficients invertible
in \(k\), corestriction through a purely inseparable extension is
also an isomorphism, by invariance under restriction and the degree
formula.

First let \(n=\ell^m\), \(\ell\ne p\). Apply
\(H^{s+1}(G_E,\Z/n(s)\otimes -)\) to the augmented permutation
complex on tuples of letters of \(\Sigma\). Shapiro identifies the
result with the required block. The equivariant homotopy prepending
the average over an orbit as in (i) contracts this complex already
before applying cohomology.

For \(n=p\), put \(P_j=\F_p[\Sigma^{j+1}]\), \(P_{-1}=\F_p\), and
\(J_j=\ker(P_j\to P_{j-1})\) for \(j\ge0\), \(J_{-1}=P_{-1}\).
As in Lemma~\ref{hor:tuples}, the only possible obstructions are
\[
                 \ker[T_s(E,J_j)\to T_s(E,P_j)]\qquad(j\ge0).
\]
Test them by the flags of \eqref{alt:end}. For a finite terminal
field, averaging as in (ii) contracts the complex \(P_\bullet\)
over \(D_w\), and the maps remain split after taking inertia
coinvariants. For a global terminal field \(l\) there is at least
one \(I_w\)-fixed letter. Prepending it gives an \(I_w\)-equivariant
contraction. In particular
\[
     Q_j=(P_j)_{I_w}=\F_p[I_w\backslash\Sigma^{j+1}]
\]
is an exact augmented complex of \(G_l\)-modules with kernels
\((J_j)_{I_w}\). Here inertia acts on the whole tuple at once.
By right exactness, proving that \(T_1(l,Q_\bullet)\) is exact
will give the required injectivity on the kernels at this flag.

For any discrete permutation module \(Q\) over \(G_l\) there is
a natural short exact sequence
\[
 0\longrightarrow T_1(l,Q)
     \longrightarrow\bigoplus_x Q_{D_x}
       \longrightarrow Q_{G_l}\longrightarrow0 ,
\]
where \(x\) ranges over the places of \(l\). This is Brauer
reciprocity on each orbit, as in Lemma~\ref{lem:reciprocity}.
Apply it to the augmented \(Q_\bullet\). The middle complex
is exact: for each \(x\), the inverse image of \(D_x\) in \(D_w\)
is the decomposition group of the flag with \(x\) appended, so
(ii) supplies the required average.

The last complex is the vector space on the \(D_w\)-orbits
of tuples, in each degree. For a finite chain include all its
faces and choose a finite Galois extension \(L/l\) trivializing
the \(G_l\)-orbits of their inertia orbits. Choose \(\sigma\)
by (ii). On this list the operation
\[
                         [u]\longmapsto[(\sigma,u)]
\]
is well defined. Indeed for \(g\in D_w\) there is an element
\(h\) fixing \(\sigma\) and inducing the same automorphism of
\(L\). Thus \(hu\) and \(gu\) are in one inertia orbit. An
element of inertia carrying the former to the latter still fixes
\(\sigma\). This proves the claim, also for the empty tuple.
The alternating face formula therefore contracts any prescribed
cycle. Exactness of the outer right and middle complexes proves
exactness on the left. Joint detection by all flags now proves
the requisite kernel vanishings over \(E\).

Use \eqref{layers} on the point summands to pass to \(p^m\),
then combine the prime powers. This proves the lemma.
\end{proof}

\subsection{The common model}

\begin{proof}[Proof of Theorem~\ref{app:models}]
Use the split construction of Section~\ref{hor:section}, choosing
the cover of Lemma~\ref{app:existence} at every matching scheme as
the new nondegenerate part. At each step there are only finitely
many smooth projective components. Adding the degeneracies preserves
(i) and (ii). By stability under products and base change,
Lemma~\ref{app:tuples} applies to all the maps between successive
relative coskeleta in Proposition~\ref{hor:row}. Its proof therefore
gives descent in each chain degree for every \(n\), including for
the generic and henselian fibres. The direct sums over places and
the passage to the generic summands are as in that proposition.

For the part of the modulus divisible only by \(p\), the proof
of Theorem~\ref{hor:models} now applies. For \(\ell^m\) with
\(\ell\ne p\) use \cite[Theorem 8.1]{KS} over the finite field
and over each \(R_v\). On the horizontal sources the total models
over \(R_v\) are regular proper and flat. Each connected component
dominates \(\Spec R_v\), so its total complex is acyclic.
For any separated finite type \(K\)-scheme the requisite finite
support and injectivity with henselian places are given by
\cite[(8.4)]{KS}. Thus the diagram \eqref{loc:rows} and the
invariant computation apply with \(\Z/\ell^m\). In particular this
argument does not require smoothness of the generic fibres of
the sources. Passage from henselizations to completions for these
coefficients uses \cite[Proposition 4.10 and Theorem 4.11]{J}.
Use the Chinese remainder decomposition both on the coefficient
complexes and on the component complex. The Frobenius and invariant
maps respect it. Indeed for \(n=qr\) with \(q\) a prime power
and \((q,r)=1\), reduction of coefficients to \(\Z/q\) multiplies
the Brauer invariant \(a/n\) by \(r\), giving \(a/q\).
This proves \eqref{app:finitecomparison}
and \eqref{app:common}.

In either assertion write \(W\) for the integral complex and \(d\)
for the dimension in the statement. The empty case is immediate.
We have \(H_i(W\otimes\Z/n)=0\) for \(i>d\), in the arithmetic
case by termwise injectivity of restriction, which makes the cone
quasi-isomorphic to the cokernel. Each \(W_i\) is finite free. For
every prime \(\ell\) the exact sequence
\[
  0\to H_i(W)/\ell\to H_i(W\otimes\Z/\ell)
                    \to H_{i-1}(W)[\ell]\to0
\]
therefore gives \(H_i(W)=0\) for \(i>d\) and \(H_d(W)\) torsion
free, by finite generation. Replace \(W_d\) by
\(W_d/\partial W_{d+1}\) and omit the higher terms.
The quotient is an extension of the free group
\(\im(\partial:W_d\to W_{d-1})\) by \(H_d(W)\), hence is free.
The resulting quasi-isomorphism remains so after tensoring with
\(\Z/n\) by the coefficient sequence, for every \(n\).
\end{proof}

For the chosen diagram, if \(W\) denotes the horizontal complex,
there is a natural exact sequence for every \(n\)
\[
 0\longrightarrow H_i(W)/n\longrightarrow H_i(\mathcal D_n(X))
                      \longrightarrow H_{i-1}(W)[n]\longrightarrow0.
\]
In particular all these cone homology groups are finite. Along
with \(H_i(W)\), torsion in the preceding integral homology group
contributes to the calculation. This is why a computation using
only rational coefficients would not suffice.

\bigskip
\noindent\textbf{Lean proofs.}
The Lean proofs cover the semilinear algebra for Cartier operators in
Section~2 and the comparison of localization diagrams and mapping cones
in Section~16. The Artin--Schreier construction concerns Section~5 of
the companion proof via resolution. Theorems~1.1 and~1.2 have not been
formalized. The code is available at the following revision.
\begin{center}
\small
\href{https://github.com/mengxing2514/kato-hasse-lean/tree/4f8ab36fda9618f450a201a8e7e9182ae9e73716}{\texttt{mengxing2514/kato-hasse-lean}}\\
\texttt{4f8ab36fda9618f450a201a8e7e9182ae9e73716}
\end{center}

\medskip
\noindent\textbf{Version record.}
On 27 December 2026 at 07:56:34 UTC, Sectigo issued an RFC~3161
timestamp for the preceding 89-page PDF, before the addition of this
note. Its SHA-256 digest is
\begin{center}
\small\texttt{20108a5eed8c31da98de5f9dfd36040069093295338f663e9cdecd4b131350f2}
\end{center}
The file \texttt{anc/version-record.json} contains the signed responses
for that PDF, the companion PDF and their original source archive.
With OpenSSL and \texttt{certifi} installed, run the following command
from the source directory to verify all three signatures.
\begin{center}
\texttt{python anc/verify\_timestamp.py}
\end{center}


\clearpage
\begin{thebibliography}{KSQ}

\bibitem[AO]{alt:AO}
D.~Abramovich and F.~Oort,
\emph{Stable maps and Hurwitz schemes in mixed characteristic},
\href{https://arxiv.org/abs/math/9808074}{arXiv:math/9808074},
Theorem 2.8 and \S2.5.

\bibitem[Res]{Res}
Anonymous,
\emph{Resolution of singularities and semistable reduction},
formal development in Lean, released by B.~Bhatt and J.~Koll\'ar,
6 December 2026.
\href{https://www.math.ias.edu/~bhatt/resolutions/index.html}{IAS distribution}.
In the \href{https://github.com/CBirkbeck/resolutionOfSingularities/tree/32627f6d12354ea639356e1ab151e8c55f4b5273}{source mirror},
revision \texttt{32627f6d}, see
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/Main.lean#L65-L66}{\texttt{Desingularization/Main.lean}, lines 65--66}
and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/Statements.lean}{\texttt{Statements.lean}},
lines 10--16, 41--57, 84--93 and 154--176.

\bibitem[BS]{alt:BS}
B.~Bhatt and A.~Snowden,
\emph{Refined alterations},
\href{https://www.math.ias.edu/~bhatt/math/alterationsepsilon.pdf}{preprint},
Theorems 1.1 and 2.6.

\bibitem[BK]{BK}
S.~Bloch and K.~Kato,
\emph{\(p\)-adic \'etale cohomology},
Publ. Math. IH\'ES \textbf{63} (1986), 107--152.

\bibitem[\v{C}es]{alt:Ces}
K.~\v{C}esnavi\v{c}ius,
\emph{Poitou--Tate without restrictions on the order},
\href{https://arxiv.org/abs/1410.2621}{arXiv:1410.2621},
Lemma 4.4 and Remark 4.5.

\bibitem[ChP]{sel:CP}
F.~Charles and B.~Poonen,
\emph{Bertini irreducibility theorems over finite fields},
J. Amer. Math. Soc. \textbf{29} (2016), 81--94.
Corrected version \href{https://arxiv.org/abs/1311.4960v3}{arXiv:1311.4960v3}.

\bibitem[CTS]{CTS}
J.-L.~Colliot-Th\'el\`ene and A.~N.~Skorobogatov,
\emph{The Brauer--Grothendieck Group},
\href{https://doi.org/10.1007/978-3-030-74248-5}{Ergebnisse der Mathematik,
vol.~71, Springer, 2021}.

\bibitem[CTSS]{CTSS}
J.-L.~Colliot-Th\'el\`ene, J.-J.~Sansuc and C.~Soul\'e,
\emph{Torsion dans le groupe de Chow de codimension deux},
\href{https://www.imo.universite-paris-saclay.fr/~jean-louis.colliot-thelene/CTSansucSoule.pdf}{Duke Math. J. \textbf{50} (1983), 763--801}.

\bibitem[C]{hor:Conrad}
B.~Conrad,
\emph{Deligne's notes on Nagata compactifications},
\href{https://math.stanford.edu/~conrad/papers/nagatafinal.pdf}{J. Ramanujan Math. Soc. \textbf{22} (2007), 205--257},
with \href{https://math.stanford.edu/~conrad/papers/nagataerratum.pdf}{erratum}.

\bibitem[Con]{alt:Conrad}
B.~Conrad,
\emph{The Keel--Mori theorem via stacks},
\href{https://math.stanford.edu/~conrad/papers/coarsespace.pdf}{Theorem 1.1}.

\bibitem[CJS]{CJS}
V.~Cossart, U.~Jannsen and S.~Saito,
\emph{Canonical embedded and non-embedded resolution of singularities
for excellent two-dimensional schemes},
\href{https://arxiv.org/abs/0905.2191}{arXiv:0905.2191}.

\bibitem[dJ]{lift:dJ}
A.~J.~de Jong,
\emph{Smoothness, semi-stability and alterations},
\href{https://doi.org/10.1007/BF02698644}{Publ. Math. IH\'ES
\textbf{83} (1996), 51--93}.

\bibitem[Duc]{eqp:Duc}
A.~Ducros,
\emph{La structure des courbes analytiques},
\href{https://arxiv.org/abs/2405.10619v1}{arXiv:2405.10619v1}.

\bibitem[FJ]{alt:FJ}
M.~D.~Fried and M.~Jarden,
\emph{Field Arithmetic}, 3rd ed.,
Ergebnisse der Mathematik, vol.~11, Springer, 2008, \S\S6.3--6.4 and 13.4.

\bibitem[GL]{GL}
T.~Geisser and M.~Levine,
\emph{The \(K\)-theory of fields in characteristic \(p\)},
\href{https://doi.org/10.1007/s002220050014}{Invent. Math. \textbf{139} (2000), 459--493}.

\bibitem[EGA]{EGA}
A.~Grothendieck and J.~Dieudonn\'e,
\emph{\'El\'ements de g\'eom\'etrie alg\'ebrique IV},
Publ. Math. IH\'ES \textbf{20}, \textbf{24}, \textbf{28}, \textbf{32}
(1964--1967).

\bibitem[HS]{HS}
T.~Hiranouchi and R.~Sugiyama,
\emph{Extended differential symbol and the Kato homology groups},
\href{https://doi.org/10.1007/s40879-025-00843-8}{Eur. J. Math.
\textbf{11} (2025), article 53}.

\bibitem[HS2]{HS2}
T.~Hiranouchi and R.~Sugiyama,
\emph{Zero-cycles on varieties over a \(\mathfrak B_s\)-field},
\href{https://arxiv.org/abs/2509.15617v3}{arXiv:2509.15617v3}.

\bibitem[IT]{alt:IT}
L.~Illusie and M.~Temkin,
\emph{Gabber's modification theorem (absolute case)},
\href{https://www.numdam.org/item/AST_2014__363-364__103_0/}{Ast\'erisque
\textbf{363--364} (2014), Exp.~VIII, 103--160}.

\bibitem[J]{J}
U.~Jannsen,
\emph{Hasse principles for higher-dimensional fields},
\href{https://doi.org/10.4007/annals.2016.183.1.1}{Ann. of Math. (2)
\textbf{183} (2016), 1--71}.

\bibitem[JR]{JR}
U.~Jannsen,
\emph{Rigidity theorems for \(K\)- and \(H\)-cohomology and other functors},
\href{https://arxiv.org/abs/1503.08742v2}{arXiv:1503.08742v2}.

\bibitem[JSS]{JSS}
U.~Jannsen, S.~Saito and K.~Sato,
\emph{\'Etale duality for constructible sheaves on arithmetic schemes},
J. Reine Angew. Math. \textbf{688} (2014), 1--65.
Numbering as in \href{https://arxiv.org/abs/0910.3759v3}{arXiv:0910.3759v3}.

\bibitem[K]{Kato}
K.~Kato,
\emph{A Hasse principle for two-dimensional global fields},
with an appendix by J.-L.~Colliot-Th\'el\`ene,
\href{https://doi.org/10.1515/crll.1986.366.142}{J. Reine Angew. Math.
\textbf{366} (1986), 142--183}.

\bibitem[KS]{KS}
M.~Kerz and S.~Saito,
\emph{Cohomological Hasse principle and motivic cohomology for arithmetic schemes},
Publ. Math. IH\'ES \textbf{115} (2012), 123--183.
Numbering as in \href{https://arxiv.org/abs/1010.5930v3}{arXiv:1010.5930v3}.

\bibitem[KSQ]{hor:KSQ}
M.~Kerz and S.~Saito,
\emph{Cohomological Hasse principle and resolution of quotient singularities},
\href{https://nyjm.albany.edu/j/2013/19-31p.pdf}{New York J. Math. \textbf{19} (2013), 597--645}.

\bibitem[KK]{alt:KK}
H.~Knaf and F.-V.~Kuhlmann,
\emph{Abhyankar places admit local uniformization in any characteristic},
\href{https://doi.org/10.1016/j.ansens.2005.09.001}{Ann. Sci. \'Ecole
Norm. Sup. (4) \textbf{38} (2005), 833--846}, Theorems 1.1 and 3.4.

\bibitem[Kol]{emb:Kollar}
J.~Koll\'ar,
\emph{Simple normal crossing varieties with prescribed dual complex},
\href{https://doi.org/10.14231/AG-2014-004}{Algebr. Geom. \textbf{1}
(2014), 57--68}.

\bibitem[Kuh]{eqp:Kuh}
F.-V.~Kuhlmann,
\emph{Elimination of ramification I: The generalized stability theorem},
\href{https://doi.org/10.1090/S0002-9947-2010-04973-6}{Trans. Amer. Math.
Soc. \textbf{362} (2010), 5697--5727}.
Numbering as in \href{https://arxiv.org/abs/1003.5678}{arXiv:1003.5678}.

\bibitem[LW]{surf:LW}
S.~Lang and A.~Weil,
\emph{Number of points of varieties in finite fields},
\href{https://doi.org/10.2307/2372655}{Amer. J. Math.
\textbf{76} (1954), 819--827}.

\bibitem[Li]{emb:Li}
L.~Li,
\emph{Wonderful compactification of an arrangement of subvarieties},
\href{https://doi.org/10.1307/mmj/1250169076}{Michigan Math. J.
\textbf{58} (2009), 535--563}.

\bibitem[Meh]{eqp:Meh}
V.~Mehmeti,
\emph{Patching over Berkovich curves and quadratic forms},
\href{https://doi.org/10.1112/S0010437X19007632}{Compos. Math.
\textbf{155} (2019), 2399--2438}.
Numbering as in \href{https://arxiv.org/abs/1711.00341v4}{arXiv:1711.00341v4}.

\bibitem[Mil]{Mil}
J.~S.~Milne,
\emph{Values of zeta functions of varieties over finite fields},
\href{https://www.jmilne.org/math/articles/1986a.pdf}{Amer. J. Math.
\textbf{108} (1986), 297--360}.

\bibitem[Miy]{Miy}
H.~Miyazaki,
\emph{Special values of zeta functions of varieties over finite fields via higher Chow groups},
\href{https://arxiv.org/abs/1406.1390}{arXiv:1406.1390}.

\bibitem[Poo]{surf:Poonen}
B.~Poonen,
\emph{Bertini theorems over finite fields},
\href{https://doi.org/10.4007/annals.2004.160.1099}{Ann. of Math. (2)
\textbf{160} (2004), 1099--1127}.

\bibitem[R]{Rost}
M.~Rost,
\emph{Chow groups with coefficients},
\href{https://ems.press/journals/dm/articles/8964940}{Doc. Math.
\textbf{1} (1996), 319--393}.

\bibitem[Ryd]{alt:Rydh}
D.~Rydh,
\emph{Noetherian approximation of algebraic spaces and stacks},
\href{https://people.kth.se/~dary/noetherian20100304.pdf}{preprint of
4 March 2010}, Theorem B.

\bibitem[Shi]{Shiho}
A.~Shiho,
\emph{On logarithmic Hodge--Witt cohomology of regular schemes},
\href{https://www.ms.u-tokyo.ac.jp/journal/pdf/jms140404.pdf}{J. Math. Sci.
Univ. Tokyo \textbf{14} (2007), 567--635}.

\bibitem[SP]{Nagata}
The Stacks Project Authors,
\emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/01ZL}{Limits of Schemes},
\href{https://stacks.math.columbia.edu/tag/0F41}{Tag 0F41}
(Nagata compactification),
\href{https://stacks.math.columbia.edu/tag/09EB}{Tag 09EB} (the ramification formula),
\href{https://stacks.math.columbia.edu/tag/087G}{Tag 087G} (domination by a blowup),
\href{https://stacks.math.columbia.edu/tag/0FD4}{Bertini theorems for smoothness},
\href{https://stacks.math.columbia.edu/tag/0G4C}{Bertini theorems for irreducibility}
and \href{https://stacks.math.columbia.edu/tag/0H8M}{\'Etale local
structure of nodal families},
\href{https://stacks.math.columbia.edu/tag/01XO}{Tag 01XO}
(ample invertible sheaves and cohomology),
\href{https://stacks.math.columbia.edu/tag/01OF}{Tag 01OF}
(blowing up),
\href{https://stacks.math.columbia.edu/tag/080C}{Tag 080C}
(strict transforms), and
\href{https://stacks.math.columbia.edu/tag/0FUT}{Tag 0FUT}
(exceptional divisors).

\bibitem[Tem]{app:Temkin}
M.~Temkin,
\emph{Inseparable local uniformization},
\href{https://doi.org/10.1016/j.jalgebra.2012.09.023}{J. Algebra
\textbf{373} (2013), 65--119}.
Numbering as in \href{https://arxiv.org/abs/0804.1554v3}{arXiv:0804.1554v3}.

\end{thebibliography}
\end{document}